\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}

\newcommand{\F}{\mathbb F}

\newcommand{\HouseTableSize}{\small}

\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

\newcommand{\PaperTitle}{Optimal-Length Two-Source and Strong Sumset Extractors\texorpdfstring{\\}{ }at Polylogarithmic Entropy}
\newcommand{\ShortPaperTitle}{Optimal-Length Two-Source and Strong Sumset Extractors}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperEmpty}{}
\newcommand{\PaperDOI}{10.5281/zenodo.25493976}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.0.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  \ifx\PaperORCID\PaperEmpty\else ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.\fi
  \space\ifx\PaperDate\PaperEmpty Draft.\else Version \ReleaseVersion.\fi
  \ifx\PaperDOI\PaperEmpty\else\space DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.\fi}
\newcommand{\PaperDate}{December 22, 2026}
\newcommand{\PaperKeywords}{two-source extractors, sumset extractors, probabilistic rank, non-malleable codes}

\usepackage[figure]{hypcap}
\AddToHook{env/equation/begin}{}
\ifPDFTeX
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{mapsto}{007C}
\fi
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},pdfsubject={Preprint, version \ReleaseVersion, doi:\PaperDOI},pdfkeywords={\PaperKeywords},pdflang={en}}
\newcommand{\E}{\mathbb E}
\newcommand{\U}{\mathsf U}
\newcommand{\TV}{\Delta}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\same}{\star}
\newcommand{\bits}{\F_2}
\newcommand{\law}{\mathcal L}
\DeclareMathOperator{\pr}{pr}

\DeclareMathOperator{\rank}{rank}

\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\ifx\PaperDate\PaperEmpty\date{}\else\date{\PaperDate}\fi

\begin{document}
\begin{abstract}
Let $X,Y$ be independent $n$-bit sources, each of min-entropy at
least $k$. At total variation error $2^{-b}$ we extract $2k-2b+2$
bits from $(X,Y)$ and $k-2b+2$ bits from $X+Y$ over $\mathbb{F}_2$.
For the sum we measure error jointly with either summand.
Both lengths are optimal and attained in polynomial time for
positive integers $k,b$ with $C(\log(2n)+b)\log^4(2n)\le k\le n-3$.
For fixed $\delta>0$ and $\delta n\le k\le n-3$, one may take
$b$ up to $c_\delta n$.

Revealing the answers to $u$ binary questions chosen using only
earlier answers costs exactly $u$ output bits in the worst case.
Each question $Q$ must admit a random complex matrix $M$ of rank
at most $R$ with $\Pr[M_{xy}=(-1)^{Q(x,y)}]\ge2/3$ at each
$(x,y)$. The thresholds use $b+u$ and constants depending on $R$.

We derive a short seed from the input using a Walsh correlation
bound at low entropy and dimension expanders over arbitrary fields
at constant entropy rate. A quartic majorant recovers the last bit
from four moments of the output counts. Adapting the seed gives
explicit split-state non-malleable codes at every fixed positive
rate below $1/2$, with exponentially small error and exact uniform
sampling from each message fiber. We prove all 29 numbered results
in Lean~4 using only its standard axioms.
\end{abstract}
\maketitle
\section{How many bits can be extracted?}\label{sec:results}

Consider two independent random strings, each uniform on some
unknown set of $2^k$ binary words of length $n$. A function of the
two strings has at most $2^{2k}$ possible values. A function of
their coordinatewise sum modulo two may have only $2^k$, as happens when the two sets are
the same linear subspace. How close can a single efficient function
come to filling the corresponding output space uniformly, for
\emph{every} choice of the two sets?

For $C\log^5(2n)\le k\le n-3$ we find an exact rule.
At error $1/2$ one can use all $2k$ bits in the first problem
and all $k$ in the second. Each halving of the error costs exactly
two bits. In the sum problem we require the output to remain nearly
uniform when either summand is disclosed. The rule holds down to error $2^{-c k/\log^4(2n)}$
throughout this range. At any fixed positive entropy rate
$k/n\ge\delta$ it holds down to $2^{-c_\delta n}$.

The support count alone permits one more bit at error $1/2$.
This would force recovery of both inputs, using the disclosed
summand in the sum problem (Proposition~\ref{prop:half}).

\subsection{Joint observations}
Let $X,Y$ be independent in $\bits^n$, $n\ge1$, with min-entropies
at least $k_1,k_2\le n$, respectively. Min-entropy at least $k$
means that every atom has mass at most $2^{-k}$. Write $\TV$
for total variation distance, half the sum of the absolute
differences of the masses, and $\U_m$ for an independent uniform
$m$-bit string. All logarithms are binary except $\ln$. Lengths,
entropy thresholds, losses and log rank bounds are nonnegative
integers. The error exponent $b$ is a positive integer unless
otherwise stated. Write $\pr_d$ for projection onto the first
$d$ coordinates. When we read a word as
an integer, its first coordinate is the least significant bit.
Put
\[
 k_*=\min(k_1,k_2),\qquad \Lambda=20+\lceil\log(2n)\rceil .
\]
The two problems have the following conventions. In each case $m$
is the output length and $h$ is the entropy available before the
observation.
\begin{center}
\HouseTableSize
\begin{tabular}{llll}
\toprule
Problem & Thresholds & $h$ & Comparison at error $\eps$\\
\midrule
Pair & $k_1,k_2$ & $k_1+k_2$ &
 $\TV((A,F(X,Y)),(A,\U_m))\le\eps$\\
Sum & $k_1,k_2$ & $k_1$ &
 $\TV((Y,A,F(X+Y)),(Y,A,\U_m))\le\eps$\\
\bottomrule
\end{tabular}
\end{center}
The pair extractor is an ordinary two-source extractor. For
the sum, disclosing $Y=y$ leaves the translate $X+y$ with min-entropy
at least $k_1$. At $k_1=k_2$ we require the \emph{same} map to work
with $X$ disclosed instead. We call this a strong sumset extractor.
A map is explicit if a single deterministic algorithm evaluates
it in polynomial time given the numerical parameters and input.
In Section~\ref{sec:dense} we fix the density gap $\gamma$ and,
where relevant, the degree bound $D$ before choosing the algorithm.

The output length specifies how many bits to read, including
high zeros. The algorithm computes
this length from the parameters alone. Equivalently, one can
return a word $z$ of length $m$ as $2^m+\sum_{i=0}^{m-1}z_i2^i$.
The leading one records $m$. We use registers of polynomial bit
length and loops of fixed nesting depth with polynomially many
iterations.

The \emph{complex probabilistic rank} of a sign at error $\delta$
is the least $r$ for which a random complex matrix of rank at
most $r$ has the prescribed entry $1$ or $-1$ with probability at
least $1-\delta$ at each fixed input pair~\cite[Introduction]{aw}.
The rank bound holds on every draw.
A finite law suffices, since matrices correct on the same set of
entries can be replaced by a single representative. The default
error is $1/3$.

An observation $A=A(X,Y)$ takes values in $[J]=\{1,\ldots,J\}$,
where $J=2^u$. We charge rank at the accuracy needed to read
the observation. Put $z=u+4$. For each $i$ require
\begin{equation}\label{eq:levelrank}
 \text{probabilistic rank of }2\ind_{\{A=i\}}-1
          \text{ at error }2^{-z}\ \le\ 2^{(\rho+1)z}.
\end{equation}
Even $\rho=0$ allows any observation of one argument alone.
The same extractor works for every admissible observation,
without knowing the function $A$ or its value.

Two estimates enter our entropy threshold. One depends on the
input length through a logarithm, the other through the
inverse entropy rate. For a fixed absolute integer $A_0\ge1$ and
$0<k\le n$, $r\ge0$ put
\[
 \mathcal R_n(k,r)=
    \min\big\{(r+\Lambda^2)^2,\ (r+1)^2(n/k)^{A_0}\big\}.
\]
Here the argument $k$ may be real. In entropy thresholds $C$
denotes a sufficiently large absolute constant, unless a subscript
indicates dependence on other parameters.
For a list of $T\ge1$ evaluations write $a_T=\lceil\log(2T)\rceil$.
We choose $A_0$ sufficiently large once and for all. Doubling $n$
or halving $k$ changes this bound by at most an absolute factor.

Set $D=2n$ for a pair and $D=n$ for a sum. The parameter
\[
                         q=D-h+u
\]
measures how far the available entropy after disclosure falls
short of the input length. In the following theorem we also
allow half-integral $b$ to describe the change at each bit.

\begin{theorem}\label{thm:length}
Let $2b\ge2$ be an integer. Suppose
\[
   k_*\ge C\min\big\{(\Lambda+b+u)\mathcal R_n(k_*,\rho),
                     (\Lambda+b+q)(\rho+1)^2\big\}
\]
for a sufficiently large absolute $C$. Equivalently, up to the
choice of $C$, one can replace $b$ in this hypothesis by the
integer $r=2b-2$. If $q\ge4$, the longest
output at error $2^{-b}$ in each problem has
\[
                              h-u-2b+2
\]
bits. Explicit maps attain the optimum in every case. The converses allow unlimited computation and
need only observations of one argument.

For $q<4$ the following rules complete the answer.
\begin{itemize}
\item At $b=1$ use $h-u+\ind_{\{q\le1\}}$ bits.
At $b>1$ and $q=0$ use $D$ bits.
\item Otherwise start at $h-u-2b+2$. Add one bit in the
following cases.
\[
\begin{array}{cl}
\toprule
q &\text{When to add one bit}\\
\midrule
1 &\text{always}\\
2 &u=0\ \text{or}\ b\ge5/2\\
3 &u=0\ \text{and}\ b=3/2\\
\bottomrule
\end{array}
\]
Add a second bit only in the case $q=1$, $u=0$, $b=2$,
and then exactly for pairs or for sums with $k_2=n$.
\end{itemize}
\end{theorem}

Away from the boundary the sum length depends on the entropy of the
\emph{undisclosed} input. Both sources must
meet the threshold, but they can have very different entropies.
For example, with no observation and $k_*\ge C'\log^5(2n)$
one may take $b$ as large as
\[
       c k_*\max\big\{\Lambda^{-4},(k_*/n)^{A_0}\big\}.
\]
This interpolates between the two ranges in the opening paragraph.

This also gives explicit affine extractors over the binary field.
Take $k_1=k_2=k$, $u=\rho=0$. The same sum map extracts
$k-2b+2$ bits at error $2^{-b}$ from every uniform affine
source of dimension at least $k$. For a point uniform on $a+V$
write its law as $X+Y$ with $X$ uniform on $a+V$ and $Y$
independently uniform on $V$. Each value of $Y$ translates
$X$ within the same coset.

The second threshold gives a different regime. If $k_1$
is within $O(\log n)$ of $n$, a logarithmic $k_2$ suffices in
the sum problem for bounded $\rho$ and $b+u=O(\log n)$.
Even the last bit can depend on $k_2$. For $n\ge3$ take $k_1=n-1$,
$u=0$ and error $1/4$. The sum yields $n-1$ bits when $Y$
is uniform. At $k_2=n-1$ at most $n-2$ are possible.

In the other direction suppose $k_2\ge(1/2+\gamma)n$ for
fixed $\gamma>0$. Without an observation we obtain the exact
sum length $k_1-2b+2$ throughout
$C_\gamma(\Lambda+b)\le k_1\le n/2$. Here we disclose the
\emph{larger} source. Section~\ref{sec:dense} proves this
with a seed obtained by projecting the reciprocal of the sum.
The same method tolerates observations with bounded ordinary
rank and certain changes of the inputs. What if the source
with less entropy is disclosed instead? Above rate $3/4$
in the larger source, we attain its full length less $2b-2$
bits with $O_\gamma((\Lambda+b)(1+\log(2+n/(\Lambda+b))))$
bits of entropy on the smaller side, provided $k_2\le n-4$.
In this range we also attain the optimal pair length
$k_1+k_2-2b+2$ (Theorem~\ref{thm:shifts}).

\subsection*{Adaptive observations}
Suppose the observer asks $u$ binary questions, choosing each
one from the preceding answers. If every question has sign of
probabilistic rank at most $2^v$, then
\[
                           \rho=O(v+1)
\]
suffices in~\eqref{eq:levelrank}, independently of $u$.
This holds for the entire transcript or any $u$-bit function
of it. Indeed, each path has indicator $\prod_{j=1}^u(1+f_j)/2^u$
where $f_j$ is the sign oriented along that path. At most $2^u$
paths contribute at most $2^u$ products each. Predict each product
at error $2^{-z-2u}$ and log rank $O(z(v+1))$
by~\cite[Theorem~4.1]{walsh}. The empty product is exact.
At each entry the chance of any mistake is at most $2^{-z}$.
Summing the matrices for any event and rescaling to its sign
adds at most $2u+1$ to the log rank. In particular a level sign
of probabilistic rank $2^v$ at the default error fits with
$\rho=O(v+1)$ by the same estimate for one factor.
All these bounds survive separate substitutions, which repeat
or delete rows and columns.

In Corollary~\ref{cor:prediction} the observation is the predictor's
guess for a bit of the output. In Corollary~\ref{cor:cut} one summand suffices
to simulate the rest of a computation after a cut.

\subsection{The error between successive bits}
We count how often a typical output occurs together with
each value of the observation. For $0\le r\le h-u$ put
\[
             m=h-u-r,\qquad \lambda=2^r,\qquad R=2^q\lambda .
\]
On the full domain the average number of preimages of an output
is $R$. Now take flat sources, uniform on sets of the prescribed sizes.
For sums, fix the disclosed summand. If observation $i$ has
probability $p_i$, its mean count per output is $z_i=J\lambda p_i$.
The $z_i$ average to $\lambda$ but need not agree.

For $0\le z\le R$ let $B_R(z)$ be the expected shortfall
of a binomial count from its mean $z$. Define
\[
 B_R(z)=\E(z-\mathrm{Bin}(R,z/R))_+,\qquad
 \Phi_{R,J}(\lambda)=\max_{\substack{z_i\ge0\\\sum_{i=1}^J z_i=J\lambda}}
             \frac1{J\lambda}\sum_{i=1}^J B_R(z_i).
\]
The means in the maximum are at most $R$ since $q\ge u$.
Use $B_\infty(z)=D(z)=\E(z-P_z)_+$ for a Poisson count $P_z$
and $\Psi_J(\lambda)=\Phi_{\infty,J}(\lambda)$.
Let $e_*$ be the least worst-case error over all maps
at length $m$ in the given problem.

\begin{theorem}\label{thm:error}
Let $H\ge4$ be a multiple of four. Let $h_0$ be the least power of two at least
$\max(2,\min(H,R))$. Put
\[
           A_H=H(1+\lceil\log\max(1,R/H)\rceil),\qquad
           M_H=\Lambda+A_H\log h_0.
\]
For suitable absolute constants
$C,C'>0$ suppose
\[
 k_*\ge C\min\left\{
 \begin{aligned}
 &H^6 a_H(\Lambda+r+u)\mathcal R_n(k_*,\rho),\\
 &(\rho+1)^2 M_H
 \end{aligned}\right\}.
\]
Write $\Phi=\Phi_{R,J}(\lambda)$. Then
\[
 \Phi-C'\sqrt\lambda\big(J2^{-k_1}+2^{-k_2}\big)
           \le e_* \le \Phi+\frac{C'}{H\sqrt\lambda} .
\]
Omit $2^{-k_2}$ for sums. For pairs one may interchange $k_1,k_2$
in the lower bound. For $H\ge\nobreak\min(R,128\lambda)$ one can replace the
upper error term by $5\cdot 2^{-H}$. The upper bounds are explicit.
\end{theorem}

For fixed $q,r,\rho$ the second cost is $O(\Lambda+H)$.
Thus if $k_*\ge C_{q,r,\rho}\Lambda$, we can make the error
differ from $\Phi$ by $2^{-\Omega_{q,r,\rho}(k_*)}$, taking
$H$ proportional to $k_*$.

The binomial formula retains the effect of having almost
the whole domain available. Away from this boundary we prove
\[
    0\le\Psi_J(\lambda)-\Phi_{R,J}(\lambda)\le 2^{-q}/\sqrt\lambda.
\]
Thus $e_*=\Psi_J(\lambda)+o(\lambda^{-1/2})$ if
$q,H\to\infty$ under the hypotheses above. For $J=1$ and $r=0$ this
gives $1/\mathrm e$. At $J=2$ and $r=0$ an equal split in the
optimization still gives $1/\mathrm e$, but the worst split
is unequal.
The smaller class at the maximum has mass between $0.30530$ and
$0.30532$, and $0.40634<\Psi_2(1)<0.40635$.
We find the split in Section~\ref{sec:deficit}.
Sections~\ref{sec:cells}--\ref{sec:converse} prove
Theorems~\ref{thm:length} and~\ref{thm:error}.

\subsection{Disclosing other evaluations}
We use the same-input marker convention for non-malleable
extraction. Take $k_1=k_2=k_0$ and write $k=k_0-u$.
Let $Z=X+Y$ in the sum problem and
$Z=(X,Y)$ in the pair problem. For $1\le i\le t$, replace
$X,Y$ by $f_i(X),g_i(Y)$, where $f_i,g_i$ are arbitrary maps on
$\bits^n$, and call the resulting argument $Z_i$. Report a special
symbol $\same$ if $Z_i=Z$ and $F(Z_i)$ otherwise. Write $T$
for this list of reports. Equality is tested on the arguments,
before applying $F$. The observation $A(X,Y)$ is retained alongside these reports.

\begin{theorem}\label{thm:changes}
For $b,t\ge1$ put $N=t+1$, $R_0=\lceil\mathcal R_n(k_0/N,\rho)\rceil$
and $L_0=1+\lceil\log(2+N R_0)\rceil$. Suppose
\[
 k_0\ge C(\Lambda+b+u)N^6 a_N R_0 L_0 .
\]
For either problem an explicit map with
\[
 m=\left\lfloor\frac{k-2b+2}{t+1}\right\rfloor
 \quad\text{satisfies}\quad
 \TV((P,A,T,F(Z)),(P,A,T,\U_m))\le2^{-b}
\]
for $P=X$ and $P=Y$, simultaneously for all admissible observations and changes.
This length is optimal for $t=1$ and for $b\ge2$, $t\le2^b$.
\end{theorem}

In particular, for fixed $t,\rho$ the entropy cost is
$O((\Lambda+b+u)\Lambda^4(1+\log\Lambda))$.
If $k_0\ge\delta n$ for a fixed $\delta>0$, we can take
$b+u\le c_{\delta,t,\rho}n$ for all sufficiently large $n$.

For longer lists, Theorem~\ref{thm:round} shows when leaving some
output strings unused can gain a bit. At the last bit the ideal
second moment bound just meets the target, leaving no room for
the cost of the markers or the error in producing a seed.
In Sections~\ref{sec:reports}--\ref{sec:strict} we slightly
favor half the seed values. The signed second moment detects
this bias to first order. The unsigned cost is quadratic, and
the integrality of the counts turns the difference into slack.
For fixed $t$ we also determine the limiting error in the transition
between lengths, under the stronger entropy hypothesis of
Theorem~\ref{thm:curve}. The extractor chooses the
proportion of letters to use. The observer chooses how unevenly
to distribute the counts, subject to a bound on their mean.
At error $1/2$ this gives a simple rounding rule. Write
$k=(t+1)m+r$ with $0\le r\le t$. For all sufficiently large
$n$ in this regime, one gains the extra bit exactly when
$2^r\ge t+2$ (Corollary~\ref{cor:half}).

An extractor controls the average error, while an encoder must
work on each message fiber. In
Section~\ref{sec:code} we construct an extractor whose seed
can be prescribed while encoding. This gives explicit split-state
non-malleable codes of rate tending to $1/2$. The encoder samples
each message fiber exactly. With two $n$-bit states,
$m$ message bits and $\ell$ bits of communication in each
direction before the changes, error $2^{-b}$ is possible for
$m+\ell\le n-C(b+\Lambda)\Lambda^4$. For $m+\ell\le(1-\delta)n$
and fixed $\delta>0$ the error can be exponentially small in $n$.
For $m,b\ge1$ and $1\le\ell\le n$ the tradeoff is sharp to first order.
Even privacy of the transcript alone forces $m+\ell+2b\le n+7$
at error $2^{-b}$.

For repeated requests we compare the transcript and reports
with those on two independent uniform states. Each unchanged
pair returns a marker, including during feedback.
If $\ell/n\to\nobreak \alpha<\nobreak 1$, the capacity for fixed $t$ is
$(1-\alpha)/(t+1)$ if the $t$ requests are made together and
$(1-\alpha)/(2t)$ if later requests can use previous answers
(Corollary~\ref{cor:capacity}). We approach the feedback rate
explicitly, and the batch rate as well for odd $t$.

\subsection{Earlier work}
At polylogarithmic entropy Chattopadhyay and Liao~\cite[Theorems~1
and~2]{cl} extract $k^{\Omega(1)}$ bits from a sum with inverse
polynomial error. As Golovnev and Gurumukhani observe
\cite[Theorem~3.22 and footnote~9]{gg}, the guarantee survives
disclosing one summand. Chattopadhyay and Liao also obtain one bit at almost logarithmic
entropy. Li~\cite[Theorem~7.13]{li23} reaches logarithmic entropy
for one bit at any fixed positive error. Our threshold for the stated
output lengths at equal low entropy is a higher power of the logarithm.

For pairs, Doron and Goodman~\cite[Theorem~1.1]{dg} obtain $k$ bits
at $k=Cn^{1-c}$ with error $2^{-cn^c}$ for absolute $C,c>0$.
At any fixed positive entropy rate $\delta$, Li~\cite[Theorems~1.5
and~1.6]{li26} obtains error $2^{-b}$ for $2\le b\le c_\delta n$
and large $n$, losing $O(b+1)$ bits for pairs. For sums Theorem~1.6 of~\cite{li26}
states $k-2b-10$ bits. The construction in the proof gives
$k-2b-8$ bits even given either summand
\cite[Corollaries~4.12--4.13 and Theorem~4.17]{li26}.
The last bit presents a separate difficulty. At length
$k-2b+2$ the diagonal term in~\cite[(4.39)]{li26} is
$4\eps^2$, where $\eps=2^{-b}$. Taking half the square root
uses the entire error allowance. Section~\ref{sec:four} makes
room for this bit with a third and a fourth moment. Our results also allow joint
observations at much smaller entropies. At fixed positive rate
we retain the exact length for $b$ up to a constant times $n$.
The constants in the two constructions need not coincide.

For a single change of a pair, Li and Zhong~\cite[Definition~1.3
and Theorems~1.1 and~1.3]{lz} give $\Omega(k)$ bits at
polylogarithmic entropy with inverse polynomial error and one bit
at logarithmic entropy with constant error. Their comparison
discloses the changed output alone. Li~\cite[Theorems~1.7
and~1.9]{li26} retains either input for fixed $t$, obtaining
$k/(t+1)-O(b+1)$ bits at fixed positive rate for
$2\le b\le c_{\delta,t}n$. At entropy $C_{t,\vartheta}n/\log n$
he obtains the same length for $2\le b\le n^{1/2-\vartheta}$,
$0<\vartheta<1/2$ fixed. These results require
a fixed-point-free component in each change. Marking unchanged
arguments lets us treat arbitrary changes, including growing lists,
with the same guarantee for pairs and sums.

\subsection{Predicting an output bit}

Every transcript of a deterministic $u$-bit communication
protocol fits~\eqref{eq:levelrank} with $\rho=0$. Each path is
a rectangle. The sign of any event in the transcript is a
signed sum of at most $2^u$ path indicators, so its ordinary
rank is at most $2^u$. Adaptive tests of equality of
separate labels or of membership in an affine subspace of the
pair fit with $\rho=O(1)$. Indeed an affine system is an equality
of separate labels. A random two-bit linear hash of the labels
gives a rank-four sign and error at most $1/4$.

More generally let each question be an AND/OR/NOT circuit of
depth $D\ge1$ and fan-in at most $2^L$, $L\ge1$, with negations
free. Its leaves may test rectangles, equality of separate
labels, membership in an affine subspace of the pair, or
a comparison $u_1(x)\ge v_1(y)$ of real scores. By
\cite[Section~5.1, third rank estimate, and Corollary~5.2]{walsh} and the adaptive
observation bound it suffices to take
\[
               \rho=K_D L^{2D-1}(L+\lceil\log(n+1)\rceil)
\]
for a constant $K_D$ depending only on $D$.

\begin{corollary}\label{cor:prediction}
In Theorem~\ref{thm:length} take $u=1$, $b\ge2$, with $C$
sufficiently large. One and the same explicit extractor at
length $h+1-2b>0$ has the following properties for every
balanced Boolean predicate of its output.
\begin{enumerate}
\item Any predictor on the pair whose sign has complex
probabilistic rank at most $2^\rho$ succeeds with probability
in $[1/2-2^{-b},1/2+2^{-b}]$ on every admissible product source.
\item On every $2^{k_1}\times2^{k_2}$ submatrix, the sign of
the predicate evaluated on the extractor has complex
probabilistic rank greater than $2^\rho$.
\end{enumerate}
\end{corollary}

\begin{proof}
Take the prediction itself as the observation at parameter
$C'(\rho+1)$ by the one-question bound. This changes the
entropy requirement by at most an absolute factor.
With a fresh independent
uniform output the probability of agreement is exactly $1/2$.
For the second assertion suppose the submatrix has the stated
low rank. Extend the corresponding predicate from the submatrix
by mapping each outside row or column to a fixed inside one.
This preserves the rank bound and gives a perfect predictor on
the uniform product of the chosen sets.
\end{proof}

In particular, each family in the communication
polynomial hierarchy $\mathrm{PH}^{\mathrm{cc}}$ has a bound
$\rho=(\log n)^{O(1)}$ for all sufficiently large $n$.
Indeed, the rectangle formulas have constant depth and size at
most $2^{(\log n)^{O(1)}}$. Unfolding a bounded-depth circuit with
this fan-in preserves such a size bound. Thus any fixed depth and
size exponent admit a polylogarithmic entropy threshold for
negligible prediction advantage, by taking $b=\lceil\log^2(2n)\rceil$.
Here and below $b$ is an integer input. To choose it from
$n$ by integer arithmetic alone, one may instead square
$\lceil\log(2n)\rceil$ with the same asymptotic bounds.
For comparison, the inner product itself is constant on pairs
of orthogonal subspaces.

\subsection{Keeping the rest of a computation}

The same sum map works at a cut in either of two computations.
In the first, a machine generates the input. In the second, it
tries to predict the output. In both we can keep everything
the machine does after the cut.

A linear branching program queries a binary linear form at
each internal vertex and follows the edge labelled by the answer.
Take the span of all queries on paths to a vertex and the span
on all paths from it, including its own query in both. We use two conditions on a strongly
read-once program. At each reachable internal vertex the two
spans intersect in just the current query line. Across each
edge the past span at its tail and the future span at its head
intersect trivially.

\begin{corollary}\label{cor:cut}
Suppose $b\ge1$, $k_1+k_2\le n$ and $k_*\ge C(\Lambda+b)\mathcal R_n(k_*,0)$
for a sufficiently large absolute $C$.
There is an explicit map $F$ from $n$ bits to $m=k_1-2b-2$ bits
such that
\[
          \TV((V,F(Z)),(V,\U_m))\le 2^{-b-1}
\]
in the following two cases.
\begin{enumerate}
\item A machine starts at a fixed root and has at most $2^s$ states per layer.
It samples the emitted bit and next state using only the
current vertex and fresh randomness.
Its $n$-bit output $Z$ has min-entropy at least
$k_1+k_2+2d-1$, where $d=s+\lceil\log n\rceil+b+3$.
The view $V$ records the first vertex from which the remaining
output has min-entropy at most $k_2+d$, and the subsequent path
with its emitted bits.
\item On uniform $Z$, a strongly read-once linear branching
program with at most $2^{n-k_1-k_2-b-3}$ internal vertices
runs to a sink. The view $V$ records the first vertex from which
all remaining queries together span dimension at most $k_2$,
the edge used to enter it, if any, and the answers to all
queries reachable from it, including those off the path.
\end{enumerate}
\end{corollary}

\begin{proof}
Use the sum map of Theorem~\ref{thm:length} at $b+2$ with
$u=\rho=0$. This choice gives the public width $k_1-2b-2$.
It suffices, outside parts of total mass at most
$2^{-b-2}$, to write $Z=X+Y$ on each part with independent
summands of min-entropies at least $k_1,k_2$ and to generate the
view there from $Y$ alone, allowing fresh randomness.
Indeed the distance cannot increase under this operation, and
the two error contributions are each at most $2^{-b-2}$.

For the first cut follow Chattopadhyay and Liao~\cite[Lemma~4.2]{cl}.
Write $w_v$ for the largest probability
of a suffix from vertex $v$. Stop at the first $v$ with
$w_v\ge 2^{-k_2-d}$. The root is earlier and all sinks qualify.
Discard stopping events of probability $p_v\le 2^{1-d}$.
Their total mass is at most $n2^s2^{1-d}\le 2^{-b-2}$.
From any immediate predecessor still running, the chance of moving
to $v$ times $w_v$ is at most $2\cdot2^{-k_2-d}$, by considering
the two possible emitted bits. Thus $p_v w_v\le2^{1-k_2-d}$,
so $w_v\le2^{-k_2}$ on every retained part. Conditional on
stopping at $v$, the prefix is independent of the whole future
path. Given the suffix, sample that path conditionally. On each retained
part $p_vw_v>2^{1-k_2-2d}$ by the stopping and discard rules.
Thus every prefix has conditional mass at most $2^{-(k_1+k_2+2d-1)}/(p_vw_v)
\le2^{-k_1}$. Pad them in complementary positions.

For the second cut follow~\cite[Definitions~1 and~2, Lemma~30]{clprog}.
The future span decreases by inclusion along every edge and
is zero at a sink. Thus each run crosses once unless the root
already qualifies. At the tail of a crossing edge this span has dimension
at least $k_2+1$. It meets the span of all past queries through
the tail in at most the current query line. Thus this past span
has dimension at most $n-k_2$. It is disjoint from the future
span at the head.
Complete them to complementary spaces of dimensions $n-k_2,k_2$
in the dual. The first coordinates determine passage through the
edge and the last determine every answer in the view. For a cut at the
root use the same decomposition with no past queries. In the
corresponding input basis, the last $k_2$ bits thus remain uniform
and independent. Drop parts with fewer than $2^{k_1}$ choices
for the first bits. If the program has $S$ internal vertices and
the cut is below the root, the lost mass is at most
$2S\,2^{k_1+k_2-n}\le2^{-b-2}$.
\end{proof}

In particular the program has absolute correlation at most
$2^{-b}$ with every balanced Boolean function of the output, since
both agreement and disagreement have ideal probability $1/2$.
For all large $n$, taking $b=\lceil\log^2(2n)\rceil$ and $k_1=k_2=C'\Lambda^6$
with $C'$ sufficiently large
gives this bound for size $2^{n-2C'\Lambda^6-b-3}$.
For a source of min-entropy $K$ generated in space $s$, keeping this $b$ and
$k_2=C'\Lambda^6$ and taking $k_1=K-2d+1-k_2\ge k_2$ gives
$K-2s-O(\log^6(2n))$ output bits. When $K-2s\ge\delta n$ one
can instead take $k_1,k_2$ and $b$ to be suitable positive fractions
of $n$, obtaining exponentially small error.

\subsection{Two ways to obtain the seed}
In Theorems~1.4, 5.2 and~7.5 and Lemma~5.3 of~\cite{dg},
Doron and Goodman use simultaneous regularity of characters to reduce extraction
on products to extraction on affine sources. See also
Li's affine regularization~\cite[Theorem~2.30]{li26}.
Doron and Goodman also deduce rapid mixing from spreadness
\cite[Theorems~1.6 and~6.14]{dg}. Here we use a repetition
estimate from~\cite[Theorem~1.5]{ad}. It controls every atom
of the sum of independent copies in terms of collision entropy
on quotients.

Cao, Qi and Wang~\cite[Theorems~1.1--1.2 and Corollary~1.4]{cqw}
and Kominers and Thaler \cite[\mbox{Theorems~1.1--1.2}]{kt}
proved rigidity results for the Walsh matrix and separated
inner product from the communication polynomial hierarchy.
See also Williams~\cite[Theorems~1 and~3]{williams}.
We use the correlation form of rigidity~\cite[Theorem~1.2]{walsh}.
Section~\ref{sec:slope} gives a version for nonuniform inputs
and approximation in their own product law. By projecting the
two labels in succession we need only a surplus in the
\emph{sum} of their entropies. We can therefore repeat just one input.
The other need only have enough entropy in the relevant
linear image.

Theorem~\ref{thm:seed} supplies a short seed from the sum of the
two inputs. Its proof occupies Sections~\ref{sec:reads}--\ref{sec:cover}.
At low entropy the sum itself selects a linear projection to
raise the entropy rate. Conditioning on the choice could destroy
independence. Instead we keep the selection event inside the
Walsh estimate as a test. For several evaluations we must test
all the choices together, even when some words agree.
Section~\ref{sec:selector} approximates the indicator of the
joint event by a polynomial of low total degree in the empty-row
indicators, with coefficients of low rank.
Section~\ref{sec:affine} handles the parities
that escape the Walsh bound. It groups them to deal with one
other evaluation, then uses linear reads to handle longer lists.

At high entropy rate we can add the answers for a short list
of projections. Only one needs to work on each pair of pieces,
and we choose it in the proof alone. This gives the second
term in $\mathcal R_n$. In place of Sections~\ref{sec:tags}
and~\ref{sec:selector} we use constant-degree dimension expanders.
Lemma~\ref{lem:grid} constructs them over every field by varying
the order in which Gaussian elimination selects its pivots.

\subsection{From a short seed to the last bit}
Taking Theorem~\ref{thm:seed} and the linear reads of
Lemma~\ref{lem:shortreads} as given, one can go straight to
Section~\ref{sec:cells} for the length bound or to
Section~\ref{sec:code} for the codes.

\begin{center}
\HouseTableSize
\begin{tabular}{@{}lll@{}}
\toprule
Question & Main step & Sections\\
\midrule
How many bits? & Count inputs in a cell & \ref{sec:cells}--\ref{sec:converse}\\
What do changes reveal? & Center the first answer & \ref{sec:reports}--\ref{sec:strict}\\
What if one input is dense? & Use a field inverse & \ref{sec:dense}\\
What is the limiting error with changes? & Subdivide each cell & \ref{sec:curve}\\
What does communication cost? & Prescribe the seed & \ref{sec:code}\\
\bottomrule
\end{tabular}
\end{center}

A moment of the cell count selects an ordered tuple. We specify
the other points by addresses within fibers on each side of
one distinguished pair. This pair still ranges over the full
product, so a rare observation costs no conditional entropy.
Four moments suffice for the usual length $h-u-2b+2$.
When one input is nearly uniform, Section~\ref{sec:poles}
instead places the preimages of each output on a line, except
for a short prefix. Along a line a quadratic form needs only
three coefficients, which lets us handle many preimages at once.

With changed evaluations we need a strict improvement in a second
moment estimate. We bias one bit of the seed so that integrality
of the cell counts rules out equality in Cauchy--Schwarz.
For the limiting error we use one more seed to distribute the
points of a cell among small bins. Coding presents a different
problem. The error bound must hold on every message fiber,
so we arrange that prescribing the seed leaves the fraction
of inputs encoding a given message unchanged.

\section{The short seed}\label{sec:seed}
Our first aim is a short output that is nearly uniform even
alongside evaluations at other sums. These evaluations may
share all their randomness with the first. We bound the error
on the event that no other sum equals the first, without
conditioning on that event. This distinction matters later,
when we compare several points in a cell of very small mass.

Let $Z_0=X+Y$ and $Z_i=f_i(X)+g_i(Y)$ for $1\le i\le r$, where
the changes are arbitrary. For a function $G$ on $\bits^n$ put
\[
 \bar G=(G(Z_i))_{i=1}^r,\qquad
 \mathcal J=\ind_{\{Z_i\ne Z_0\text{ for }1\le i\le r\}} .
\]
Write $\law_w$ for the measure obtained by giving each outcome
its probability times $w$, without normalization. We use half
the $\ell^1$ distance also for signed measures.

\begin{theorem}\label{thm:seed}
For $a,d,k\ge1$, $R,\rho\ge0$ write
\[
 T=R+1,\quad P=\Lambda+a+d,\qquad
 \mathcal B(T,\rho)=T^4a_T\mathcal R_n(k,\rho) .
\]
If $C P\mathcal B(T,\rho)\le k\le n$, an explicit
$G:\bits^n\to\bits^d$ has the following property.
For independent sources of min-entropy at least $k$, $0\le r\le R$
and $w=\mathcal J\omega(X)F(X,Y)$, we have
\[
 \TV\big(\law_w(Y,\bar G,G(Z_0)),\law_w(Y,\bar G,\U_d)\big)
             \le 2^{-a}
\]
for every function $\omega:\bits^n\to[-1,1]$ and every product $F$ of at
most $T$ signs. For each sign we require probabilistic rank
at most $2^{(\rho+1)z}$ at error $2^{-z}$ for some integer
$4\le z\le P$. The same map works with
$X,Y$ interchanged.
\end{theorem}

A test can use $Y$ and the outputs. The weight $\omega(X)$
depends only on $X$ and must be fixed across all values of $Y$.
For pairs we apply the theorem on disjoint coordinates, so that
the sum records the whole pair. The corresponding entropy cost
changes by an absolute factor. For fixed $R,\rho$ the hypothesis
costs $O((\Lambda+a+d)\Lambda^4)$, and just $O_\delta(\Lambda+a+d)$
if $k\ge\delta n$.

The first construction has three steps. An index computed from the sum
chooses a linear projection to about half the available entropy.
Inside the projection, field multiplication gives a string of
quadratic bits. The other evaluations can still predict some
parities of this string. To defeat one competing evaluation we
arrange these parities in cosets. To deal with many, we use
linear reads and count which failed tests can coexist. The index
event itself must admit low-rank approximation throughout.

\section{Extracting with a supplied seed}\label{sec:reads}

We use two properties of the same field evaluation. A short list
cannot capture many evaluations of a high-entropy word. Also,
for each evaluation point the map on the word is binary linear.
Linearity will let us run an adaptive computation on a sum while
analyzing its two inputs separately.

Call a degree admissible if it has the form $2q$ with $q=3^j$,
$j\ge0$. The ratio of consecutive admissible degrees is three.
For each we represent the binary field in the power basis
modulo $X^{2q}+X^q+1$. To see irreducibility, notice that the roots
have order $3q$ and the order of $2$ modulo $3q$ is $2q$.
Indeed $4^{3^j}-1$ has $3$-adic valuation $j+1$
by induction on cubing, and the order is even
already modulo three. Thus the Frobenius orbit has size $2q$.
Multiplication needs only convolution and reduction. For an
extension of degree $3^i$ over this field adjoin a $3^i$-th
root of the basis generator. Substitution gives the same
trinomial with $q$ replaced by $3^i q$, so the relative
degree is as claimed.

\subsection*{Bounding the list}
Write $q(t)=3^{\lceil\log_3 t\rceil}$ and $E(t)=2q(t)$, so that
$2t\le E(t)<6t$.
For admissible $e$, view a string of length at most $n$ as a
polynomial $f$ over $\F_{2^e}$ with binary coefficients.
Fix the length and take $g(Z)=Z^{q(n)}-\theta$, where $\theta$ is
the power basis generator. The extension observation proves
that $g$ is irreducible.
For $1\le u<e$ and $\ell\ge1$ put
\[
 P_z(f)=\left(\left(f^{2^{uj}}\bmod g\right)(z)\right)_{0\le j<\ell},
       \qquad z\in\F_{2^e}.
\]
This binary linear \emph{folded projection} has index degree $e$,
stride $u$ and width $e\ell$, with symbols in increasing order of $j$.
Suppose the lists $\mathcal L_z$ of possible answers contain
fewer than $2^{u\ell}$ entries in total. Then at most $2^{u\ell}$
strings have more than $u\ell\,2^u q(n)$ hits.

Indeed, replace each listed element in each coordinate by its
$u$ successive powers $x,x^2,\ldots,x^{2^{u-1}}$. By the interpolation argument in the proof of
Theorem~3.3 of Guruswami, Umans and Vadhan~\cite{guv},
a nonzero multilinear polynomial in $u\ell$ variables vanishes
on the resulting lists. Substitute the $\ell$ remainders
and their powers, taking powers \emph{after} reduction and
without any further reductions. The degree is below
$u\ell\,2^u q(n)$. Too many hits give the zero polynomial.
Reducing this identity modulo $g$ makes $f$ a root of one
fixed nonzero polynomial of degree below $2^{u\ell}$. Indeed
the variables become powers of $f$ with exponents
$2^0,\ldots,2^{u\ell-1}$, so distinct multilinear monomials
give distinct exponents by binary expansion. Distinct strings
give distinct residues. In particular,
for entropy at least $k$ and independent uniform $z$,
\begin{equation}\label{eq:folded}
 \Pr[P_z(f)\in\mathcal L_z]\le
       u\ell\,q(n)2^{u-e}+2^{u\ell-k}.
\end{equation}

\subsection{Reading staggered columns}
Here a strong seeded extractor with error $\delta$ means a family
$E_s$ for which $(S,E_S(X))$ has distance at most $\delta$ from
$(S,\U_j)$ for an independent uniform seed $S$, answer length $j$
and every permitted input law. A \emph{linear read} has each $E_s$
binary linear. Spare seed bits may be ignored.

\begin{lemma}\label{lem:shortreads}
Let $V\ge\Lambda$. At entropy $K\le n$ and error $2^{-V}$ there
are explicit linear reads with the following parameters.
\[
\begin{array}{lll}
 \text{Output} & \text{Hypothesis} & \text{Seed length at most}\\
 j & K\ge\max(10j,j+4V) & 2^{150}V\\
 K-8V & K\ge 8V & O(V(1+\log(K/V))).
\end{array}
\]
\end{lemma}

For comparison, the linear extractor of Chattopadhyay, Goodman
and Liao, in the form of~\cite[Lemma~3.13]{cl} or
\cite[Theorem~2.13]{lz26}, uses
$O(V(1+\log^2(1+j/V)))$ seed bits at entropy $O(j+V)$.
Take the tuning parameter there to be $\lceil j/V\rceil$ for
$j\ge1$. In our first line the seed cost is independent of $j/V$.

We first raise the entropy rate to a large constant
and arrange the result in rows. If we read one column at a time,
the missing entropy might all fall on a few columns. We start
the rows at different offsets. We shall show that each column
then has high entropy even given all the earlier columns. The
same independent multiplier can therefore be used on every
column.

\begin{proof}
\proofstep{Choosing correlated offsets}
We need $R$ correlated choices among $m$ offsets for a power
of two $m$. They will be uniform projections of a stationary
walk with norm at most $2^{-20}$ off constants. Here and below
a projection to the offsets has equal fibers.

Use the zig-zag product of Reingold, Vadhan and Wigderson~\cite{zig},
as in Sections~3.1--3.2 and Proposition~5.3 there.
For the base graph we use the small-bias construction of
Alon et al.~\cite{aghp}, specifically Construction~3, Proposition~3
and the second remark after it.
Put $D=2^{36}$. On $D^8$ vertices take
the $D$ translations by $(x y^i)_{0\le i<16}$ for $x,y$ in
the field of degree $18$. The normalized walk has norm
$\lambda\le15/2^{18}$ off constants. Indeed a nontrivial
character averages to zero over $x$ except at the roots of
a nonzero polynomial in $y$ of degree at most $15$.

Start with the complete walk with loops on $D^2$ vertices.
Given a $D^2$-regular walk $G$ of norm at most $1/4$ off
constants, take two independent copies of its square.
At each vertex of this product attach a label for one of its
$D^8$ edges. Move the label by a translation, traverse the
indicated edge replacing its label by the reverse label, and
move that label by a second translation. The resulting walk
is again $D^2$-regular. Replacing each translation average by
uniform averaging changes the operator by at most $2\lambda$
in norm. The middle step is a permutation and the doubly
averaged walk acts on vertex means by $G^2\otimes G^2$.
Thus the new norm off constants is at most $1/16+2\lambda$.
Reverse labels are obtained by reversing the steps.
Stop at the first size at least $m$, project by truncation
and use ten steps per move. All sizes are powers of two, so
truncation gives equal fibers. Retaining the full walk coins
instead of just the projected offsets does not change the
distance, since given the offsets these coins are independent
of the input and the other seeds. The initial vertex needs
$O(1+\log m)$ bits, at most $360+2\log m$, and each move
needs $720$. The recursion has depth $O(\log(2+\log m))$
with four recursive edge operations per level.

\proofstep{Shifting the rows}
Take $R\ge64$ divisible by $16$ and put
\[
 Q=2^{12},\quad g=512,\quad \alpha=2^{-64},\quad B=2^{-32}R .
\]
Let $M/2\le M_0=Qm\le M$. Suppose $X$ consists of $R$ rows
of $M+M_0$ letters of $g$ bits with total min-entropy at least
$(1-\alpha)N$, where $N=R(M+M_0)g$. Independently of $X$ take
independent uniform $C_r\in\{0,\ldots,Q-1\}$ and an independent
walk giving $L_r\in\{1,\ldots,m\}$. In row $r$ read the $M$
letters starting at $C_rm+L_r$.

Fix $0\le t<M$, let $A$ be the column at offset $t$ and $P$
all earlier columns. We claim that
\begin{equation}\label{eq:stagger}
       \Pr\big[\Pr[A=a\mid C,L,P]\big|_{a=A}>2^{-Rg/3}\big]
                      \le2^{-B}.
\end{equation}
Suppose otherwise and condition on this exceptional event.
Until stated otherwise we work in this law. Its relative
entropy from the original product law is at most $B$ bits.
Consequently, writing $H$ for Shannon entropy,
\[
 H(A\mid C,L,P)\le Rg/3,\quad
 H(X\mid C,L)\ge(1-\alpha)N-B,\quad
 H(C\mid X,L)\ge R\log Q-B.
\]
The first counts possible answers, the others use the chain
rule and the original atom bounds. For the same reason
$I(X;C,L)\le B$.

Choose a set $J$ of $3R/4$ rows with
\[
 \sum_{r\in J}d_r\le3B,\qquad
 d_r=\log Q-H(C_r\mid X,L,C_{J\setminus\{r\}}).
\]
Indeed reveal the $C_r$ in random order given $X,L$.
The expected deficits are nondecreasing and sum to at most
$B$, so at position $3R/4$ the expected deficit is at most
$4B/R$. Given the first $3R/4$ indices as a set, the last
is uniform on it.

Put $u_r=C_rm+L_r+t$ and $v_r=(C_r+1)m+t$. To predict a
letter in row $r\in J$, give the predictor the following data $W_r$:
$C_{J\setminus\{r\}}$, all rows outside $J$, each earlier row
$j\in J$ through position $v_j$, and each later row in full.
Then
\begin{equation}\label{eq:column}
 \sum_{r\in J} H(X_{r,u_r}\mid W_r,C_r,L,X_{r,<u_r})
                       \le Rg/3+B .
\end{equation}
To see this, condition $A_J$ on all starts, the rows outside
$J$ and $P_J$. This gives $P$, so the entropy is at most $Rg/3$.
Forgetting $C$ outside $J$ costs at most $I(X;C_{\bar J}\mid C_J,L)
\le B$, since the arrays retained are functions of $X,C_J,L$.
Expand in increasing row order. In the $r$th term of~\eqref{eq:column}
the conditioning data determine $P_J$ and every earlier letter
of $A_J$, since $v_j\ge u_j$. The extra information about later rows
lets us read the unused suffixes in reverse row order below.

\proofstep{Prediction on unused suffixes}
Write $p_{r,s}$ for the law of $X_{r,s}$ given $W_r,X_{r,<s}$.
Add $C_r$ for $p^+_{r,s}$, add $L$ instead for $q^-_{r,s}$
and add both for $q_{r,s}$. Fix arbitrary versions on null
contexts. With $\mathsf D$ denoting relative entropy in bits,
\begin{equation}\label{eq:predict}
 \sum_{r,s}\E \mathsf D(q_{r,s}\Vert q^-_{r,s})\le3B,\qquad
 \sum_{r,s}\E \mathsf D(p^+_{r,s}\Vert p_{r,s})\le3B,
\end{equation}
where $r$ ranges over $J$. For fixed $r$ each sum over $s$
is the conditional information of the row about $C_r$.
It is at most $d_r$, since $W_r$ uses only $X,C_{J\setminus\{r\}}$.

After the end $v_r$ of the selected interval we also have
\begin{equation}\label{eq:unused}
 \begin{split}
 \sum_r\E\sum_{s>v_r}\mathsf D(q_{r,s}\Vert p^+_{r,s})&\le B,\\
 \sum_r\E\sum_{s>v_r}(g-H(q_{r,s}))&\le\alpha N+B .
 \end{split}
\end{equation}
Indeed fix $C_J$ and expose all letters except these suffixes.
Reconstruct the suffixes in \emph{decreasing} row order, each
from left to right. The context at each step gives exactly
$p^+$ without $L$ and $q$ with it. Thus the first sum is
bounded by $I(X;L\mid C_J)$, the second by $N-H(X\mid C_J,L)$.

We use $\TV^2\le\mathsf D$, which follows by grouping according
to which probability is larger and using the lower bound $4$
on the second derivative of binary relative entropy in its
first argument. By the triangle inequality through $q,p^+$,
\[
     \sum_r\E\sum_{s>v_r}\TV(q^-_{r,s},p_{r,s})^2\le21B .
\]
Here is how to use the suffix information at the target
itself. In row $r$ mark a subset of $\{0,\ldots,Q-1\}$ using only
$X,L,C_{J\setminus\{r\}}$. Call its largest element the last mark,
if it exists. The expected number of rows
in which $C_r$ is the last mark is at most
$|J|/Q+\sqrt{3|J|B}$ by comparison with uniform and
Cauchy--Schwarz applied to the $d_r$.

First mark $c$ if $\TV(q^-_{r,s},p_{r,s})>1/128$ at
$s=cm+L_r+t$. This rule omits $C_r$. A marked hit which is
not last gives a later mark in the suffix. Using
\eqref{eq:predict} to pass from $q$ to $q^-$ gives
\[
 \sum_r\E\TV(q_{r,u_r},p_{r,u_r})
  \le 2\sqrt{3|J|B}+|J|/128+|J|/Q+128^2\cdot21B<R/64 .
\]

\proofstep{Counting weak positions}
Call position $s$ weak when $p_{r,s}(X_{r,s})>2^{-3g/4}$.
Keep the prediction tables from the conditioned law fixed,
even when returning to the original law. In row $r$ the weak
positions depend only on $X,C_{J\setminus\{r\}}$.
If the set of weak letters has probability $a$ under
$q=q_{r,s}$ then
\[
              a\le16(g-H(q))/g+2^{-g/8}.
\]
Indeed its size is at most $2^{3g/4}$, so
$g-H(q)\ge ag/4-H_{\rm bin}(a)\ge ag/16$ when $a\ge2^{-g/8}$,
where $H_{\rm bin}$ is binary entropy.

Now mark $c$ if more than $2^{-20}m$ positions in
$(cm+t,(c+1)m+t]$ are weak. Again the rule omits $C_r$.
By the last-mark bound and~\eqref{eq:unused} the expected
number of marked hits is at most
\[
       |J|/Q+\sqrt{3|J|B}+
       \frac{16(\alpha N+B)+N2^{-g/8}}{2^{-20}mg}<R/256,
\]
using $N\le3RQmg$. For the unmarked intervals return
temporarily to the original law. Fix $X,C_J$. The weak
positions in each unmarked selected interval pick out at
most a $2^{-20}$ fraction of the walk vertices. Use empty
sets elsewhere. The probability of at least $R/16$ hits is
at most $2^R(2^{-19})^{R/16}$. Indeed between any two
prescribed times the walk operator restricted to the two
sets has norm at most $2^{-20}+2^{-20}$ by splitting off
the constant projection. The endpoint vectors together
contribute at most $2^{-20}$. Sum over choices of times.

Conditioning back increases this probability by at most $2^B$.
Thus $\sum_r\Pr[u_r\text{ weak}]<R/8$.
For two laws $q,p$ and the weak letters $E_p$ of $p$,
\[
 H(q)\ge H(p)-1-g\TV(q,p)
       \ge (3g/4)(1-q(E_p))-1-(7g/4)\TV(q,p).
\]
The first inequality couples the letters with disagreement
$\TV(q,p)$ and describes a differing letter in $g$ bits.
For our predictions at $u_r$ the mean of $q(E_p)$ is the
weak-hit probability. Thus the left side of~\eqref{eq:column}
is at least
\[
       (3g/4)(3R/4-R/8)-3R/4-(7g/4)(R/64)>Rg/3+B .
\]
This proves~\eqref{eq:stagger}.

\proofstep{Choosing a read for each output length}
If $j\le2^{144}V$, evaluate the input polynomial at a uniform
element of degree $f=E(j+4V)$, multiply by an independent
uniform element and keep $j$ bits. For independent inputs
of the same law, collision with shared seed has probability
at most $2^{-K}+n2^{-f}+2^{-j}$. The terms cover equal inputs,
a root of their difference and multiplication of a nonzero
difference. Cauchy--Schwarz gives distance at most
$\tfrac12\sqrt{2^j(2^{-K}+n2^{-f})}\le2^{-V}$ with the seed retained.

Otherwise take
\[
 R=2^{40}V,\qquad M=\lceil4j/(Rg)\rceil,\qquad
 M_0=2^{\lfloor\log M\rfloor},\qquad m=M_0/Q .
\]
Here $4j\le N\le8j+2Rg$. In~\eqref{eq:folded} take
$e=E(2^{71}V)$, $u=e-16V$ and $\ell=\lceil N/e\rceil$.
Truncate the result to $N$ bits. At each seed mark answers
of mass above $2^{-(1-\alpha)N}$. Restoring the omitted
bits gives fewer than $2^{u\ell}$ list entries since
\[
            e+(1-\alpha)N+e\ell-N<u\ell\le9j .
\]
Indeed $16V/e\le\alpha/16$ and $e\le\alpha N/128$.
Cap the masses at the marking threshold and redistribute
the excess under the cap. The total capacity is $2^{\alpha N}$,
and this costs at most $2^{-10V}$ on average by~\eqref{eq:folded}.
At each seed the resulting array has min-entropy at least
$(1-\alpha)N$.

Read the staggered columns and hash each to $Rg/4$ bits
using the \emph{same} fresh multiplier in degree $E(Rg)$,
padding by zeros before multiplication. Condition on the
starts and all earlier raw columns. Cap each atom at
$2^{-Rg/3}$ and redistribute the excess under the cap.
By~\eqref{eq:stagger} this costs at most $2^{-B}$ on average.
The hash contributes at most $2^{-Rg/24}$ by collision
counting. The multiplier is still independent and can be
retained to compute all earlier hashes. Replace the columns
from last to first. Since $B=256V$ and $M\le n$, the total
error is below $2^{-V}$. Truncate to $j$ bits. The seed uses
at most $e+12R+360+2\log m+720R+E(Rg)$ bits. In both cases
it fits the first bound and the map at fixed seed is linear.

\proofstep{Reading the rest}
For the second assertion, after reading $i$ bits put $R=K-i$.
Conditionally on any preceding seeds and the output so far,
entropy $R-2V$ remains except on total mass $2^{-2V}$. Indeed
discard outputs of conditional probability below $2^{-i-2V}$.
While $R>60V$, read $\lfloor R/20\rfloor$ bits at this residual
entropy and precision $2V$ with a fresh seed. There are
$O(1+\log(K/V))$ such steps. Finish with $R-8V$ bits by the direct
polynomial read in degree $E(R+10V)$, using the same collision
bound at entropy $R-2V$. Replacing the answers from last to first
costs at most $2n\,2^{-2V}\le 2^{-V}$. The lengths are deterministic, and each step uses $O(V)$ seed bits.
All the exponents in the field computations have polynomial
bit length, and the remainders need only polynomially many
squarings and reductions.
\end{proof}

\section{A Walsh estimate for nonuniform inputs}\label{sec:slope}

The projection chosen by the algorithm depends on the sum of the
two inputs. To keep track of that choice we need a version of the
inner product estimate in which a low-rank matrix may be wrong
on a small fraction of the source distribution. There is no
bound on the size of its entries there.

Take independent finite inputs $X,Y$ with binary labels $x=x(X)$
and $y=y(Y)$ in dual spaces of dimension $m$.
\subsection{From spread to correlation}
Say that a law on an $m$-dimensional binary space has slope
at least $\alpha$, $0<\alpha\le1$, if every coset of every
codimension-$j$ subspace has mass at most $2^{-\alpha j}$. A surjective linear image retains the same slope bound.
Say a real table $F(X,Y)$ admits $(D,s)$ approximation if for
each integer $k\ge s$ it agrees with a complex matrix of rank
at most $2^{Dk}$ except on mass at most $2^{-k}$.
Here $D,s\ge1$ are real.

\begin{lemma}\label{lem:slope}
Let $y$ have slope at least $\alpha$ and let $x$ have
min-entropy at least $L>0$. Suppose $|F|\le1$ admits
approximation with parameters $(D,s)$ in the product input
law. For any integer $h\ge s$ we have
\[
       \big|\E F(X,Y)(-1)^{x\cdot y}\big|\le 2^{-h}
         \quad\text{if}\quad
       L\ge C hD^2\alpha^{-1}\log(2m/L).
\]
\end{lemma}

\begin{proof}
\proofstep{Repeating the labels}
For a label $y$ and a subspace $U$ write $q_U y$ for its image
modulo $U$. The collision entropy $H_2$, the negative logarithm
of the sum of the squared masses, satisfies
$H_2(q_U y)\ge\nobreak\alpha(m-\dim U)$ by the largest atom bound.
Consequently
\[
           \min_U\{\dim U+\alpha^{-1}H_2(q_U y)\}=m .
\]
Apply the repetition theorem~\cite[Theorem~1.5]{ad} to this
one variable with group exponent two and $s=1/\alpha$.
For an absolute $A$ the sum of $p$ independent
copies has min-entropy at least $(1-A2^{-p\alpha/2^A})m$.
Thus an even $p=O(\alpha^{-1}\log(2m/L))$ suffices for
min-entropy at least $m-L/2$. We only repeat the side where
we assume a slope bound.

\proofstep{Projecting twice}
Suppose $H_\infty(x)+H_\infty(y)\ge m+d$. Let $Z$ be bounded by
one, agreeing with a matrix of log rank $D'K$ except on mass
$2^{-K}$, with $D'\ge1$ and $K\ge256$. We claim that
\begin{equation}\label{eq:surplus}
    \big|\E Z(-1)^{x\cdot y}\big|\le2^{-K/100}
         \quad\text{if}\quad d\ge C(D')^2 K .
\end{equation}

For a binary law of min-entropy $k$, there is a linear projection
to $t$ bits within $2^{(t-k)/2}/2$ of uniform in variation distance.
Indeed the expected collision probability over random linear maps
is at most $2^{-t}+2^{-k}$, and one applies Cauchy--Schwarz.
When the resulting error is below $1/2$ the projection is surjective.

Project the first
label to $t=\lfloor H_\infty(x)-d/4\rfloor$ bits in this way.
Choose dual coordinates with
\[
             x\cdot y=a\cdot b+a'\cdot b',\qquad |a|=|b|=t,
\]
where $a$ denotes that projection. Discard values of $b'$ of mass
below $2^{-(m-t)-d/8}$, at total cost $2^{-d/8}$. Given any other
$b'$, the min-entropy of $b$ is at least
\[
  H_\infty(y)-(m-t)-d/8\ge 5d/8-1\ge d/2.
\]
The second phase is now a row sign. Replace the law of $a$ by
uniform at cost at most $2^{-d/8}$ in the expectation, retaining
the conditional law of the original input at each $a$.

At this fixed $b'$ project $b$ to $l=\lfloor d/4\rfloor$ bits,
again at distance at most $2^{-d/8}/2$. Use dual coordinates on the
uniform $a$ and condition on its complementary $t-l$ coordinates.
The new complementary phase is a column sign, and the remaining
$l$ coordinates on the first side are uniform. Replace the
projected second label by uniform at cost $2^{-d/8}$, retaining
the original conditional law. For missing labels put zero rows
or columns in both matrices. At discarded $b'$ use zero matrices.
Sample one independent representative
per label. We now have an average of estimates on the uniform
$l$-dimensional square. The complementary signs multiply the
corresponding rows or columns of both tables. The mean correlation
changes by at most $3\cdot 2^{-d/8}$ and the mean disagreement
is at most $2^{-K}+3\cdot 2^{-d/8}\le2^{1-K}$. Both statements
use bounded functions, the latter only a disagreement indicator.
The lifted rank is unchanged or smaller. Except on lifts of
total weight at most $2^{1-K/2}$ the discrepancy fraction is at
most $2^{-K/2}$. With $l=\lfloor d/4\rfloor$ the overlap
bound~\cite[Theorem~1.2]{walsh} applies at $K/2$ since $D'K\le\sqrt{Kl/16}$ and
$K/2\le l$. The bound $2^{1/2-3K/128}$ for those correlations,
plus the exceptional and projection costs, proves~\eqref{eq:surplus}.

\proofstep{Repeating one input}
We need to approximate a product at many pairs of inputs.
These errors may be completely dependent along a column.
We adapt the truncated product of \cite[\mbox{Theorem~4.1}]{walsh}.
Suppose $F$ admits approximation with parameters $(D,s)$ in the current law, and take
an integer $a\ge s$ and any $p\ge1$. There exists a column set
$G$ of mass at least $1-2^{-a}$ such that
\[
       F_p(X_1,\ldots,X_p,Y)
             =\ind_G(Y)\prod_{i=1}^p F(X_i,Y)
\]
admits approximation with parameters $(15D,pa)$ for the column and $p$ independent
copies of the row.

For each $j\ge0$ take an approximant $M_j$ at exponent $6(a+j)$.
Remove columns on which the conditional error probability exceeds
$2^{-4(a+j)}$ for some $j$. Their mass is at most
$\sum_{j\ge0}2^{-2(a+j)}\le\nobreak2^{-a}$. These are the only removals
and work for all requested precisions at the next step.

Set $M_{-1}=0$. At precision $k\ge pa$ use
\[
       \ind_G(Y)\sum_{j_1+\cdots+j_p\le k}
               \prod_i (M_{j_i}-M_{j_i-1})(X_i,Y)
\]
with nonnegative indices. There are at most $2^{k+p}$ terms,
each of log rank at most $6D(pa+k)+p$, so the indicated rank
bound follows. At a fixed surviving column let $J_i$ be one
plus the largest erroneous level for row $X_i$ through $k$, or
zero if all levels are correct. Then
\[
   \E[2^{2J_i}\mid Y]\le
           1+\sum_{j\ge0}2^{2(j+1)-4(a+j)}\le 2.
\]
These variables are independent given the column, because the
rows are independent. Thus $\Pr[\sum_i J_i>k\mid Y]\le2^{p-2k}$.
Otherwise the final matrices are correct. On expanding their
product by telescoping, every omitted term contains a vanishing
difference. Thus the truncation is exact there.

\proofstep{Taking the power}
Use the preceding estimate with the roles exchanged, repeating
$Y$ and deleting exceptional rows at $a=h+2$. Write
$\gamma=|\E F(-1)^{x\cdot y}|$. Jensen's inequality gives
\[
   (\gamma-2^{-a})_+^p
       \le\E F_p(Y_1,\ldots,Y_p,X)(-1)^{x\cdot\sum_i y_i}.
\]
The original laws are unchanged since we set the product to
zero on the deleted rows. The label entropies now sum to at
least $m+L/2$. Use~\eqref{eq:surplus} with $K=256pa$ and
$D'=15D$. This gives $\gamma\le 2^{-a}+2^{-2a}\le 2^{-h}$.
\end{proof}

\subsection{Products of observations}\label{sec:obsprod}
A pointwise version of the same truncation explains the choice
of precision in~\eqref{eq:levelrank}. Suppose each of $p$ signs
has probabilistic rank at most $2^{Dz}$ at error $2^{-z}$ for
some integer $4\le z\le a$, possibly different for each sign,
and $D\ge1$. At every integer $k\ge pa$ their product has
probabilistic rank at most $2^{O(Dk)}$ at error $2^{-k}$.

Indeed for precision $q\ge z$ take the least odd number $l$
at least $4q/z$ of independent predictions and apply multilinear
majority. Fix a correct majority. The polynomial is constant on
the sign cube of the remaining entries, hence by multilinearity
also for arbitrary complex values of those entries. Failure has probability at
most $2^l2^{-zl/2}\le2^{-q}$. In the multilinear expansion,
each subset of $j$ predictions contributes rank at most $2^{Dzj}$.
Summing over subsets gives rank at most $(1+2^{Dz})^l$, hence
log rank at most $l(Dz+1)=O(Dq)$. Now use independent coins for
the different factors at precisions $6(a+j)$ and the truncated
product above, with no column deletion. At each fixed entry
the last-error indices $J_i$ are independent with
$\E 2^{2J_i}\le2$. Thus the same proof applies. The tests may
depend on both arguments in an arbitrary way.

\section{Separating repeated evaluations}\label{sec:affine}
Let two inputs $X,Y$ carry $j$ words $U=(U_0,\ldots,U_{j-1})$,
each of $l$ bits. For now these can be arbitrary functions of
the pair. We distinguish word zero. The others, called rivals,
may even be copies of it. The algorithm uses advice of the form
\[
     (t_i,A_i),\qquad t_i=\pr_p U_i,\qquad
     A_i=A_i^X(t_i,X)+A_i^Y(t_i,Y)\in\bits^p .
\]
Call the advice valid when no rival advice equals the
distinguished one.

Let $\nu$ be a nonnegative measure of mass at most one on the
pairs, and let $\nu'$ be a signed measure with $|\nu'|\le\nu$.
All weights and tests in this section are real.
At each $X$ suppose a set $S_X$
of frequencies on the tuple contains zero. For each frequency
$\xi$, each $\mu=\nu,\nu'$ and arbitrary separate weights
of modulus at most one assume
\begin{equation}\label{eq:freq}
 \left|\int \ind_{\{\xi\notin S_X\}}\omega(X)\tau(Y)
                      (-1)^{\xi\cdot U}\,d\mu\right|\le 2^{-h}.
\end{equation}
Write $mS_X$ for sums of $m$ members. The second hypothesis
is that $JS_X$ contains no nonzero frequency confined to
word zero, for every $X$ on the support.

\begin{lemma}\label{lem:advice}
Let $1\le j\le T\le n$, $p\ge\Lambda$, $1\le d\le p$.
There are lengths $l,h=O(T^{3/2}p)$, $h\ge 100Tp$,
$J=O(T^{3/2})$, and an explicit map $C$ from one $l$-bit word
and its advice to $d$ bits with the following property.
Put $C_i=C(U_i,(t_i,A_i))$. Under these hypotheses,
for $|b_Y|\le1$ of mean zero in its first argument at every
fixed choice of the others,
\[
 \left|\int\ind_{\{\text{valid}\}} b_Y(C_0,\ldots,C_{j-1})\,d\nu'\right|
       \le 2^{-100p}\nu(1)+2^{-h/3}.
\]
\end{lemma}

We follow the two steps in the affine correlation breaker of
Chattopadhyay and Liao \cite[proof~of~Theorem~6.1]{cl}.
On affine inputs they first make a key nearly independent of
any one rival key, then double the number of rivals at each step.
Here the input need not be affine. We transfer the first step by
grouping frequencies into cosets. We double at first and then
add $\lceil\sqrt T\rceil$ rivals at a time. To control these steps
we count how often the rows of a linear map meet $S_X$.

\subsection{One other word}
For any $q\ge 2p$ we construct a $q$-bit key on $O(q)$ bits
of each word. Assume for now that the two words are affine
functions of the same uniform bits, that the distinguished
word is uniform and that the two advice strings are fixed
and distinct. We need error $2^{-q}$ against one rival,
or alone.

\subsection*{Coding the advice}
Let $u=2v$ be the least twice a power of three at least $16(q+1)$
and put $Q=2^u$. Take $E=\F_Q$ inside $F=\F_{Q^9}$.
Use $\theta$ of order $27v$ in $F$. Then $\theta^9$ generates
$E$ as a field and $1,\theta,\ldots,\theta^8$ is an $E$-basis
of $F$. Indeed $2$ has order $2\cdot3^j$ modulo $3^{j+1}$
by cubing $4$ successively. We may use $X^{18v}+X^{9v}+1$
for $\theta$.

Encode advice by zero extension as $z\in E$. Put
\[
 b_z=\theta+\theta^3+z\theta^6,\qquad
 W_z=(E+E b_z)^\perp,
\]
using the nondegenerate pairing taking the constant coordinate
of a product over $E$. Equivalently $x\in W_z$ means
$x_0=0$ and $x_8=x_6+z x_3$ in these coordinates.
All binary Frobenius powers preserve orthogonality, since
they permute the eight nonconstant basis monomials up to
multiples in $E^\times$. Both lemmas below hold for arbitrary
distinct $z,z'\in E$, including the case where one is zero.

\begin{lemma}\label{semilinear}
Fix a binary Frobenius power and an invertible fractional linear transformation
of the projective line over $F$. For $z\ne z'$, their composition,
in that order, sends at most $9Q^6$ slopes from $W_z$ into $W_{z'}$.
\end{lemma}
\begin{proof}
First consider $x\mapsto c x^\sigma+d$, $c\ne0$.
There are at most $Q^6$ solutions unless the two directions
agree. Agreement would imply, by dualizing, a dependence
\[
                 A+B b_{z'}+C b_z^\sigma+J b_{z'}b_z^\sigma=0
\]
over $E$. Work in the basis $1,\theta,\theta^2$ over
$D=E(\theta^3)$ and write $v_z=b_z-\theta\in D\setminus E$.
Either $\theta^\sigma=h\theta^2$ or $\theta^\sigma=h\theta$
for $h\in D^\times$. In the first case the coefficient of
$\theta$ gives $B+J v_z^\sigma=0$, so $B=J=0$ and then
$C=A=0$. In the second, the coefficient of $\theta^2$
gives $J=0$, and that of $\theta$ gives $B+C h=0$.
A nontrivial relation therefore has $C\ne0$ and $h\in E$.
Now the $\theta^3$ coefficient over $E$ gives $B+C h^3=0$,
so $h=1$. Thus $\sigma$ fixes $\theta$ and is the identity,
and the $\theta^6$ coefficient forces $z=z'$.

The other maps are $B+A/(x^\sigma-h)$ with $A\ne0$.
Partition $W_z^\sigma$ into lines $x_0+t e$, $t\in E$,
in a fixed nonzero direction $e$ there. At most $Q^3$
points have $c=(x_0-h)/e\in D$. On each remaining line
$c$ has degree nine over $E$. A match places $1/(c+t)$
in $(e/A)(W_{z'}+E B)$, of dimension at most eight.
Any nine distinct such reciprocals are independent.
A relation would give, on clearing denominators, a polynomial
of degree at most eight vanishing at $c$, and then evaluation
at the nine poles kills each coefficient. Thus there are at
most $Q^3+8Q^6$ matches.
\end{proof}

\subsection*{Approximate alignment}
Take an extension $L$ of $F$ of binary degree $w$. On the
binary row space $L^2$ put
$G_x=\{(a,xa):a\in L\}$ for $x\in F$.
\begin{lemma}\label{align}
Let $w\ge32r$ and $r\ge1$. For any binary linear map
$T:L^2\to L^2$ and $z\ne z'$, at most $10Q^6$ values
$x\in W_z$ admit a $y\in W_{z'}$ with
$\dim (G_x\cap T G_y)>w-r$.
\end{lemma}
\begin{proof}
Choose one such $y$ for each $x$. Distinct $x$ give distinct
$y$, since $2(w-r)>w$ and the graphs on the left
are disjoint off zero.
Suppose there are more than $10Q^6$ pairs. Take one pair
$x_0,y_0$ to the vertical axes by changing target coordinates
as $(a,b)\mapsto(b-x_0a,a)$ and source coordinates likewise
with $y_0$. The remaining slopes are
$X=1/(x-x_0)$ and $Y=1/(y-y_0)$.

Write the blocks of the transformed map as $\left(\begin{smallmatrix}P&B\\C&D\end{smallmatrix}\right)$
and let $M_s$ denote multiplication by $s$.
The vertical match gives $\rank B\le r$, $\rank D\ge w-r$.
For every other match the map sends a subspace of
codimension at most $r$ in $G_Y$ into $G_X$, so
$\rank(M_X P-C-D M_Y)\le2r$ by dropping $M_X B M_Y$.
Consequently every difference of pairs satisfies
\[
                \rank(M_{\Delta X}P-D M_{\Delta Y})\le4r.
\]
For two differences, the second nonzero, take
$s=\Delta X_1/\Delta X_2$, $t=\Delta Y_1/\Delta Y_2$.
Subtracting after scaling the second residual by $M_s$,
then dividing on the right by $M_{\Delta Y_2}$, gives
$\rank(M_sD-\nobreak DM_t)\le\nobreak 8r$.

Every $s\in F$ occurs, since $(X_1,X_2)\mapsto X_1+s X_2$
has a collision on the more than $|F|^{1/2}$ available values
of $X$. Its second coordinates differ. For each $s$ the
corresponding $t$ is unique, since $16r<\rank D$. The assignment
respects sums and products, as the two residuals combine to
one of rank at most $16r$ and $24r<\rank D$. It fixes one,
so $t=s^\sigma$ for a single Frobenius power.
Taking ratios from two fixed pairs now gives $Y=c X^\sigma+d$
with $c\ne0$. Undoing the coordinates contradicts
Lemma~\ref{semilinear} even after omitting the first pair.
\end{proof}
\subsection*{Constructing the key}
Let $g=16u$, $r=8g+4$ and take $w$ the least $9u$ times a power
of three at least $32r$. Use $L$ of binary degree $w$ as above.
Use the first $7u$ bits to name $\xi\in W_z$ by its seven free
coordinates. Regard the next three $w$-bit blocks as $X,Y,B\in L$.
The key consists of the first $q$ bits of
\[
                         B(X+\xi Y)^3.
\]
Fix the distinguished slope. The remaining random bits are
uniform on an affine space whose direction is independent of
the slope. The distinguished $X,Y,B$ remain jointly uniform.
For now let the rival slope $\eta$ be a free parameter.

The rows of the distinguished label $X+\xi Y$ identify with
$G_\xi$ by the absolute trace pairing. Project the rows of the
rival label onto the direct sum of the distinguished $X,Y$ row
spaces along a fixed complement. They project to $T'G_\eta$
for a binary map $T'$ independent of both slopes. Projection
fixes the distinguished rows. On the rival kernel the distinguished
rank is $w$ minus the dimension of the row space intersection.
Projection can only enlarge that intersection. Lemma~\ref{align} therefore gives,
outside probability $10/Q$ in $\xi$, rank at least $r$ for
the distinguished label on the kernel of the rival label for
\emph{every} $\eta$. Here a kernel refers to the linear part.

Test a nonzero parity of the key times any rival parity and
any affine sign. Take two independent uniform differences in
the rival kernel, then one in the distinguished kernel. Each
step uses
\[
 (\E_x f(x))^2\le \E_{v\in V}\E_x f(x)f(x+v)
\]
for a real sign and a subspace $V$, by averaging squared coset
means. Iteration and Jensen raise bias to the eighth power.
Two differences kill the rival term because its multiplier
alone varies. On the distinguished term take the third difference
first. It replaces $B$ by an independent uniform field element.
The remaining multiplier of this element is $ab(a+b)$, where
$a,b$ are the first two label increments. These are independent
uniform on a space of dimension at least $r$, so the product
vanishes with probability at most $3\cdot2^{-r}$. Otherwise
averaging the uniform element gives zero.

The conditional bias is consequently at most $2^{-g}$.
Restore the rival slope by summing over its $Q^7$ possible
values. Each equality indicator is an average of affine signs.
Including the exceptional slopes and using Fourier inversion on
at most $2q$ bits gives distance at most
$2^{2q-1}(10/Q+Q^7 2^{-g})<2^{-q}$. The one-word conclusion follows as well,
by adding a dummy rival with different advice.

The estimate still holds for the two unnormalized laws
restricted to any event prescribing affine bits. Indeed the
extra indicator is an average of affine signs, already allowed
in the test. We compare the true law on this event with the
one replacing the distinguished answer by uniform.

\subsection{Increasing the number of rivals}
\begin{proof}[Proof of Lemma~\ref{lem:advice}]
We give the two reads and then explain their order. Put
\[
 \begin{gathered}
 H=2000p,\quad b=\lceil\sqrt T\rceil,\quad D=2^{160}H,\quad V=8H,\\
 v=2^{24}D,\qquad w=(128+16b)D,\qquad l=2^{32}TbD .
 \end{gathered}
\]
Use the first read in Lemma~\ref{lem:shortreads} twice, with
ambient length $\max(n,l)$ and precision $V$. Indeed
$\log l\le204+2\log T+\log p$ and $2^{150}V\le D$.
Both reads take $D$-bit keys and have error $\delta=2^{-V}$.
The short one gives $D$ bits at entropy $10D$, the long one
$w$ bits at entropy $10w$. The initial
key at $q=D$ fits in $v$ bits. Its slope uses $7u$ bits for
$u<48(D+1)$ and each of the three blocks has length below
$96(128u+4)$.

On input $Z$, use the first $v$ bits for the initial key.
Make the long read on $Z$ with this key, obtaining $W$.
Start at $z=1$. While $z<T$, put
\[
      P=\pr_D W,\qquad F=\mathrm{short}_P(W),\qquad
      W\gets\mathrm{long}_F(Z),\qquad z\gets z+\min(z,b).
\]
Return the first $d$ bits of the last $W$. There are at most
$2b$ rounds, since $z$ first doubles to at least $b$ and then
increases by $b$. For fixed advice, read the initial $v$ bits.
Once its key is known each long word is linear in $Z$. Query
only its prefix and, once $P$ is known, the composed linear
map giving $F$. Put
\[
    h=100T(v+4bD+4w+4p),\qquad
    d_N=C_0\lceil N/H\rceil,\qquad J=4d_l ,
\]
where $C_0$ is a sufficiently large absolute even integer.
We use $N=w,l$. Note the margins
\[
  10D\le w/8,\quad 10w\le l/8,\quad (2b+1)D\le w/4,\quad
  T(v+4bD+2w)\le l/16 .
\]

\proofstep{When a read avoids the exceptional frequencies}
Work at a fixed $X$, writing $S=S_X$. View each linear map $Z$
on the tuple as an $N$-bit word and denote its row space by
$[Z]$. For a subspace $B$ of frequencies and a set $E$ write
\[
    \mathcal V(Z,B,E)=\{a\in\bits^N:Z^\top a\in B+E\}.
\]
Let $R_s$ be a read on $N$ bits as above, with threshold
$k'\le N/8$, and let $\dim B'\le N/4$. We claim
\begin{equation}\label{eq:avoid}
 |\mathcal V(Z,B,(2d_N)S)|<2^{N/4}
 \ \Longrightarrow\
 \mathcal V(R_s Z,B+B',S)=\{0\}
\end{equation}
except for a fraction $\delta_0=2^{-H}$ of keys.

Otherwise take a uniform failing key, select a nonzero witness
$a_s$ and set $V_s=R_s^\top a_s$. Any subspace of codimension
at least $k'$ has $V_s$-mass at most $2\delta/\delta_0$.
Indeed at every such hit the read on the uniform law on its
annihilator is deficient, at distance at least $1/2$ from uniform.
Taking spans gives the same estimate on cosets of codimension
greater than $k'$. Thus
\[
 \min_Q\{\dim Q+(N/H) H_2(V_s\bmod Q)\}\ge N-k',
\]
since for larger codimension the collision entropy is at least
$7H-1$. By~\cite[Theorem~1.5]{ad} a sum of $d_N$ independent
copies has min-entropy at least $N/2$. For each possible sum
choose a representation. At least $2^{N/2-\dim B'}$ of the sums
have the same total $B'$ term in their witness equations.
Adding one fixed such sum to each gives at least $2^{N/4}$
members of $\mathcal V(Z,B,(2d_N)S)$, a contradiction.

\proofstep{The long read gives two guarantees}
Use $Z=U_0$, meaning the projection to word zero. For any
fixed $B'$ of dimension at most $l/16$, except for a fraction
$2\delta_0$ of keys, $W_0=\mathrm{long}_s(U_0)$ satisfies
\begin{equation}\label{eq:twoguarantees}
 \mathcal V(W_0,B',S)=\{0\},\qquad
 |\mathcal V(W_0,B',(2d_w)S)|<2^{w/4}.
\end{equation}
The first assertion follows from~\eqref{eq:avoid} with $B=0$.
For the second, suppose more than a fraction $\delta_0$ fail.
Greedily select $t=\lfloor l/(2w)\rfloor$ failing keys for
which the rows of all selected reads are independent. Indeed,
the annihilator of the span so far has dimension at least $l/2$,
so at most a fraction $2\delta$ fail to give $w$ new rows.

Each selected key gives at least $2^{w/4}$ distinct vectors
in its row space lying in $B'+(2d_w)S$. Taking one per key
and adding gives $2^{tw/4}$ or more distinct vectors, all
confined to word zero. Since $tw/4>l/16$, two have the same
$B'$ term. Their difference contradicts the hypothesis since
$4td_w\le4d_l=J$.

\proofstep{The cost of fixing a history}
For the analysis replace any rival advice equal to the first
by that advice plus a fixed nonzero string. Keep the validity
indicator. A history records the initial $v$-bit prefixes,
both separate contributions to each advice, then all prefixes
$P_i$ and short answers $F_i$ in each completed round.
Once the earlier keys are prescribed, the queries are linear
on the tuple. The separate contributions are prescribed on
a rectangle after fixing the prefixes. The span $B$ of the
linear queries so far has dimension at most $T(v+4bD)$.

We use the following accounting with $\eta=2^{-h/2}$.
Prescribe the history and, as needed, the current prefixes
and answers. Every equality of linear queries has a Fourier
expansion of absolute coefficient sum one. A test bounded
by one and centered in a distinguished answer expands using
only nonzero frequencies on that answer, with coefficients of
modulus at most one. We will use coefficients depending on
$X$ or on $Y$, with further restrictions on $X$ allowed at
each prescription. If all resulting frequencies are outside
$S_X$ on the specified rows, the total integral costs at most
$\eta$ by~\eqref{eq:freq}. Indeed the number of prescriptions
times the last Fourier cost is at most
$2^{T(v+4bD+4w+4p)}$. This includes specifying all the
current long words if needed. The requirement on $S_X$ is
imposed after fixing numerical queries, so is a row condition.

\proofstep{Starting with one rival}
Before recording the history, test the initial key against
one rival key. For any test as above, centered in the first
key and allowed to depend on $X$ and the rival key, the
integral under $\nu$ costs at most $\delta_0\nu(1)+\eta$.
We prove this using just the two $v$-bit prefixes.

At a fixed row in the support, intersect $S_X$ with the
frequencies supported on these $2v$ coordinates.
Cover the resulting set by at most $2^{20p}$ disjoint cosets
of a subspace $W$ meeting the distinguished block only at zero.
Here is the construction. Begin with $V'=0$. While there are
more than $2^{10p}$ distinct images modulo $V'$, give those
images the uniform law. Choose a coset maximizing mass times
$2^{-\alpha\dim}$, with $\alpha=p/(2v)$. Restriction loses
at most $p$ bits and gives slope at least $\alpha$ in a
direction of dimension $b'\ge9p$, by comparison with the
whole quotient and with subcosets. An even constant number
of repetitions gives min-entropy at least $(1-\alpha)b'$
by the repetition argument of Lemma~\ref{lem:slope}.
Thus a fraction $2^{-\alpha b'}$ or more of that direction
consists of such sums, the translation canceling by evenness.
Enlarge $V'$ to its preimage. Lift one such sum per represented
element and add the previously represented elements of $V'$.

The fractions multiply and the lengths add. In at most
$2v/(9p)$ steps we represent at least a $2^{-p}$ fraction
of $V'$ with at most $J/2$ summands, choosing $C_0$ after
the constant $v/p$. The intersection with the distinguished
block has dimension at most $p$. Otherwise two represented
elements coincide modulo the intersection, contradicting the
hypothesis on $JS_X$. Take $W$ complementary to the intersection
inside $V'$, increasing the number of cosets by at most $2^p$.

At fixed $X,Y$ write $f(u)$ for the test as a function of
the two prefixes, computing the advice anew at each $u$.
The part outside the cover costs $\eta$ after integration by
the history estimate. Indeed prescribe the two $p$-bit labels
and both sides of the evaluations, keeping the tests of
the two labels inside the function expanded on $2v$ bits.
The remaining coefficient depends on $X$ only, as does cover
membership. Sum the prescriptions back before estimating the
covered part. For a coset $\xi_0+W$ that part at the given
$u$ equals
\[
 \sum_{\xi\in\xi_0+W}\widehat f(\xi)(-1)^{\xi\cdot u}
       =\E_{a\in W^\perp}(-1)^{\xi_0\cdot a} f(u+a).
\]
The shifted prefixes are affine and the distinguished one
is uniform, since $W^\perp$ projects onto the whole first
block. Prescribe just the two shifted labels. Now the two
advice strings are fixed and distinct. The one-rival estimate,
including the affine sign, costs at most $2^{1-D}$ for this
unnormalized test, since the fresh first key gives mean zero.
Even $2^{2p}$ prescriptions on $2^{20p}$ cosets cost less than
$\delta_0$. Integrating proves the claim. With no rival
expand on just $v$ bits, using $W=0$ and adding a dummy
with different advice only inside the affine estimate.

\proofstep{Extending a good set of rivals}
At the current history call a set $I$ of rivals good if
\eqref{eq:twoguarantees} holds with
$B'=\nobreak B+\sum_{i\in I}[W_i]$. This depends only on the history
and $X$. Write $x_r(I)$ for the $\nu$-mass of failure after
$r$ rounds. For the first long read and $|I|\le1$ enlarge $B'$
to include the whole initial prefixes and the specified rival
read. This space depends on the rival key alone. At most a
fraction $2\delta_0$ of distinguished keys fail for each
rival key and row. Subtract the uniform mean of the failure
indicator and use the initial comparison. Thus
$x_0(I)\le3\delta_0\nu(1)+\eta$.

Suppose the induction covers sets of size up to $z$. Partition
a set of size at most $z+\min(z,b)$ into $I_1,I_2$ with
$|I_1|\le\min(z,b)$ and $|I_2|\le z$. Take $I_1$ empty if
possible. Retain rows and histories good for both parts.
By the first guarantee for $I_1$, a centered test of $P_0$
given $P_{I_1}$, the old history and $X$ costs at most $\eta$
under $\nu$. Every term uses a nonzero frequency of $W_0$
plus frequencies of the old queries and of $W_{I_1}$.

Apply~\eqref{eq:avoid} to the short read on $W_0$, with
the two subspaces
\[
  B+\sum_{i\in I_2}[W_i],\qquad
  [P_0]+\sum_{i\in I_1}([P_i]+[F_i]).
\]
The second has dimension at most $(2b+1)D$. It depends only on
the old history and $P_{I_1}$, since the space of prefix queries
does not depend on their values. The hypothesis is the second
guarantee for $I_2$. Thus only a fraction $\delta_0$ of
$P_0$ values are bad. Subtracting this test's uniform mean
costs at most $\eta$, so the failure mass is at most
$\delta_0\nu(1)+\eta$.

Consequently a centered test of $F_0$ given $X$, the old
history and $F_I$, where $I=I_1\cup I_2$, costs at most
$\delta_0\nu(1)+2\eta$ on these good histories. Indeed after
excluding the failures prescribe the old history, the
prefixes and $F_I$, then expand in $F_0$. The exclusion does not use $F_0$. All queries for
$I_2$ belong to the first space and the other prefix and
rival queries to the second, so~\eqref{eq:avoid} gives the
required exclusion of frequencies.

For the next long read take $B'$ to contain $B$, all current
long words and the new long reads for the rivals in $I$.
The span of these spaces has dimension at most $l/16$.
It contains all new history queries and depends only on the old
history and $F_I$. The two guarantees for this larger space
imply those for the required space. Apply the centered test
bound to the failure indicator as a function of $F_0$. Adding
back the excluded histories gives
\[
 x_{r+1}(I)\le 3\delta_0\nu(1)+2\eta+
 \begin{cases}
 x_r(I)& |I|\le z,\\
 x_r(I_1)+x_r(I_2)&|I|>z .
 \end{cases}
\]
In the first case goodness for $I$ implies goodness for the
empty set. In the second case both parts are nonempty. Induction gives
\[
 x_r(I)\le3(r+1)\max(1,|I|)(\delta_0\nu(1)+\eta).
\]

Finally take all rivals together. On good histories expand
the centered final test under $\nu'$, keeping the validity
indicator determined by the history. Its coefficients can
depend on $Y$ after fixing the rival answers. The first
guarantee limits this contribution to $\eta$. Elsewhere
use $|\nu'|\le\nu$ and the failure bound. Since $r\le2b$,
$T\le n$, $H=2000p$ and $p\ge\Lambda$, this proves the lemma.
\end{proof}

\section{Products with half the sites controlled}\label{sec:tags}

We now construct the selector. For most inputs we can choose
a sequence of sites where each new label value has small
conditional probability given the preceding values on its side.
To bound the chance that specified rows are empty, we square a
truncated sum over these sequences in Section~\ref{sec:selector}.
On the same inputs two sequences may have identical labels,
cancelling pairs of signs. We tag the sites. Cancellation on many inputs
would force two coefficient functions to agree, after a change
of coordinates, on too many addresses. A tag may recur. We need
only rule out repeated use of the same address at that tag on
a fixed fraction of the controlled sites.

Fix $\epsilon=3^{-36}$ throughout these two sections. A site has
an address of $e$ bits and data of $m$ bits. Put $f=3e/2$,
an admissible field degree, so $e$ is even, and require $2f\mid m$. Use $F=\F_{2^f}$
and write the data as $z=(x_1,y_1,\ldots,x_l,y_l)\in F^{2l}$,
where $l=m/(2f)$. With each of at most $2^{e/2}$ distinct tags
$i$ we associate a map $c_i:\bits^e\to F^\times$. The local output is
\begin{equation}\label{eq:local-product}
                 H_i(s,z)=c_i(s)\sum_{\nu=1}^l x_\nu y_\nu.
\end{equation}

\subsection*{The estimate we need}
Suppose $e$ and $m/e$ are sufficiently large. We will construct
the maps in time polynomial in $2^e$. Take $2g$ sites,
$1\le g\le 2^{e/2-1}$. Assign each a tag and a nonzero binary
functional $\beta_i$ on $F$. In products over sites, $c_i,H_i$
refer to the maps of the tag at site $i$.
Let $(a,X)$ and $(b,Y)$ be independent, each carrying
an address and a data word at every site. Let $G$ be a fixed set
of $g$ sites and put
\[
                 \mu=\epsilon ge,\qquad \lambda=\epsilon gm .
\]
Assume that each of $a_G,b_G$ has min-entropy at least $ge-\mu$,
and each of $X_G,Y_G$ has min-entropy at least $gm-\lambda$.
Call a site single at $(a,b)$ if no other site has both the
same tag and the same summed address $a_i+b_i$. Let $M(a,b)$
vanish unless at least $g/100$ sites of $G$ are single. Then
for arbitrary separate weights $u,v$, with $|u|,|v|,|M|\le1$,
\begin{equation}\label{eq:tag-cor}
 \left|\E u(a,X)v(b,Y) M(a,b)
        \prod_{i=1}^{2g}(-1)^{\beta_i H_i(a_i+b_i,X_i+Y_i)}
 \right|\le 2^{-\mu/2}.
\end{equation}
For distinct tags we can always take $M=1$.
This allows arbitrary dependence within each input. Unused
private variables in the weights can be averaged out.
For an odd number of factors insert a new tag outside $G$ with
zero addresses and zero data on both sides. Its sign is one.
Thus one needs control only on a fixed half of the sites, rounded
up. Reserve a tag for this purpose.

\subsection{The coefficient functions}

Put $q=2^f$ and $S=\bits^e$. Encode each tag in $f-e=e/2$ bits and concatenate the address
to obtain an injection $w:(i,s)\mapsto F$ in a fixed binary basis.
For a polynomial $P\in F[Z]$ set
\[
 c_i(s)=\begin{cases}P(w(i,s))&P(w(i,s))\ne0,\\1&\text{otherwise},
          \end{cases}
 \qquad
 R_{i,d}(s)=c_i(s)/c_i(s+d),\qquad s,d\in S.
\]
In particular $R_{i,0}=1$. Also $R_{i,d}(s+d)=R_{i,d}(s)^{-1}$.

We claim that some polynomial of degree at most $63$ has both properties below.
\begin{enumerate}
\item For $d\ne0$ each value of $R_{i,d}$ occurs at most $30$ times.
\item For all ordered pairs of tags $i,j$, all $d\ne0$, $d'\in S$,
all $v\in F^\times$, and $0\le t<f$,
\[
 \left|\left\{s\in S:\ R_{i,d}(s)\in
        v\,\{R_{j,d'}(y)^{2^t}:y\in S,\ (j,y)\ne(i,s)\}\right\}\right|
                  \le 2^{\lfloor17e/20\rfloor}.
\]
\end{enumerate}
Take $64$ independent uniform coefficients, including the constant.
At any $l\le64$ distinct inputs the evaluations are independent
uniform field values by the invertible Vandermonde matrix on the
first $l$ coefficients. Replacing zero by one preserves independence
and gives atoms of size at most $2/q$.

Fix $K=16$. For a nonzero offset $d$ the pairs $\{s,s+d\}$
partition $S$ into two-element sets. More than $30$ addresses
giving the same specified ratio supply $K$ addresses in disjoint
pairs. For any ordered choice of these addresses, expose their
denominators first. The numerators are independent and each has
probability at most $2/q$ of attaining its prescribed value.
There are at most $2^{e/2+e+f}=2^{3e}$ choices of tag, offset
and ratio. The probability that the first property fails is at most
\[
                 2^{3e+eK}(2/q)^K=2^{-5e+16}.
\]

Fix the parameters of the second property and assume the
first holds. If $d'=0$, the result is immediate. When the tags
coincide, a witness using the same unordered pair must have
$d'=d$ and $y=s+d$. Then $z=R_{i,d}(s)$ satisfies
$z^{1+2^t}=v$. There are at most $2^{f/2}+1$ such values.
Indeed the ratio of two is fixed by the $2t$-th Frobenius
power. This gives a proper subfield unless $t=0$ or $2t=f$,
when the degree suffices. Such witnesses account for at most
$30(2^{f/2}+1)$ first addresses.

For each remaining match choose one witness $y$. At most $30$
first addresses use any one $y$. Thus each tagged endpoint
occurs in at most $62$ matches. More than
$2^{\lfloor17e/20\rfloor}$ matches before the exclusions would
therefore give at least $2^{(17e/20-3)K}$ ordered $K$-tuples
with disjoint endpoint sets between matches. Indeed each
choice forbids at most $4\cdot62$ further choices.

Count these tuples without conditioning on the first property.
Within a match some endpoint of the first pair is absent from
the second. Expose its evaluation last. The $4K=64$ available
independent evaluations give expected tuple count at most
$2^{2eK}(2/q)^K=2^{(e/2+1)K}$. Markov's inequality and a union
bound over at most $2^e\,2^{2e}\,2^f f\le2^{5e}$ parameter
choices give failure probability at most
$2^{5e+(4-7e/20)K}=2^{-3e/5+64}$ in addition to the first
failure probability. Their sum is below one for sufficiently
large $e$.

Use the first successful coefficient vector in index order.
There are $q^{64}=2^{96e}$ vectors. In the next section
$e=O(\log n)$, so even the full search is polynomial in $n$.
Checking the two properties by direct enumeration takes
polynomial time in $2^e$.
This choice is simultaneous over all tags, all addresses and
all output characters.

\subsection*{When two multiplications agree}
Write $M_z$ for multiplication by $z\in F$ on every field
component of a data word. Fix tags $i,j$, offsets
$d\ne0,d'$ and nonzero scalars $v,v'$. For an invertible binary
linear map $U$ on a word, at most $2^{17e/20}$ distinct scalars
$z=v R_{i,d}(s)$ admit a mate $z'=v'R_{j,d'}(y)$ with
$(j,y)\ne(i,s)$ and
\begin{equation}\label{eq:matched-cost}
                  \rank(U M_z-M_{z'} U)<m/1000 .
\end{equation}

Write $c(z,z')$ for the rank above. It is subadditive under
coordinatewise addition and multiplication, by expanding the
difference of the products. Inverting two nonzero coordinates
preserves the cost. If two pairs agree in exactly one coordinate
their costs sum to at least $m$, since a nonzero difference of
scalars acts invertibly. Thus at cost below $m/2$ each
coordinate determines the other.

Suppose the set of matched first scalars has size greater than
$\sqrt q=2^{3e/4}$, since otherwise the bound already holds. Every $w\in F$
is a ratio of differences of matched first scalars. Indeed two
distinct ordered pairs have the same value of $x+wy$ by
pigeonholing, and their $y$ entries must differ. The corresponding
matched second entries in the denominator are also distinct.
Taking the ratio of differences on both sides produces a mate
$\phi(w)$ of cost at most $4m/1000$. This mate is unique at
that cost. By subadditivity the mates respect addition and
multiplication, since two possible answers would have costs
summing to at most $12m/1000<m$. They fix zero and one.
Thus $\phi$ is a field automorphism. All initial pairs agree
with $\phi$ by the same uniqueness.

Consequently $z'=z^{2^t}$ for a single $0\le t<f$.
Applying the inverse Frobenius power to $z'$ therefore puts
$R_{i,d}(s)$ in a scaled Frobenius image of the range of
$R_{j,d'}$. The second property bounds the number of such $s$.

\subsection{Recovering a permutation}

All matrix ranks below are binary. A coordinate projector $D_I$
keeps the blocks in $I$ and vanishes on their complement.

\subsection*{Completing a diagonal}
If $\max_{I}\rank A_{I,I^c}=r$ then $A$ is within rank $6r$
of a block diagonal matrix.

Choose a partition $S,T$ attaining the maximum and $r$ independent
rows of $A_{S,T}$. For $i\in S$ let $r_i$ count those rows in
block $i$. Then $A_{S\setminus i,T}$ has rank at least $r-r_i$ and
$A_{S\setminus i,T\cup i}$ has rank at most $r$.
Thus some matrix $B_i$ makes
$A_{S\setminus i,i}-A_{S\setminus i,T}B_i$ of rank at most $r_i$,
by taking a complement of the first column space in the second.
On the $S,S$ corner subtract $A_{S,T}[B_i]_{i\in S}$ and then
its residual diagonal blocks. The remaining rank is at most
$\sum_i r_i=r$. The subtracted product has rank at most $r$.
For $A^\top$ the cut $T,S$ is again maximal, since its corner
is $(A_{S,T})^\top$. This gives the same cost $2r$ on $T,T$. The two off-diagonal corners
cost $r$ each.

\subsection*{Matching the blocks}
Let $P$ be invertible on $b$ blocks of $m$ bits.
For every $I\subseteq[b]$ suppose there is $J=J(I)$ with
\[
                    \rank(D_J P-P D_I)\le r.
\]
After permuting its output blocks, $P$ is within rank $1680r$
of an invertible block diagonal matrix.

Write $d$ for Hamming distance on subsets and $z=r/m$.
The rank bound implies $\big||J(I)|-\nobreak |I|\big|\le\nobreak z$.
Composing or adding two approximate identities gives
\[
\begin{split}
 d(J(I\triangle K),J(I)\triangle J(K))&\le3z,\\
 d(J(I\cap K),J(I)\cap J(K))&\le3z .
\end{split}
\]
Indeed the rank of $(D_A-D_B)P$ equals $m d(A,B)$.

For independent uniform $I,K$, apply the first bound in each
output coordinate. A Boolean function passing the linearity
identity except on a fraction $p$ of pairs differs from a parity
on a fraction at most $p$. For its sign $f$, the acceptance bias
$1-2p$ equals $\sum_\xi\widehat f(\xi)^3$, at most
$\max_\xi\widehat f(\xi)$ by Parseval. Thus a binary linear map
$L$ satisfies $\E d(J(I),L(I))\le3z$. For fixed $K$, average
the first bound over $I$ and use linearity to get
$d(J(K),L(K))\le9z$ for every $K$. The intersection identity
for $L$ consequently fails on at most $30z$ coordinates in
expectation. Each parity row of weight at least two fails with
probability at least $1/4$. Indeed its error is a nonzero
bilinear bit in the independent indicator vectors of $I,K$.
So at most $120z$ rows have weight at least two.

Let $M$ be the set of coordinates that do not occur as singleton
rows. Then $|L(M)|\le120z$, hence $|M|\le130z$.
Match one singleton row for each coordinate outside $M$ and
complete arbitrarily to a permutation $\pi$. We now have
$d(J(I),\pi(I))\le139z$ for every $I$. With this permutation
removed from the output, $\rank(D_I P-P D_I)\le140r$.
The preceding completion argument gives a block diagonal matrix within
rank $840r$. Its rank deficit is at most $840r$ since $P$ is
invertible. Repair each diagonal block to full rank at total cost
at most this deficit.

\subsection{Four corners}

We can now prove~\eqref{eq:tag-cor}. Reveal the addresses at the $2g$ active sites.
We identify each data block with its dual by the polar form
of $\operatorname{Tr}_{F/\F_2}\sum x_\nu y_\nu$. This form is
nondegenerate by the trace pairing. Write the functional $\beta_i$
as the trace after multiplication by $h_i\ne0$. At fixed addresses
the cross term in the exponent on block $i$ is represented by
$M_{h_i c_i(a_i+b_i)}$ in this identification. Write $D_G(a,b)$
and $D_B(a,b)$ for these diagonal operators on $G$ and its
complement $B$, respectively. Each is invertible.

\subsection*{Conditioning on the addresses}
On either side discard full address tuples of mass below
$2^{-4ge}$, at cost at most $2^{-2ge}$. Split each remaining
conditional data law into affine pieces of slope at least
$\epsilon/2$. At each step take a coset maximizing its remaining
mass times $2^{-(\epsilon/2)\dim}$ and remove that mass.
Comparing with subcosets gives the slope bound. Stop below
remaining mass $2^{-\lambda}$. Comparison with the full space
of dimension $2gm$ shows that each piece has conditional mass
at least $2^{-2\lambda}$. Its original mass is thus at least
$2^{-4ge-2\lambda}$. The data atom bound on $G$ shows that the
direction of the piece projects there to dimension at least
\[
                  gm-3\lambda-4ge\ge gm-4\lambda .
\]

On each pair of retained pieces the address factor $M$ is
constant. Ignore pairs where it vanishes. Call a remaining pair
an edge if the cross term on their directions has rank at most
$\lambda$. We claim that
the edges have total mass at most $2^{-\mu}$. We use the original
product measure, including the discarded mass.

\subsection*{Comparing four edges}
At each left piece $x$ take a linear section over the projection
of its direction to $G$. It is the graph of a map to $B$.
Extend that map arbitrarily to the whole $G$ space and denote its
adjoint by $T_x$. At a right piece $y$ use the extended map
itself, denoted $Q_y$. On an edge $(x,y)$ the projections have
total codimension at most $8\lambda$, so
\[
        \rank(T_x D_B(a,b) Q_y-D_G(a,b))\le9\lambda .
\]
For every $x$ incident to an edge, $T_x$ therefore has
rank deficit at most $9\lambda$.
Repair it to an invertible map by a change of this rank
and let $P_x$ be the inverse. The choice depends only on $x$.
On each edge we now have
\begin{equation}\label{eq:side-rel}
        \rank(D_B(a,b) Q_y-P_x D_G(a,b))\le18\lambda .
\end{equation}
No inverse of $Q_y$ is needed.

Suppose the mass of edges exceeds $2^{-\mu}$. Choose two left
pieces $x,x_0$ with common neighborhood of mass at least
$2^{-2\mu-1}$ whose addresses $a,a_0$ agree on at most
$5\mu/e$ sites of $G$. Indeed for two independent draws the mean
common mass exceeds $2^{-2\mu}$ by Cauchy--Schwarz. For a fixed
first address, more agreements have probability at most
$2^{g-4\mu}$ by the cap on the second address, summing over
all agreement sets. We take $\mu\ge10g$.

Fix $y_0$ in this neighborhood and vary $y$ in it, writing
$b_0,b$ for their addresses. In each of the two groups of blocks
take the product
\[
 D(a,b)D(a_0,b)^{-1}D(a_0,b_0)D(a,b_0)^{-1}.
\]
The resulting operators $Z_G(b),Z_B(b)$ multiply block $i$ by
\begin{equation}\label{eq:four-ratio}
 z_i(b_i)=\frac{c_i(a_i+b_i)c_i((a_0)_i+(b_0)_i)}
                 {c_i((a_0)_i+b_i)c_i(a_i+(b_0)_i)} .
\end{equation}
In particular $h_i$ cancels. For $P=P_x$ we obtain
\begin{equation}\label{eq:four-rel}
                 \rank(Z_B(b)P-PZ_G(b))\le72\lambda .
\end{equation}
Indeed, multiply each relation~\eqref{eq:side-rel} by
$D_B(a,b)^{-1}$ on the left and subtract the two at $y$ to
eliminate $Q_y$. The product of the first two operators then
intertwines $P_{x_0}$ and $P$ up to rank $36\lambda$. Use the
reversed pair at $y_0$ for the last two. Composition adds the
rank errors.

\subsection*{Recovering the sites}
How many distinct words $(z_i(b_i))_{i\in G}$ occur in the
common neighborhood? There are at least $2^{ge-3\mu-1}$ different
address tuples there by the cap on $b_G$. Each scalar
in~\eqref{eq:four-ratio} is a fixed nonzero multiple of
$R_{i,d}(a_i+b_i)$, where $d=a_i+(a_0)_i$. The first ratio
property bounds the multiplicity by $30$ unless $d=0$.
Even allowing $2^e$ addresses at those exceptional sites, the
number of scalar words is at least
\begin{equation}\label{eq:many-words}
               2^{ge-3\mu-1-5g-5\mu}\ge 2^{ge-9\mu}.
\end{equation}
At each position there are at most $2^e$ different scalars.

For $I\subseteq G$ fix the symbols outside $I$ in the most
frequent way. This leaves at least $\max(1,2^{|I|e-9\mu})$ words.
Choose one of them. At most $2^g 2^{|I|e-10\mu}$ words can
agree with it in more than $10\mu/e$ positions of $I$, by
summing over agreement sets. Thus two words in the fiber
differ on a set $I'\subseteq I$ with $|I\setminus I'|m\le10\lambda$.
They need not be distinct if $I$ is small.

Subtract~\eqref{eq:four-rel} for the two words, and let $J'$
be the support of the corresponding difference on $B$.
Each difference operator is invertible on its support and zero
elsewhere. The two submatrices of $P$ with rows $J'$ and columns
$G\setminus I'$, or rows $B\setminus J'$ and columns $I'$, therefore
have rank at most $144\lambda$ each. With $D_I$ again denoting
a coordinate projector, we get
\[
            \rank(D_{J'}P-PD_I)\le 298\lambda .
\]
The matching argument, with $r=300\lambda$, puts $P$ within rank
$504000\lambda$ of a map acting by invertible blocks along a
permutation from $G$ to $B$.

Substitute this map in~\eqref{eq:four-rel}. The sum of the
individual ranks in~\eqref{eq:matched-cost} is below
$1100000\lambda$. Thus fewer than $g/1000$ sites have cost
at least $m/1000$ in any one word. At each word at least $g/100$
sites of $G$ are single. Even after excluding the high costs
and at most $5\mu/e$ address agreements, at least $g/200$
of these sites remain. On each one its fixed block has at most
$2^{17e/20}$ possible first scalars by~\eqref{eq:matched-cost}.
Indeed if the matched site in $B$ has the same tag then its
summed address differs, as required in the ratio test. Allow
the locations of the surviving sites to vary. The number of
words is at most
\[
                    2^{g+ge-(g/200)3e/20}.
\]
This contradicts~\eqref{eq:many-words}, proving the edge bound.

\subsection*{Using the rank bound}
On any other retained product the cross term has rank
$r>\lambda$. Translate the two affine pieces to their directions,
absorbing all separate signs in the weights. On passing to the
two rank quotients the slope is still at least $\epsilon/2$,
since codimensions are preserved by inverse images. We only need
a fixed fraction of the available entropy here. For a sufficiently
large constant even $p$ depending on $\epsilon$, the repetition
bound of Section~\ref{sec:slope} gives min-entropy at least $9r/10$
for each sum of $p$ independent copies.

Write $\xi,\zeta$ for the labels in dual bases and $\Sigma,T$
for the respective sums. If $C$ is the absolute correlation
on this piece, Jensen's inequality gives
\[
 C^p\le\E_\xi\left|\E_\zeta v(\zeta)(-1)^{\xi\cdot\zeta}\right|^p
       \le\E_T\left|\E_\xi(-1)^{\xi\cdot T}\right|.
\]
Indeed, in the expansion pair $p/2$ factors with their conjugates,
then take the absolute value after averaging over $\xi$.
Applying Jensen again gives
$C^{p^2}\le\E(-1)^{\Sigma\cdot T}$.
The unnormalized Walsh matrix has operator norm $2^{r/2}$,
and each sum law has Euclidean norm at most $2^{-9r/20}$. Hence this product piece costs at most
$2^{-2r/(5p^2)}$. Taking $m/e$ sufficiently large, we obtain
\[
  2^{1-2ge}+2^{1-\lambda}+2^{-\mu}
            +2^{-2\lambda/(5p^2)}\le 2^{-\mu/2},
\]
as claimed in~\eqref{eq:tag-cor}.

\section{Choosing a projection}\label{sec:selector}

We choose a projection by concatenating the indices of the first
few empty rows. The index may be bad for one summand. Even a
good choice can make the summands dependent if we condition on it. We handle
these two difficulties under different laws. Part~(1) bounds
the joint probability that the chosen index belongs to a bad
set depending on one summand. Part~(2) lets us keep the event
specifying all the choices inside a correlation estimate, even
on pieces where the entropy bound in part~(1) has been lost.

\begin{theorem}\label{sel}
Write $\Lambda=20+\lceil\log(2n)\rceil$, $a=E(C_0\Lambda)$
with $E(t)=2\cdot3^{\lceil\log_3t\rceil}$. For $a\mid s$
and $s\ge a$ there is a map $\sigma$, computable in time polynomial in $n+s$,
from $n$ to $s$ bits with the following properties.
\begin{enumerate}
\item For independent $X,Y$ of min-entropy at least
$Cs\Lambda^2$, any event $\mathcal D$ and
$Z=X$ or $Y$ satisfy
\[
 \Pr[(Z,\sigma(X+Y))\in\mathcal D]\le
 2^{\lfloor .09s\rfloor}\Pr[(Z,\mathsf U_s)\in\mathcal D]+2^{-2s}.
\]
\item Let $1\le T\le n$ and $H\ge Ts$. Take any independent
inputs with arbitrary $n$-bit labels $x_v,y_v$ respectively,
$1\le v\le T$. The indicator that all $\sigma(x_v+y_v)$
have prescribed values agrees with a real matrix of log rank
$O(H\Lambda^2)$ except on mass at most $2^{-H}$.
The matrix can depend on the two laws and its errors can have
arbitrary magnitude. There is no entropy hypothesis.
\end{enumerate}
Here $C_0,C$ are sufficiently large absolute constants.
\end{theorem}

The additive error in part~(1) applies once to the entire event.
Restricting to a value of $Z$ of mass $p>0$ and dividing by
$p$ would leave an error $2^{-2s}/p$.

The two parts use the same tests in different ways. In part~(1)
high entropy makes most tests pass. In part~(2) a label that
fails many tests belongs to a short list. We can then send
the label itself, paying in rank for the information sent.

\subsection{The words and the passing tests}

If $n<Cs\Lambda^2$, take the constant zero map. Otherwise
$s\le n$ and $n$ is sufficiently large. Write $k$ for a lower
bound on both min-entropies in the parts of the proof where
we assume one. Write $\epsilon=3^{-36}$ as in Section~\ref{sec:tags},
$\delta=\epsilon/10^4$, $R=2^a$, $d=3a$,
$t=128a+1$ and $D=\lceil200t/\epsilon\rceil$.
Take $C_0$ so large that $R^\delta>n^{1000/\delta}$ and $a\ge80$.
Then $2t\le D\le25800\cdot3^{36}a\le R$.
Use the largest multiple $\mu$ of $2^{-d}$ in $[0,1]$
with $\pi=(1-\mu)^R\ge200s/R$. Then
\[
       200s\le R\pi\le400s,\qquad \pi\le R^{-.98},
                         \qquad 1\le\lambda=R\mu\le a .
\]
Indeed $s\le n$ and a rounding step changes $\pi$ by at
most $R/2^d$. Thus in the model of independent hits of
probability $\mu$, a row is empty with probability $\pi$,
and we expect at least $200s$ empty rows for the $s/a$ we need.

Use the products in~\eqref{eq:local-product} with field degree
$f=3^c a$, address width $e=2f/3$ and data width $m=2f3^{c'}$,
choosing $c\ge45$ sufficiently large, then $c'$ sufficiently large.
Assign distinct tags to
all $R^2$ cells and $RD$ additional row words, reserving an
extra tag for odd supports. These fit in $2^{e/2}$.
Fold as in Section~\ref{sec:reads} with index degree $a$, stride
$\lfloor(1-\epsilon/64)a\rfloor$ and $\ell=w/a$ for width $w$.
Use $i-1,j-1$ for indices $i,j\in[R]$, including in the output.
\begin{itemize}
\item At each row $i$ fold the input sum with index $i$ at
widths $De,Dm$. Split each result into $D$ consecutive blocks
of $e,m$ bits respectively, using disjoint symbol positions
within each width. Apply a different tag to each corresponding
pair of blocks. Take the first $d$ bits of each product,
giving $V_{ib}$ for $1\le b\le D$.
\item At cell $(i,j)$ fold with column index $j$ at widths
$e,m$. Let $U_{ij}$ be the first $d$ bits of its tagged product. Column labels
can repeat across rows, and can overlap row labels.
\end{itemize}
In $\F_{2^d}$ let $\alpha_j$ and $\beta_b$ enumerate the first
$R$ and $D$ elements in binary integer order, respectively. Put
\[
   K(z)=\sum_{\nu=0}^{2t-1}z^\nu,\qquad
   W_{ij}=U_{ij}+\sum_b K(\alpha_j\beta_b)V_{ib}.
\]
Count the hits $H_{ij}=\ind_{\{W_{ij}<2^d\mu\}}$ by
$C_i=\sum_j H_{ij}$, reading $W_{ij}$ in the same order.
Return the first $p=s/a$ indices with $C_i=0$ in increasing
order, $a$ bits each, or zero if there are fewer. Each row
uses $R+D$ tags. The running time bound is asymptotic. Since
$a=O(\log n)$ and $e,m=O(a)$, even the search through
$2^{96e}$ candidates in Section~\ref{sec:tags} takes polynomial
time, as do the field operations and rounding.

\subsection*{Two kinds of paths}
Use an auxiliary precision $H\ge s$ and suppose $k\ge CH\Lambda^2$
for the regularity and probability bounds below. We take $H=s$
for the first conclusion. Along a sequence of rows require each new
whole bundle of width $w=De,Dm$ on each side to have conditional
probability at most $2^{-(1-\epsilon/16)w}$ given the earlier
bundles of that side. Along a sequence of cells use the same
rule for the labels of widths $e,m$. Tests are separate.
In the passing rectangle, prescribing either width on any
$g$ selected steps has unnormalized probability at most
$2^{-(1-\epsilon/16)gw}$ per side, by summing backwards.

Use at most $C_1 H$ row steps or $C_1 Ha$ cell steps for any
fixed $C_1$. Outside a rectangle complement of probability
$2^{-\Omega(k)}$, at every such history of the realized inputs at most $R^{1-\delta}$
row indices or column indices, respectively, fail next.
Write $\mathcal R$ for this regularity rectangle. Indeed with
$l=w/a$ the log total list size is at most
$a+(1-\epsilon/16)w<l\lfloor(1-\epsilon/64)a\rfloor$.
By the folded list bound at most $2^w$ strings are exceptional
and on the rest the hit count is at most $2^{(1-2\delta)a}$,
by the choice of $C_0$. Discard histories of probability
below $2^{-k/2}$ on either side and apply this at remaining
entropy $k/2$ on the others. There are $2^{O(Ha^2)}$
histories and values. Choose $C$ last, allowing fixed
fractional losses in entropy.

\subsection{Two estimates for the empty rows}

For any $q\le C_2 H$ distinct specified rows, with $C_2$ fixed,
\begin{equation}\label{empty}
                 \Pr[\text{all empty}]\le10\pi^q .
\end{equation}
Condition on their row bundles on both sides, losing
$O(q a^2)+k/4$ entropy except on mass $2^{1-k/4}$.
On each retained rectangle the two conditional laws are
independent and have min-entropy at least $k/2$. Apply the
cell regularity argument afresh to those laws, writing
$\mathcal R$ for the resulting rectangle and using these
conditional laws for every passing test in this paragraph.
All row shifts are now fixed. On the $qR$ cells in order
put $z_{ij}=(\mu-H_{ij})/(1-\mu)$, let $G_I$ require a
passing subsequence $I$ in this conditional product, and form
\[
      W=\pi^q\sum_{|I|\le C_1 Ha}\ind_{G_I}
                           \prod_{ij\in I}z_{ij}.
\]
On the event that all $q$ rows are empty, $W$ equals the
probability that independently including cells with probability
$\mu$ gives a short passing path. On the intersection of this
event with $\mathcal R$, we have $W\ge1/2$. Indeed the mean
size is $q\lambda\le C_2 Ha$. Take $C_1>\max(20C_2,1600)$.
Exposing coins through each selected site, the loss to a failed
next test is at most $C_1 Ha qR^{1-\delta}\mu=o(1)$.

In a pair of paths, any $j$ active cell characters have
$\lceil j/2\rceil$ controlled on one path. On the intersection
discard a side below mass $2^{-\epsilon\lceil j/2\rceil e/2}$,
and otherwise normalize. The caps imply the hypotheses of
\eqref{eq:tag-cor} on the controlled half, so the absolute
integral is at most that same bound. Fixed shifts preserve
magnitudes. On uniform cells $z,z^2$ have means $0,\mu/(1-\mu)$.
After summing $2^d$ choices at an active cell its extra cost
is at most $\gamma=R^{-50}$ by taking $c$ sufficiently large.
Thus $\E W^2\le\pi^{2q}(1+\mu/(1-\mu)+3\gamma)^{qR}
\le2\pi^q$, by summing the four memberships per cell.
Hence the intersection has mass at most $8\pi^q$.
The exceptional masses are $o(\pi^q)$, proving~\eqref{empty}.

\subsection*{A comparison on passing rows}
Write
\[
     P(x)=\prod_{j=1}^t(1-x/j),\qquad
     Z_i=(\pi-P(C_i))/(1-\pi).
\]
Consider two passing row paths and functions $F_i$ on any
subset of their union, each equal to $Z_i,Z_i^2$ or
$\binom{C_i}t$. With $G_*$ their passing intersection and
$\E_0$ expectation on independent uniform cell words,
\begin{equation}\label{comp}
 \left|\E\ind_{G_*}\prod_i F_i\right|
           \le \prod_i\big(|\E_0 F_i|+\gamma\big).
\end{equation}

Indeed $P(x)=\sum_{j=0}^t(-1)^j\binom xj$. Each $F_i$
in cell characters has absolute coefficient sum at most
$2^{12at}$, since a hit costs at most $2^d$,
$\binom{C_i}j$ sums at most $R^j$ products, and the degree
in hits is at most $2t$. A nonconstant row frequency uses
$1\le l\le2t$ cells. By trace duality its coefficient on
$V_{ib}$ is $P_*(\beta_b)$ for
$P_*(z)=\sum_j c_j K(\alpha_j z)$, with $l$ nonzero $c_j$.
The first $l$ coefficients cannot all vanish by Vandermonde
invertibility. Thus $\deg P_*<2t$ leaves at least $D-2t+1$
nonzero row-word characters.

For $u$ active rows let $h$ count all active tags and put
$g=\lceil h/2\rceil$. One path has $r=\lceil u/2\rceil$
active rows, ignoring any excess. At least $r(D-2t)$ of
their row tags survive, while
\[
       u(D-2t)/2\le g\le r(D+2t).
\]
If $g\le r(D-2t)$, take $g$ of the surviving row tags on
that path. Otherwise take $r(D-2t)$ of them and append
at most $4rt\le\epsilon g/25$ uncontrolled tags, since now
$4rt/g\le4t/(D-2t)$. Prescribing a width
$w=e,m$ on those $g$ tags has negative log unnormalized
probability on either side at least
\[
          (g-\epsilon g/25)w-(\epsilon/16)rDw .
\]
Indeed the whole-bundle cap loses only the number of unprescribed
coordinates. Since $rD\le3g$, even after normalization on
sides of mass at least $2^{-\epsilon ge/2}$ this meets the
half-site estimate. Smaller sides already give that bound.
Hence every such product integrates in absolute value to at
most $2^{-\epsilon ge/2}$. This pays $2^{12at}\gamma^{-1}$
per active row by taking $c$ large. No cell-label assumption
was used. Summing the frequencies proves \eqref{comp}.

\subsection*{The chance of hitting every retained row}
Under $\E_0$, $C_i$ has binomial law with mean $\lambda$.
For $C_i>0$, $P(C_i)=-\binom{C_i-1}t$ since $t$ is odd.
In particular $Z_i\ge\pi/(1-\pi)$ on every nonempty row.
Also
\[
 \E_0\big[4^{C_i}\ind_{\{C_i\ge t\}}\big]
 \le 2^{-t}\E_0 8^{C_i}\le 2^{-t}\exp(7\lambda)\le R^{-80}.
\]
Thus $|\E_0 Z_i|\le\gamma$, $\E_0 Z_i^2\le\pi/(1-\pi)+\gamma$
and $\E_0\binom{C_i}t\le\gamma$.

Take $H=s$. On any fixed $r=R-p$ rows use the row-path sum
\[
           W=(1-\pi)^r\sum_{|I|\le C_1 s}
                          \ind_{G_I}\prod_{i\in I} Z_i .
\]
When all $r$ rows are nonempty, $W$ dominates the probability
of a short passing path under independent inclusion with
probability $\pi$. Thus $W\ge1/2$ on the intersection of
nonemptiness of all $r$ rows with $\mathcal R$. The mean size
is at most $400s$, so the probability of exceeding $C_1s$ is
at most $1/4$, and the next-test loss is at most
$C_1s R^{1-\delta}\pi=o(1)$. By \eqref{comp},
\[
       \E W^2\le(1-\pi)^{2r}
            (1+\pi/(1-\pi)+6\gamma)^r\le2(1-\pi)^r .
\]
If fewer than $p$ rows are empty we can remove $p$ rows
leaving only nonempty ones. Summing $8(1-\pi)^r$ over at
most $R^p=2^s$ choices and adding $\Pr(\mathcal R^c)$ bounds this probability by
$2^{-10s}$. Every answer otherwise requires $p$ specified
empties, so \eqref{empty} bounds each total atom by
$2^{-.93s}$. For Theorem~\ref{sel}(1) ignore sections of
$\mathcal D$ at a prescribed answer whose mass on $Z$ is below
$2^{-3s}$, at total cost $2^{-2s}$. Condition on each other
section and use the same atom bound, allowing $3s$ bits
of additional entropy loss.

\subsection{Testing many prescribed answers}

We prove Theorem~\ref{sel}(2). Multiplying an approximation
for each of the $T$ words would charge the precision $H$
once per word. We will pay for it once in all. We first
show that many prescribed empty rows are rare unless some of
the labels admit a short joint description. Section~\ref{sec:sel-degree}
uses this alternative to bound the \emph{total} degree in the
emptiness indicators. Section~\ref{sec:sel-rank} then deals
with the cost of testing the remaining products.

If $H\ge nT$ send all first labels. Otherwise take $h=C_3H$
for a sufficiently large absolute integer $C_3$, so $h=O(n^2)$.
We may assume the selector is nonconstant. Partition the words
$x_v+y_v$ by equality, discard inconsistent answers and keep
one representative per block. There are at most $T^T$ partitions.
For each, requiring equality within blocks compares two
concatenated labels, one on each side. Comparing their images
under a random linear hash of $4h$ bits has log rank at most
$4h$ and error at most $2^{-4h}$ at each entry. By subtracting
the indicators of strictly coarser exact partitions successively,
all exact partition indicators are linear combinations of these
equality tests. Fix the hashes by averaging the union of their
error events. Relabel the representatives $1,\ldots,T$, decreasing $T$ if necessary.
We need accuracy only on the event $\Delta$ that their sums
are distinct. We never condition the inputs on this event.

A position $(v,i)$ means row $i$ at word $v$. Write $H_{vij}$
for the cell hit, $C_{vi}$ for the count and $M_{vi}$ for
the indicator of zero count. All lists use distinct positions
in the same lexicographic order on $[T]\times[R]$. We use the following consequence
of the folded list bound for any law on one label. On this side
at most $2^{O(a^2)}$ words fail a whole bundle test at more
than $R^{1-\delta}$ indices. The analogous exception list
for a cell test has size at most $2^{O(a)}$. This is the
calculation for $\mathcal R$ retaining the exceptional words.
No entropy assumption is needed.

\subsection*{A second moment for repeated rows}
Take any product input law. For a set $J$ of $r=O(n^2)$ positions
condition on just their bundle values on both sides, fixing
their shifts. Put
\[
 W_J=\pi^r\sum_I\ind_{G_I}
             \prod_{(v,i,j)\in I}\frac{\mu-H_{vij}}{1-\mu}.
\]
Use at most $20a$ cells per position and at most one occurrence
of each tag $(i,j)$ in $I$. A tag can now recur because the
same row index can occur at different words. We exclude
repetitions within a path and count them between the two paths
in the square. Test passage in order, using the conditional
product and updating each side by just its earlier cell readings.
On emptiness of $J$, $W_J$ is the probability that independent
inclusion at rate $\mu$ gives such a passing
sample. We claim, also after averaging over bundle values, that
\begin{equation}\label{eq:repeat-cell}
                     \E\ind_\Delta W_J^2\le 2^h\pi^r .
\end{equation}

The indicator $\ind_\Delta$ is the determinant of the matrix
of pairwise equalities of the sums. Each equality compares
two separate labels, so by character orthogonality it is an
average of products of separate signs. The permutation
expansion therefore costs at most $T!$ in absolute coefficient
sum, which fits in $2^{h-2}$ since $h\ge Ta$.

Expand the square as for~\eqref{empty}. A shared cell contributes $z^2$ with $z=\nobreak (\mu-\nobreak H_{vij})/(1-\nobreak \mu)$. Its constant
coefficient is $\mu/(1-\mu)$. A cell used once gives $z$,
whose constant coefficient is zero. If the same tag occurs at
different positions on the two paths, split according to equality
of the summed addresses. Call equal pairs collisions. Let $b$
count collisions and $k$ count the other active sites, counting
a nonconstant $z^2$ once. Choices of constant $z^2$ terms cost
at most $(1+\mu/(1-\mu))^{rR}=\pi^{-r}$ in all. The $k$ sites
and their characters cost at most $(3rR\,2^{3a})^k\le R^{5k}$.
The collision locations cost at most $(r^2R)^b$.

If $k\ge b/20$ and $2b+k>0$, one path controls a rounded
half of the active sites with at least $k/2$ single sites.
Indeed each collision contributes one to each path and the
other active sites are single. Keep as many single sites as
possible in that half. The collision pattern is an address
mask, so the repeated-tag estimate gives an absolute integral
at most $R^{-100(2b+k)}$ per determinant term by increasing
$c$. Here we normalize the passing intersection or discard
small sides as for~\eqref{empty}.
This pays also for the $2^{6ab}$ collision characters.

If $k<b/20$, leave the collision factors unexpanded. Take
absolute values and keep just $|z|$ from the first path in
each pair, retaining
first-path passage, $\Delta$ and the collision equalities.
Expand the $b$ absolute values. Since $|z|$ has uniform mean
$2\mu$, terms with fewer than $b/20$ active characters cost
at most $2^b R^{3b/20}(2\mu)^{19b/20}\le R^{-.70b}$ times
the mass of these events. On $\Delta$ two different sums have
equal folded addresses in at most $n$ columns by the root
bound on the first symbol. Thus the masses sum over collision
choices to at most $(r^2n)^b$ by pointwise counting.

For larger supports expand the determinant and the collision
equalities. Each equality of summed addresses is again an
average of products of separate signs. The first path alone
has distinct tags, so the passing caps and~\eqref{eq:tag-cor}
pay for all $2^{3ab}$ characters with $R^{-100b}$ to spare,
taking $c$ large. Thus for $k<b/20$ the cost apart from
constant terms is at most
\[
    R^{5k}\big((r^2n)^bR^{-.70b}+T!(r^2R)^bR^{-100b}\big).
\]
Both ranges sum geometrically. Including the all-constant
term and restoring $\pi^{2r}$ proves~\eqref{eq:repeat-cell}.

\subsection*{Describing many labels at once}
Put $\eta=\delta/16$. For a batch of $q=O(n^2)$ positions,
each side has a list of at most $2^{O(qa^2)}$ records specifying
its labels on at least $\eta q$ batch positions. Unless some
record matches, emptiness of the batch implies
\begin{equation}\label{eq:retain-batch}
     1/4\le 2^q\sum_{J\text{ in the batch},\ |J|\ge(1-4\eta)q}W_J^2 .
\end{equation}
Every $W_J$ uses only the bundles of $J$ for its conditioning.

To see this, fix the inputs and sample the cells independently
at rate $\mu$. Except on probability at most
$q2^{-20a}\exp(R\mu)+q^2R\mu^2=o(1)$ the samples are short
and no tag repeats. Check passage on the current list from
scratch, deleting the first position containing a failed step
until the remaining list passes. Reuse the same samples,
conditioning each time on just the remaining bundles.

At a position call a label poor if, starting from the earlier
readings on this check, it lies on the cell exception list at
some continuation of up to $20a$ steps inside this position.
Ignore null histories. The union has size $2^{O(a^2)}$ since
a column index and its readings cost $O(a)$ bits.
If at least $\eta q$ deletions have a poor label on one side,
record the
bundles, all short samples and readings, the deletion
order, those positions and their labels from these lists.
This costs $O(qa^2)$ bits since readings are recorded just
once. Take all possible such descriptions and list just the
indicated positions and labels. A match requires only agreement
there, regardless of the rest of the description.

For at least $2\eta q$ deletions with neither label poor, fix
the deletion order and mark these deletions. Each requires
a failure on its indicated check. Require only these failures,
with neither label poor, on the prescribed sublists. We do
not condition on the deletion order. Expose samples in original
position order. Each marked test uses only earlier samples to
reach its position, regardless of deletion order. There the
failure probability with neither label poor is at most
$20a\cdot 2\mu R^{1-\delta}\le R^{-\delta/3}$ on short samples,
since at each prefix at most $2R^{1-\delta}$ columns can fail.
Multiplying these bounds and summing over at most
$(2q+2)^{q+1}$ marked orders costs $o(1)$, by
$R^\delta>n^{1000/\delta}$. Thus absent a matching record,
with probability at least $1/2$ a sublist of the stated size
passes. Ignore the deletion decisions for each fixed sublist,
sum its passing probability on the empty event and apply
Cauchy--Schwarz. This gives~\eqref{eq:retain-batch}.

\subsection{A polynomial of bounded total degree}\label{sec:sel-degree}

For each prescribed answer require the empties on the listed
rows and forbid any others through the last listed row.
Invalid lists contribute zero. For zero include also the
cases of shorter complete lists, forbidding every unlisted
row. These disjoint cases number at most $2^{O(Ts)}$ jointly.
In one case let $N_v$ count forbidden empties at word $v$.
The required empties cost only $Ts/a$ factors. We show how
to test that every $N_v$ vanishes.

For one count $N$, the product $\prod_{j=1}^z(1-N/j)$
agrees with $\ind_{\{N=0\}}$ up to $N=z$. In several
coordinates a term of high total degree should therefore
require many empty positions. The obstruction is a matching
record in~\eqref{eq:retain-batch}. We insert a cutoff in the
polynomial so that, wherever a difference of high total order survives,
the labels in any such record have small joint probability.

\subsection*{Differences in several variables}
Put $Q=\lceil2^{24}h/\eta\rceil$ and $B=C_4 a^2$ with $C_4$
a sufficiently large absolute integer. For $z\in\{0,\ldots,R\}^T$
write $z(S)=\sum_{v\in S}z_v$. On the first side let $p_U$
denote the original marginal law of the labels on $U$, with
$p_\varnothing=1$. Call $S$ heavy at $z$ if
\[
     F_z(S)=\sum_{U\subseteq S}2^{Bz(U)}p_U(x_U)>1+|S|.
\]
Use the same definition on the other side with its own law.
Let $A_z$ be
\[
                 \prod_v\prod_{j=1}^{z_v}(1-N_v/j)
\]
times the indicator that neither side has a heavy subset
of the indices with $N_v>0$.

At the top vector this is our test. Telescope in all
coordinates to write it as the sum over $z$ of
\[
    D_z=\sum_{U\subseteq I}(-1)^{|U|}A_{z-\ind_U},
       \qquad I=\{v:z_v>0\}.
\]
If $D_z\ne0$, each $v\in I$ has $N_v\ge z_v$. Indeed at
$N_v=0$ toggling that coordinate cancels the terms, including
the indicator. At $0<N_v<z_v$ every corner vanishes.
Also no $S\subseteq I$ is heavy at $z-\ind_I$, since then
every corner would vanish. Thus on either side
\[
                    p_S(x_S)\le(1+T)2^{-B(z(S)-|S|)}
\]
in the notation of that side.

Drop $D_z$ for $z([T])>Q$. A nonzero such difference supplies
$Q$ forbidden empty positions, at most $z_v$ at each word.
Use~\eqref{eq:retain-batch} under the original product.
If a record matches, its set of word indices $S\subseteq I$
has $z(S)\ge\eta Q$. Over all batches there are
$2^{O(Qa^2)}$ records. Thus the probability of any such
match over all dropped differences is below $2^{-2Q}$ by the atom bound and
$\eta Q-T\ge\eta Q/2$, choosing $C_4$ last.
Otherwise enlarge the sum in~\eqref{eq:retain-batch} to all
sets of retained positions and use~\eqref{eq:repeat-cell}.
The additional cost on $\Delta$ for any such drop is at most
\[
       4\cdot2^{Q+h}\sum_{r=\lceil Q/2\rceil}^{Q}
                 \binom{TR}r\pi^r \le 2^{-2Q}
\]
since $TR\pi\le400Ts\le400h$. Only retained sets were counted.

\subsection*{Testing the indicators}
Heaviness is a condition on one side alone, but the set of
positive counts is known to neither side. A heavy set lets
one party describe some of its labels cheaply. The other
can then compute the corresponding counts.
Fix a remaining corner $z$. On one side start with all indices
live and $W$ empty. Keep in $W$ the indices whose labels have
been sent and whose counts are positive. If $W$ contains a
heavy subset the indicator is zero. If no heavy subset of the
live indices exists this side is done. Otherwise take such a subset $S$. Then
\[
            F_z(S)-F_z(S\cap W)>|S\setminus W|\ge1 .
\]
Thus for some nonempty $V\subseteq S\setminus W$,
\[
        \sum_{U\subseteq W} 2^{Bz(U\cup V)}
               p_{U\cup V}(x_U,x_V)>(2T)^{-|V|},
\]
by grouping terms according to their indices outside $W$
and using $\sum_{V\ne\varnothing}(2T)^{-|V|}<1$.
Summing the left side over all $x_V$ gives
$2^{Bz(V)} F_z(W)\le2^{Bz(V)}(1+T)$.

Send only $V$ and the labels from this public list of at most
$(2T)^{|V|}2^{Bz(V)}(1+T)$ possibilities. The other party
reports which new counts are positive. Add their indices to
$W$, discard the zeros from the live set and repeat. Discarding
a zero cannot remove an all-positive witness. The transcript
cost is $O(BQ+T\log(2T))=O(ha^2)$ since each index is sent
at most once per side.

Every transcript specifies a rectangle. There are at most
$\binom{Q+T}T2^T\le2^{Q+2T}$ corners. Thus, including the
required factors and summing over corners, we have a polynomial
of degree $O(h)$ in the $M_{vi}$ with coefficients of log rank
$O(ha^2)$. There are at most $2^{O(ha)}$ monomials since
$TR\le2^{2a}$. Remove repeated powers of bits.

\subsection{Approximating the polynomial}\label{sec:sel-rank}

A union bound over the monomials could require precision of
order $ha$ for each one. We first group terms so that only
$2^{O(h)}$ tests remain. For this it suffices to leave
$O(h/a)$ emptiness indicators per term, since a position
costs $O(a)$ bits to specify. We charge the cost of
truncating the expansion to lists of positions that can be
shared by many monomials.

\subsection*{Choosing pivots}
Process each monomial in the fixed order. On each side use
the law given its earlier pivot bundles, so both parties know
the exception lists. If either
label belongs to the whole bundle exception list, send it
from that list and test the factor exactly at cost $O(a^2)$
bits. Otherwise test passage of both bundles on both sides.
Keep $M_{vi}$ on failure. On passage expand
\[
       M_{vi}=P(C_{vi})+(M_{vi}-P(C_{vi})).
\]
Choosing the difference makes this position a pivot. Exchange
its bundles for subsequent tests and drop terms reaching
$u=\lceil h/a\rceil$ pivots.

Fix a numerical list $L$ of $u$ pivots. Let $G_L$ be passage
along this list, testing each bundle given just the preceding
pivot bundles. Let $E_L$ be the event that some monomial
loses a nonzero term at this list. Then
\[
 \ind_{E_L}\le \ind_{G_L}\prod_{(v,i)\in L}\binom{C_{vi}}t .
\]
Indeed each pivot difference vanishes for $C_{vi}\le t$,
and the tests on the list ignore all nonpivot bundles.
The right side is nonnegative, so we may forget the rest of
the transcript. It remains to justify~\eqref{comp} on this
one passing path with the indicated factors.
For $\ell$ active positions put $K=\ell D$. Take the
controlled half $G$ entirely from the surviving row sites,
as $D-2t>(D+2t)/2$. In particular $|G|\ge K/3$.
Apply the repeated-tag estimate with the mask requiring
at least $|G|/100$ single sites in $G$.

If the mask fails, at least $99|G|/100$ of the $K$ row
addresses share a summed value with another row address.
Indeed the row and cell tags are disjoint. Each fiber of
size $j\ge2$ saves $j-1\ge j/2$ distinct values. Hence there
are at most $m_0=\lfloor9K/10\rfloor$ values. Fix the right
input. A list of $m_0$ words and $K$ indices into it now
determine all the left address blocks. By the whole-bundle
cap, the mass of such passing paths is at most
\[
       m_0^K 2^{em_0}2^{-(1-\epsilon/16)Ke}
             \le 2^{-\epsilon Ke/6},
\]
since $K\le2^{2a}$ and we may take $\epsilon e\ge318a$.
As in~\eqref{comp}, both bounds pay $2^{12at}\gamma^{-1}$
per active position on taking $c$ large. Thus
$\Pr(E_L)\le (2\gamma)^u$. Summing over pivot lists
costs at most $(TR)^u(2\gamma)^u\le2^{-10h}$.

\subsection*{Rows failing a test}
Set $q=\lceil2^{16}h/(\delta a)\rceil$. We now reduce the
number of factors kept on failure. While at least $2q$
of these remain untested, some side fails at $q$ of
them. Choose such a side and batch by a fixed rule using
the test results already exchanged. For a fixed numerical
pivot list, side and batch, let $\mathcal A$ require on that
side alone that all $q$ tests fail outside the corresponding
row exception lists. Each test uses only that side's earlier
pivot bundles. Conditioning on $\mathcal A$ therefore preserves
independence and leaves the other marginal unchanged.

Use~\eqref{eq:retain-batch} on the product given $\mathcal A$,
ignoring the rest of the transcript. Null restrictions may
be handled arbitrarily. If a record matches on either side,
send its index and test and remove the recorded factors.
This costs $O(qa^2)$ bits per $\eta q$ or more removals,
hence $O(ha^2)$ altogether. If no record matches, drop the
term. For a consequential drop all batch positions must be
empty. By~\eqref{eq:retain-batch} and~\eqref{eq:repeat-cell}
the probability of such a drop together with $\Delta$,
given $\mathcal A$, is at most
$4\cdot 2^h4^q\pi^{(1-4\eta)q}$.

For each pivot list and each input on one side, at most
$(u+1)TR^{1-\delta}$ positions fail outside the lists on
that side, summing over prefixes and words. Hence the sum
of $\Pr(\mathcal A)$ over batches on that side is at most
$((u+1)TR^{1-\delta})^q$, by counting the possible batches
pointwise and then averaging. Summing over both sides and
all pivot lists, the cost is at most
\[
  4\cdot2^h(1+TR)^u
     \left(8(u+1)TR^{1-\delta}\pi^{1-\delta/4}\right)^q
     \le 2^{-10h}.
\]
Indeed $(u+1)T\le R^{\delta/6}$ and
$\pi\le R^{-1+\delta/15}$ make the bracket at most
$R^{-\delta/2}$. No other transcript data enter the event,
so no union over monomials is needed.

\subsection*{Distributing the remaining differences}
Distribute the retained pivot differences only now. There
are fewer than $u+2q$ actual $M_{vi}$ factors in each term.
Group by their set of positions, giving at most
$(1+TR)^{u+2q}=2^{O(h)}$ groups. Each coefficient has log
rank $O(ha^2)$. Indeed each monomial has $2^{O(h)}$ branches,
each with $O(ha^2)$ bits of communication. Each branch has $O(h)$ factors
$P(C_{vi})$, each of log rank $O(a^2)$ since it expands into at most $(1+R)^t$
products of at most $t$ hits, each product tested by sending
bundles and cell labels in $O((D+t)(e+m))$ bits.

For a group exchange the remaining bundles for $O(ha^2)$ bits.
On each transcript the shifts are fixed and each hit is a
union of $2^{O(a)}$ rectangles by exchanging cell labels.
Test absence from this entire union of $M\le2^{O(a)}$
rectangles as in~\cite[Section~5.1]{walsh}. Treat the empty
union exactly. For $0\le j\le\lceil\log M\rceil$ independently
retain rectangles with probability $2^{-j}$. Multiply one
minus their count at the entry over these scales. An uncovered
entry gives one. At an entry covered $z>0$ times the scale
$\lceil\log z\rceil$ gives a single hit with probability at
least $1/(2\mathrm e)$. Multiply $O(h)$ independent copies
to make the total error over groups at most $2^{-3h}$.
Each factor has rank at most $M+1$, so the log rank is
$O(ha^2)$. Each entry belongs to just one transcript and
averaging fixes the coins.

We can now multiply by the group coefficients, sum the terms
and restore the partition indicators within the same log rank
bound. There are $2^{O(Ts)}$ cases
and partitions with the original value of $T$, so $h=C_3H$
with $H\ge Ts$ pays for all errors. This proves Theorem~\ref{sel}.

\section{Separating the selected projection}\label{sec:cover}
The first construction selects a projection from the sum.
The second uses a fixed list. In both we separate the quadratic
bits of one good projection from the rest.

\subsection{One selected projection}\label{sec:one-projection}
\begin{proof}[Proof of Theorem~\ref{thm:seed} with the logarithmic bound]
Assume $k\ge CP T^4a_T(\rho+\Lambda^2)^2$. Put
\[
    s=E(C_sP),\quad p=E(10s),\quad m=2E(\lfloor k/16\rfloor)
\]
and take $l,h,J$ and the map $\mathcal C$ of Lemma~\ref{lem:advice}
at $T,p,d$.
Let $a_{\text{row}}=E(C_0\Lambda)$ be the row index width in
Theorem~\ref{sel}. Choose $C_s\ge\max(2^{20},C_0)$ sufficiently
large. Then $a_{\text{row}}\mid s$ since $P\ge\Lambda$ and both
widths are twice powers of three. Increasing the absolute entropy
constant last,
we have $k/5\le m\le4k/5$, $s\mid m$, $1000s\le m$,
$h\le m/100$, $l\le m/2$ and $T\le n$. Use the selector
$\sigma$ of Theorem~\ref{sel}. On $z\in\bits^n$ put
\begin{equation}\label{eq:precise-map}
 \begin{split}
 U(z)&=Q_{m,l}(P_{\sigma(z)}z),\qquad t(z)=\pr_p U(z),\\
 A_t(z)&=\sum_{i=1}^n z_i t^{i-1},\qquad
 G(z)=\mathcal C\big(U(z),(t(z),A_{t(z)}(z))\big).
 \end{split}
\end{equation}
Here $P$ with a subscript is the folded projection of length
$m$ with index length $s$ and stride $\lfloor .80s\rfloor$.
The map $Q_{m,l}$ takes the first $l$ bits of the product of
the two halves in the field of degree $m/2$. Evaluate $A_t$
in degree $p$ and apply $\mathcal C$.
This use of a prefix to evaluate an advice polynomial follows
Li~\cite[Theorem~5.10 and Lemma~5.11]{li26}. Here the coefficients
are the bits of the sum itself. Thus after the prefix is fixed the
fingerprint splits into a sum of two linear forms.

\proofstep{Defining the score}
Take $j=r+1\le T$ and $Z_0,\ldots,Z_r$ as in
Section~\ref{sec:seed}. Use a Boolean test of the $j$
answers and $Y$, subtracting its mean with a uniform
distinguished answer. Denote the resulting function of
the answers by $b_Y$. By the test characterization of variation distance it
suffices to bound
\begin{equation}\label{eq:score}
 \left|\E\omega(X)F(X,Y)\mathcal J\,
       b_Y\big((G(Z_i))_{0\le i<j}\big)\right| .
\end{equation}
At each index on each side mark projected values of
probability greater than $2^{-\lfloor .79m\rfloor}$.
The folded list bound gives, at an independent uniform
index, marked probability at most
$\nu=2^{-\lfloor .19s\rfloor}+2^{m-k}$.
Indeed the exceptional strings have mass at most $2^{m-k}$,
and on the others at most $2^{\lfloor .81s\rfloor}$ indices
are marked. Apply Theorem~\ref{sel}(1) once per side. Discarding
marks at $\sigma(Z_0)$ costs at most
\begin{equation}\label{eq:marked}
        2\big(2^{\lfloor .09s\rfloor}\nu+2^{-2s}\big)
           \le2^{-4P}.
\end{equation}
We make no demand on the changed words.

Sum over numerical tuples $\mathbf s=(s_i)_{i<j}$, keeping
$I_{\mathbf s}=\prod_{i<j}\ind_{\{\sigma(Z_i)=s_i\}}$ inside
the expectation in~\eqref{eq:score}.
On any product of restrictions of the two laws, both
$I_{\mathbf s}\mathcal J F$ and $I_{\mathbf s}\mathcal J$ admit
approximation with parameters $(D,Ts)$ where
$D=C'(\rho+\Lambda^2)$. Indeed at precision $q\ge Ts$
approximate each of the three factors at $2q$.
For the selector product use Theorem~\ref{sel}(2).
For $\mathcal J$ expand the inequalities by inclusion and
exclusion. A set of equalities $Z_i=Z_0$ compares just two
concatenated labels, one on each side. Compare their images
under a random $4q$-bit linear hash. The rank is at most
$2^{4q}$ and the error at most $2^{-4q}$, so all $2^T$ terms
together cost $O(q)$ in log rank and error at most $2^{-2q}$.
For $F$ Section~\ref{sec:obsprod} gives log rank
$O(q(\rho+1))$ since $2q\ge TP$. Fix the draws by averaging.
Log ranks add under entrywise products, and the union bound
costs at most $2^{-q}$.

\proofstep{Fixing the projection indices}
Fix a tuple. Write $f_0,g_0$ for the identity and put
\[
         x_i=P_{s_i}f_i(X),\qquad y_i=P_{s_i}g_i(Y).
\]
On each side keep the unmarked set at $s_0$. Discard it if its
mass is below $2^{-h}$. On the second side decompose the tuple
of labels into affine pieces of slope at least $\alpha=1/(20T)$.
For the remaining law take a coset maximizing mass times
$2^{-\alpha\dim}$. Compare with its subcosets for the slope
bound and with the whole space for relative mass at least
$2^{-m/20}$. Remove the piece and repeat until the remaining
original mass is below $2^{-h}$. Each retained second piece
has original mass at least $2^{-h-m/20}$. Thus its direction
projects in block zero to dimension at least $\lfloor .70m\rfloor$,
by the atom bound and $h+m/20+1\le .09m$. The first label $x_0$
has min-entropy at least $.76m$ under its retained law.

\proofstep{A cover that can vary with the first input}
Take the resulting product law and put
$U=(Q_{m,l}(x_i+y_i))_{i<j}$ in dimension $A=jl$.
Use coordinates $y$ on the second affine piece of dimension
$M\le Tm$. Up to separate terms, $\xi\cdot U$ has the form
$B_\xi(X)\cdot y$, with $B_\xi(X)$ linear in $\xi$.
For a nonzero frequency $\zeta$ confined to block zero,
\begin{equation}\label{eq:rowgap}
                  H_\infty(B_\zeta(X))\ge g,\qquad g=m/3 .
\end{equation}
Indeed the polar pairing on the full block is nondegenerate,
so restricting the second side loses at most $m-\lfloor .70m\rfloor$
bits from the min-entropy of $x_0$.

Put $K=g/(16J)$. We have
\begin{equation}\label{eq:large}
        K\ge 2A+2h,\qquad
        K\ge C_* hD^2\alpha^{-1}\log(4M/K)
\end{equation}
for the approximation parameter $D$ above. Indeed
$A=O(T^{5/2}P)$, $h=O(T^{3/2}P)$, $J=O(T^{3/2})$ and
$\log(4M/K)=O(a_T)$. Thus both requirements follow from
$m\gg PT^4 a_T(\rho+\Lambda^2)^2$.

For a particular $X$ call $\xi$ exceptional if $B_\xi(X)$
has probability above $2^{-K}$ in its law. On the complement
of this event the sign $(-1)^{\xi\cdot U}$ has unnormalized
correlation at most $2^{-h}$ against either retained factor
times any separate weights bounded by one. This is immediate by mass alone if the complement has mass
below $2^{-h}$. Otherwise restrict the first
law to it. The first label $B_\xi$ retains min-entropy at
least $K-h\ge K/2$. The second law is unchanged. Apply
Lemma~\ref{lem:slope} and absorb the separate signs.
Importantly, the first weight may depend on which other
frequencies are exceptional at $X$.

Outside a set of first inputs of mass below $2^{-h}$, no
sum of at most $2J$ exceptional frequencies can equal a
nonzero $\zeta$ confined to block zero. Pad the list with
zeros. For a fixed list of frequencies there are at most
$2^{2JK}$ possible sums of their heavy labels. By linearity
the sum must be $B_\zeta(X)$, so~\eqref{eq:rowgap} and a
union bound give a cost at most $2^{2J(A+K)-g}$. Discard
these first inputs. Together with the previous discards
this costs at most $3\cdot2^{Ts-h}$ over numerical tuples.
We keep the law unchanged and multiply the first weight by
the indicator of the retained first inputs.

\proofstep{Putting the comparisons together}
Let $\nu$ be the product on this piece multiplied by that
indicator and $I_{\mathbf s}\mathcal J$, and put
$\nu'=\omega F\nu$. The exceptional sets $S_X$ just constructed
meet both hypotheses of Lemma~\ref{lem:advice}, including
\eqref{eq:freq} for each of the two measures.

First charge the event that a changed advice agrees with
the distinguished one while $\mathcal J=1$. For a fixed
competitor this requires the distinguished prefix to equal
some $t$ with $A_t(Z_i+Z_0)=0$. For fixed $t$ the root
event is a union of at most $2^p$ disjoint rectangles.
Specify the first side's evaluation and check the other
side. On each rectangle keep $I_{\mathbf s}\mathcal J$
and replace the distinguished prefix indicator by $2^{-p}$.
The difference has a Fourier expansion with absolute
coefficient sum at most one, entirely on nonzero frequencies
confined to block zero. None is exceptional, so the cost is at
most $2^{-h}$ per rectangle. In the main term at most
one numerical tuple contributes at each input pair, and
the nonzero polynomial has fewer than $n$ roots. The resulting
cost is at most $Tn2^{-p}+T2^{Ts+2p-h}$.

On the valid part use Lemma~\ref{lem:advice}. Separate
evaluation on $f_i(X)$ and $g_i(Y)$ supplies the two
contributions to each $A_t$. For each tuple the piece
masses sum to at most one. Moreover the masses of $\nu$,
weighted by these piece masses, sum to at most one \emph{over
all tuples}, since $I_{\mathbf s}$ selects just one. Thus the
full score~\eqref{eq:score} is bounded by
\[
 2^{-4P}+3\cdot2^{Ts-h}+Tn2^{-p}+T2^{Ts+2p-h}
            +2^{-100p}+2^{Ts-h/3}\le2^{-a}.
\]
Here $s\ge2^{20}P$, $p\ge20s$, $T\le n$ and $h\ge100Tp$.
Transposing the sign tests and interchanging the inputs
gives the other disclosure with the same map.
\end{proof}

\subsection{Dimension expansion by varying the pivot order}\label{sec:expansion}

The second construction needs an explicit list of linear maps
whose combined image expands every subspace of dimension at
most half the ambient dimension. Such lists follow from
monotone expansion~\cite[\mbox{Corollary~1.3}]{dw}, \cite[Theorem~0]{by}.
Here is a direct finite construction. We apply the pivot argument of
Dvir and Shpilka~\cite[Section~2.1, Claim~2.1]{ds} to many orders at once. A shear that moves
the coordinates also moves the order. In Fourier space these two
motions cancel in one direction and leave the plane shears
of the Margulis--Gabber--Galil argument~\cite[Section~2]{lee}.

\begin{lemma}\label{lem:grid}
For each $w\ge1$ there is an explicit list of $O(1)$ partial
permutation matrices, including the identity, such that for every
$r$-dimensional subspace $W$ over any field,
\[
             \dim\sum_i T_i W\ge r+10^{-5}\min(r,w-r).
\]
\end{lemma}

\begin{proof}
First take $w=a^3$ and label the coordinates by
$G=(\mathbb Z/a\mathbb Z)^3$. We prove the bound with
$c=10^{-4}$ in place of $10^{-5}$. The identity suffices for $a=1$.

\proofstep{Choosing the maps}
Take the unit translations in the three coordinates. Also,
for $(i,j)=\nobreak (1,2),(2,1)$, $h=\pm3$ and $b=-3,\ldots,3$,
take the permutation $x\mapsto Ax$ given by
\[
    (Ax)_i=x_i,\qquad (Ax)_j=x_j+h x_i,\qquad
    (Ax)_3=x_3+b x_i .
\]
For each permutation use representatives in $[0,a)^3$ and split
its domain by the three carries, the integer multiples of $a$
subtracted in reducing the result. The number of parts is bounded
absolutely. For each part include the map taking $e_x$ to
$e_{\pi x}$ on that part and to zero elsewhere. Include the identity.

\proofstep{Comparing the orders}
Write $W'=\sum_i T_iW$, $s=\min(r,w-r)$ and suppose
$s>0$ and $\dim W'\le r+cs$.
For the proof alone take a prime $Q>10^4a^6$. For
$t\in(\mathbb Z/Q\mathbb Z)^2$, represented in $[0,Q)^2$,
order the coordinates by increasing
\[
             \theta_t(x)=t_1x_1+t_2x_2+Qx_3 ,
\]
breaking ties arbitrarily. For uniform $t$ the probability of
any tie is at most $c$. Each distinct pair either cannot tie
or imposes a nontrivial linear equation modulo $Q$, and
there are fewer than $a^6$ pairs.

Let $S_t$ consist of all last nonzero coordinates of vectors
in $W$ and define $S'_t$ likewise for $W'$. Elimination gives
$|S_t|=r$ and $|S'_t|=\dim W'$, with $S_t\subset S'_t$.
Fix $i,j,h$. Choose $b$ so that
\[
            t'_i=t_i+h t_j+bQ\in[0,Q),\qquad t'_j=t_j .
\]
This permutes the parameters and $|b|\le3$. For the corresponding
$\pi x=Ax$, the difference $\theta_t(\pi x)-\theta_{t'}(x)$
is constant on each part. The same holds for a translation
with $t'=t$. Hence if there are no ties at $t'$, then
$\pi S_{t'}\subset S'_t$. Indeed apply the partial map on
the part containing the last nonzero coordinate of a vector.
Consequently, for each of the four shears and three translations,
\[
                 \E_t |S_t\mathbin\triangle\pi S_{t'}|\le4cs .
\]
The symmetric difference has size at most $2cs$ off the tie
event and at most $2s$ always.

\proofstep{Where the Fourier mass goes}
Only the pivot sets enter the next calculation. Take the
unitary complex Fourier transform $F_t$ of $\ind_{S_t}-r/w$
on $G$. Its squared norm is $R^2=r(1-r/w)\ge s/2$.
Give $(t,v)$ the law $\mu$ with $t$ uniform and $v$ of
conditional mass $|F_t(v)|^2/R^2$. Thus $v\ne0$ almost surely.
Use representatives in $[-a/2,a/2)$ for the frequencies.

For each translation Parseval gives
\[
    \E_\mu|1-\exp(2\pi\mathrm i v_j/a)|^2\le4cs/R^2\le8c .
\]
The modulus is at least $4|v_j|/a$ by concavity of sine on
$[0,\pi/2]$. Hence, except on mass at most $385c$, we have
$t\ne0$ and $|v_j|<a/16$ for all three coordinates. Call these
pairs with $v\ne0$ good.

For a shear put $\tau(t,v)=(t',A^{\mathsf T}v\bmod a)$.
This is a permutation even though $A$ depends on $t$. Comparing
$S_t$ with $AS_{t'}$ and applying Parseval gives
\[
    \E_t\sum_v |F_t(v)-F_{t'}(A^{\mathsf T}v)|^2\le 4cs .
\]
For any set $B$ of pairs it follows that
\[
              \mu(B)\le\tfrac54\mu(\tau B)+40c ,
\]
by $|u|^2\le\tfrac54|v|^2+5|u-v|^2$.

The two integer coordinates
\[
                      y_i=Qv_i-t_i v_3,\qquad i=1,2 ,
\]
cannot both vanish on a good pair. Otherwise reduction modulo
$Q$ gives $v_3=0$ and then $v=0$. Moreover each absolute row sum
of $A^{\mathsf T}$ is at most seven, so the frequency does not
wrap on a good pair. Thus $\tau$ fixes $y_j$ and takes $y_i$ to
\[
       Q(v_i+h v_j+b v_3)-(t_i+h t_j+bQ)v_3=y_i+h y_j .
\]

Divide the good pairs into $H$ with $|y_1|\ge|y_2|$ and
$V$ with $|y_1|<|y_2|$. Apply the two shears changing $y_1$
to $V$ and the two changing $y_2$ to $H$. All four images
are disjoint. In each image the changed coordinate dominates
strictly and the sign of its ratio to the other coordinate
is the sign of $h$. Consequently
\[
     2(1-385c)\le2\mu(V)+2\mu(H)\le\tfrac54+160c ,
\]
which is impossible.

\proofstep{Passing to arbitrary dimensions}
Use blocks of size $a^3$ for $a=\lfloor w^{1/3}\rfloor$, with
the last block possibly shorter. There are at most eight blocks.
Use each grid map from each input block to each output block
separately, extending by zeros and truncating as needed, and
include the identity.
Let $U$ be the sum in the grid space of all block projections
of $W$, and put $u=\dim U$. The output contains, independently
in each block, the restriction of the grid expansion of $U$.
Thus its gain $d$ over $r$ is at least $c\min(u,a^3-u)$,
by counting the gain on the first block alone and retaining
each of the other projections. Also $r\le8u$ and
$w-r-d\le8(a^3-u)$, since restriction cannot increase
codimension. Hence $\min(r,w-r)\le(8/c+1)d$.
\end{proof}

\subsection{Adding the answers over a list}\label{sec:rate}

Here we can choose the good projection separately on each pair
of affine pieces in the proof. It need not be a function of the
sum. The algorithm adds all row answers. To make one row uniform
even given the others, we include the row number in the advice.

\begin{lemma}\label{lem:directions}
Put $D=n/k$ for $1\le k\le n$. For $n$ sufficiently large
compared with a fixed power of $2D$, there is an explicit list
of $(2D)^{O(1)}$ binary linear maps $P_i$ from $n$ bits to
$m\ge n/(2D)^{O(1)}$ bits, with $m/2$ admissible, such that
every subspace of dimension at least $k/2$ has image of
dimension at least $.9m$ under one of the maps.
\end{lemma}

\begin{proof}
We use the iteration of Li and Zhong~\cite[Section~3]{lzdir}
with a higher target rate. Take the $d$ maps of
Lemma~\ref{lem:grid} in dimension $w$, with gain constant
$c'=10^{-5}$. Put $\gamma=c'/(50(d+1))$, using a common
upper bound for $d$.
On a pair of $w$-bit blocks use the two projections and
the maps $(x,y)\mapsto x+T_i y$. Let the input space $W$ have
dimension $r\le1.8w$. Some image has dimension at least
$(1+\gamma)r/2$. Otherwise the axis intersections
$U=\{x:(x,0)\in W\}$ and $V=\{y:(0,y)\in W\}$ have dimensions
between $(1-\gamma)r/2$ and $(1+\gamma)r/2$ by the projection
bounds. Each $U+T_i V$ lies in the corresponding image of $W$.
Thus
\[
          \dim\sum_i T_i V\le \dim U+d\gamma r ,
\]
since adjoining each $T_iV$ to $U$ costs at most $\gamma r$
dimensions. This gives a gain over $\dim V$ of at most
$(d+1)\gamma r$. But $r>0$ in this case and
$\min(\dim V,w-\dim V)\ge r/25$ by $r\le1.8w$ and
$\gamma\le1/100$. The gain is at least $c'r/25$, a contradiction.
Above rate $.9$ the larger projection keeps at least that rate.

Take $s_0=\lceil\log_{1+\gamma}(6D)\rceil$ and pad by zeros to
$2^{s_0}m$ bits, with $m$ least twice an admissible degree
that suffices. Since $2^{s_0}\le 2(6D)^{1/\log(1+\gamma)}$,
we have $n/2^{s_0}\ge4$ in the stated range. Thus padding
costs a factor at most three in length.
The initial rate is at least $1/(6D)$. List all paths of
$s_0$ halvings. The rate estimate proves the assertion,
and both $2^{s_0}$ and the list length are polynomial in $2D$.
The stopping test $(1+\gamma)^{s_0}\ge6D$ uses rational arithmetic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:seed} with the rate bound]
Put $D=n/k$ and suppose
\begin{equation}\label{eq:ratecost}
          k\ge C P T^4a_T(\rho+1)^2D^{A_0}.
\end{equation}
To the list in Lemma~\ref{lem:directions} add all pairwise sums
$P_i+P_j$ for $i<j$. Write $M_v$ for the resulting maps.
Let $L$ be their number. Keep $s,p$ from Section~\ref{sec:one-projection} and $m$
from Lemma~\ref{lem:directions}. Apply Lemma~\ref{lem:advice} at $(T',p,d)$
with $T'=LT$ to get $l,h,J,\mathcal C$.
We have $T'\le n$ and $l\le m/2$ for large enough $A_0,C$.
At row $v$ put $U_v(z)=Q_{m,l}(M_v z)$ as in~\eqref{eq:precise-map},
$t_v=\pr_p U_v(z)$ and use the answer
\[
       \mathcal C\big(U_v(z),(t_v,A_{t_v}(z\mathbin\Vert v))\big),
\]
appending the $\lceil\log L\rceil$ bits of $0\le v<L$
to the coefficients in the advice polynomial. Put this tag
on the first side and append zeros on the second.
The output is the binary sum of the $L$ answers. The row
index and the summation play the same roles as in Li's merger
for jointly affine rows~\cite[Lemma~5.13 and (5.7)]{li26}.
Here the exceptional frequencies can depend on the row.

\proofstep{Finding a row in the proof}
Decompose the first input alone at slope $1/(20D)$ and
the whole second tuple of at most $T$ original and changed
inputs at slope $\alpha=1/(20TD)$, before any projections.
The dimensions are at most $n,Tn$, respectively, so a
retained piece has original mass at least $2^{-h-k/20}$.
Since $h\le k/20$, each direction projects on the original
input to dimension at least $k/2$. The discarded mass is at
most $2^{1-h}$ over the two sides.

On a pair of pieces choose $i,j$ for which the left direction
has image of dimension at least $.9m$ under $P_i$ and the
right one has such an image under $P_j$. We claim that one
row has image dimensions adding up to at least $1.2m$.
Indeed, use either map if its image on the opposite side has
dimension at least $.3m$. Otherwise $i\ne j$ and $P_i+P_j$
has rank greater than $.6m$ on each side by subadditivity.
On this row every nonzero frequency has cross rank at least $.2m$,
since its polar pairing is nondegenerate before restriction.

\proofstep{Separating that row}
Put this row first in the tuple of at most $T'$ words.
The centered test of the final sums is centered in its
first row answer for every choice of the others, since
adding a fixed string preserves uniform measure. There
is no selector indicator. The two retained factors are
$\mathcal J F$ and $\mathcal J$, with approximation cost
$O(\rho+1)$ by the same product and equality estimates.
Use~\eqref{eq:rowgap} with $g=m/(100D)$. Indeed the
cross term on the chosen row has rank at least $.2m$, and the
first law has slope $1/(20D)$ on its affine piece. Thus every
atom of its image under this map has mass at most $2^{-g}$.

For~\eqref{eq:large} the approximation parameter is now
$O(\rho+1)$. We have
\[
 \begin{gathered}
 M\le Tn,\quad J=O((T')^{3/2}),\qquad
 A=O((T')^{5/2} P),\quad h=O((T')^{3/2} P),\\
             K=m/(1600DJ),\qquad
             \log(4M/K)=O(\log(2T)+\log D).
 \end{gathered}
\]
Both inequalities therefore hold if
$k\ge C P T^4a_T(\rho+1)^2(2D)^{O(1)}$,
since $L,n/m\le(2D)^{O(1)}$. This is~\eqref{eq:ratecost}
with $A_0$ and then $C$ sufficiently large. The exceptional
sets and the bound for discarded mass now apply with $T'$.

For the prefix comparison the polynomial for two different rows
is nonzero by the appended coefficients. For the same row on
different arguments it is nonzero on $\mathcal J=1$.
There are at most $2n$ roots, and fixing a root test still
uses at most $2^p$ disjoint rectangles. Thus the collision
cost is at most $2T'n2^{-p}+T'2^{2p-h}$. The comparison by
Lemma~\ref{lem:advice} is unchanged. Thus the preceding score
bound applies with $T'$ in place of $T$, one tuple of projections
and no marked values. We average the bounds over the pieces,
since the row singled out on each pair was used only in the proof.
For the other disclosure put the row tag on the other summand.
This leaves its sum, and therefore the map, unchanged.
\end{proof}

\section{Counting in a hash cell}\label{sec:cells}

Following Li~\cite[Sections~4.1--4.4]{li26}, we retain the seed
in the output and use it to start a sequence of linear reads. Together the
seed and the hash value specify a cell. We shall compare higher
moments of its size within each class of the observation.

There is a mismatch in lengths. The reads furnishing the last
few bits at low error need a longer key than the seed we can afford.
To generate that key, we first print some of the output bits.
For a pair each source supplies the key to read the other one.
For a sum the key is itself a sum. In the comparison with a fresh
seed, fixing one component leaves a translate of the other.
We can then average the error over the source that supplies it.

\subsection{Parameters}
We aim at $h-u-r$ bits and put $\lambda=2^r$, $M=J\lambda$.
For unequal sum thresholds disclose $Y$ and use $h=k_1$.
Take a multiple $H\ge4$ of four, the number of moments to be
compared. We require
\begin{equation}\label{eq:cost}
 k_*\ge C H^6 a_H(\Lambda+r+u)\mathcal R_n(k_*,\rho) .
\end{equation}
For the basic length in Theorem~\ref{thm:length}, take $H=4$ and $r=2b-2$
in~\eqref{eq:cost}, allowing half-integral $b$ again.
We may work with flat sources, uniform on sets of sizes
$2^{k_i}$. Indeed the vertices of the simplex with all atoms
capped by $2^{-k_i}$ have all positive atoms equal to the cap,
and both measures being compared are linear in each law separately.
Set
\[
 \begin{gathered}
 B=\Lambda+u+r,\quad L=128 HB,\quad
 d=C_d L,\quad D_0=2^d,\\
 \eps=2^{-L},\qquad\delta=2^{-20L},\qquad \eta=2^{-10Hd}.
 \end{gathered}
\]
All absolute constants in the reads are chosen before $C_d$,
and $C$ is chosen last.
Use the $d$-bit seed $G$ of~Theorem~\ref{thm:seed}
with entropy $\lfloor k_*/4\rfloor$, accuracy $\eta$,
up to $H$ changes and products of up to $H$ signs as in
\eqref{eq:levelrank}. This permits an intersection of $H$
observation levels after arbitrary separate substitutions
since $u+4\le P$. Write each level indicator as the
average of one and its sign and distribute. For pairs apply $G$
on the sum of disjoint embeddings in $2n$ coordinates,
writing $S=G(X,Y)$ for brevity. For sums take $S=G(X+Y)$.
Indeed $P=O(H^2 B)$ in that theorem and
$\mathcal B(H+1,\rho)=O(H^4 a_H\mathcal R_n(k_*,\rho))$.

\subsection{Producing the long key}
Write $R_L=1+\lceil\log(2+n/L)\rceil$ and choose
$t=\lceil C_t L R_L\rceil$ so the second read of
Lemma~\ref{lem:shortreads} at precision $20L$ always fits in $t$
bits. Put $g=t$. The first read gives a linear map $H_\sigma$
of $g$ bits at entropy $\lfloor k_*/4\rfloor$, error $\delta$
and seed length $O(L)$. Indeed
\[
                       k_*/L\gg R_L
\]
with a sufficiently large implied constant. In the logarithmic
alternative of~\eqref{eq:cost}, $R_L=O(\Lambda)$. In the rate
alternative $n/k_*\le k_*/L$, so
$R_L=O(1+\log(k_*/L))$ and $k_*/L$ is sufficiently large.
We use here the idea of generating a longer key for the main
read, as in Cheng and Wu~\cite[Theorem~5.3]{cw}. Linearity in
the data lets us do it in a single step on the sum.

\subsection{The two maps}
On each side use the second read $Q^i$ at entropy
$K_i=k_i-g-40L$, with $t$ seed bits and $N_i=k_i-g-200L$
output bits. We also need a final linear read to restore the
observation once the opposite key has been used.
Put $e_2=E(64L)$. A fresh seed $\tau$ of $e_2$ bits suffices
for an $N$-bit source of min-entropy at least $N-u-20L$
to give $N-e_2$ bits with error $\delta$, whenever $e_2<N\le n$.
Use the polynomial shear of Li~\cite[Lemma~4.14]{li26}. Here is the elementary verification.
Split the data as $(v,w)$ of lengths $N-e_2,e_2$. Write
$M_\tau a$ for the evaluation of the polynomial with binary coefficient
string $a$ at the field element $\tau$. Use
\[
                       R_\tau(v,w)=v+M_\tau^{\mathsf T}w
\]
where the transpose is taken in the chosen binary coordinates.
A nonzero output character $a$ pulls back to $(a,M_\tau a)$.
For any such $a$ and any $c$, the probability $M_\tau a=c$
is at most $n2^{-e_2}$ if the polynomial contains no constant
term. For that reason use exponents starting at one.
By Parseval the sum of squared input biases is at most $2^{u+20L}$.
Consequently the distance with $\tau$ retained is at most
$\tfrac12\sqrt{n2^{u+20L-e_2}}\le\delta$.
Any shorter output is available by truncation.
Take $s=(\sigma,\tau)$, padding $\sigma$ with unused bits to give
a total of $d$ bits. For the pair split $d+u+r$ as evenly as
possible into losses $l_1,l_2$. For the sum put $l_1=d+u+r$.
On each hashed side truncate the shear $R^i_\tau$ on $N_i$ bits to
$p_i=k_i-l_i-g$ bits. This fits since $l_i\ge200L+e_2$.

The actual map uses $s=S$. Put $a=H_\sigma(X)$ and
$c=H_\sigma(Y)$. Since $a+c=H_\sigma(X+Y)$,
the following outputs use just the pair or just the sum,
respectively,
\[
 \begin{split}
 &\big(s,\ a,\ R^1_\tau Q^1_{c}(X),\ c,\ R^2_\tau Q^2_{a}(Y)\big),\\
 &\big(s,\ a+c,\ R^1_\tau Q^1_{a+c}(X+Y)\big).
 \end{split}
\]
The total lengths are exactly $h-u-r$. When $Y$ is
disclosed the second line can be translated to
$(s,a,R^1_\tau Q^1_{a+c}(X))$. Subtract the known label
$c$ and then the tail on $Y$ at the original key $a+c$.
This permutation preserves the comparison law.

\subsection{What a fresh seed would give}
For this paragraph $s$ is uniform and independent. We prove the
comparison of the two outputs to uniform with the observation retained. For the
pair the labels $a,c$ are jointly within $4\delta$ of uniform
given $s,A$. In fact given
$Y,A$ the conditional law of $X$ has min-entropy at least
$k_1-u-20L$ off mass $\delta$. Apply the short read and replace
$a$ by uniform, keeping $Y,A,s$. Then replace $c$ likewise.
For the sum apply the same estimate on $X+Y$ given $Y,A$.
Here and below the entropy claims after a disclosure of $m$ bits
use that values of conditional mass below $2^{-m-20L}$
cost at most $\delta$ in total.

Now temporarily omit $A$. We claim that the first long word
$Z=Q^1_{c}(X)$ for pairs, or $Z=Q^1_{a+c}(X)$ for sums,
is within $6\delta$ of uniform given $D'=(\sigma,a,Y)$.
Fix $(\sigma,a)$. The residual $X$ law is independent of $Y$,
so $Y$ affects the conditional distance only through the key.
For sums, adding the fixed $a$ to $c$ preserves its distance
from uniform. Thus replacing the key by uniform in this average
costs at most $\delta$ overall by the short read on $Y$. The symmetric argument
applies to the second side for pairs.

In both cases the conditional entropy of $X$ is at least $K_1$
except on mass $\delta$. To check this at fixed $\sigma,Y$,
count the $2^g$ possible $a$ values. The $Q^1$ read
costs $\delta$, proving the claim. To restore $A$, couple $Z$
conditionally on $D'$ to $\widetilde Z$ uniform given $D'$,
with mismatch probability at most $6\delta$.
Sample $\widetilde Z$ from the coupling kernel given $(D',Z)$,
without using $A$ or $\tau$.
After disclosing $A$ the conditional min-entropy of
$\widetilde Z$ given $D',A$ is at least $N_1-u-20L$ off mass
$\delta$. Thus $R^1_\tau Z$ is within $8\delta$ of uniform given
$D',A,\tau$. In the pair, the entire opposite output is a function
of $D',\tau$. Replace the first tail by independent uniform, then
apply the symmetric argument to replace the second. Finally use
the label comparison above. The total error in either numerical
comparison is at most $20\delta$. This step works for an arbitrary
$u$-bit observation. Using $Q$ alone after conditioning on $A$
would not be justified, since its seed comes from the other input.
\subsection{The experiment on cells}
Sample $s$ and all the other output fields independently and
uniformly, using the translated form for sums.
For sums also choose a uniform $y$ in the second support.
Write $T=y$ in this case and let $T$ be a constant
for pairs. Choose a uniform observation index $i$ in
$[J]$, independently of everything else. Its target is
\[
          \mu=J\lambda\Pr(A=i\mid T).
\]
Here and below conditional probabilities refer to the
original sources. Let $N$ count input pairs in the
supports having the specified hashes at $s$, the chosen
$T$ and the specified observation. Let $Z$ count those
also satisfying $S=s$. The distance is exactly
\begin{equation}\label{eq:cell}
                       \E(\mu-Z)_+/\lambda .
\end{equation}
Indeed the sample space before applying the map has $2^h$
points for each fixed $T$. The $J2^{h-u-r}$ cells divide this
count in the ratio $\lambda$ points per cell on average, and
the target assigns $\mu$ points to this cell. Total variation
sums the deficits, counting each cell once. This is why we sample
$i$ uniformly. The true frequency of the class is already in $\mu$.
By the preceding comparison, dividing the fresh count by
$D_0$ and summing absolute errors gives
\begin{equation}\label{eq:flat}
                 \E|N/D_0-\mu|\le40\lambda\delta.
\end{equation}
Here the factor $2\lambda$ converts variation distance into
average absolute error in counts.
At fixed $s,a,c$ the tests on both sides are separate.
In both problems the first label test is
$H_\sigma(x)=a$. The first fiber intersects this test with
$R^1_\tau Q^1_\omega(x)=v$ at the specified tail value $v$,
using $\omega=c$ or $a+c$ as appropriate.
For pairs use the symmetric second fiber.
For sums keep $Y=y$ fixed and recover $c$ as above.
Thus a numerical cell specifies a pair of fibers on the two
supports and lies in a single label rectangle.
Write $N_i$ and $\mu_i$ for the count and the target at
observation value $i$. Before testing the observation the cell
has size $N_*=\sum_i N_i$, the product of the two fiber sizes.
Retain the event $\mathcal G=\{N_*\le U\}$, where $U=2D_0M$.
Since $\sum_i\mu_i=M$, summing over the $J$ values in
\eqref{eq:flat} gives
\[
   \E|N_*/D_0-M|\le40M\delta,\qquad
   \Pr(\mathcal G^c)\le40\delta.
\]
On $\mathcal G$ we have $N/D_0\le 2M$. Discarded cells
contribute at most $40\delta\le\eps$ to~\eqref{eq:cell},
since $\mathcal G$ ignores $i$ and the average target over
$i$ is $\lambda$.

\begin{lemma}\label{lem:compare}
For integral $0\le j\le H$ and every real $|w(T,i)|\le1$,
\begin{equation}\label{eq:moments}
 \left|\E\left[\ind_{\mathcal G} w(T,i)
                  \left((Z)_j-\mu^j\right)\right]\right|
                  \le \eps,
\end{equation}
with $(Z)_j$ the falling factorial and $(Z)_0=\mu^0=1$ even at zero.
\end{lemma}

\begin{proof}
Suppose $j\ge1$. We replace the $j$ seed equations one at a time. To
replace one equation we start with its input pair drawn from
the \emph{full} product of the two supports. The other $j-1$
pairs will be separate changes of this one. The point is to
make this parametrization work even for very unbalanced
observation classes.
Fix $s,i$. Condition the distinguished input pair on its labels
$a,c$ at this numerical seed. Even for sums this specifies
a rectangle, since each successive key is now fixed.
Under the original product law the total mass of rectangles
on which one conditional entropy is below $\lfloor k_*/4\rfloor$
is at most $2^{1+2g+k_*/4-k_*}\le\eta$. This follows just by
counting the $2^{2g}$ rectangles. We do not condition on $S=s$.

Within each remaining rectangle the two fiber maps are separate.
To keep the size test separate as well, split according to
the size $e$ of the first fiber. A nonempty retained cell
has $1\le e\le U$. Test for size $e$ on the first side and
size at most $\lfloor U/e\rfloor$ on the second. For sums the
second fiber is a singleton.

Number the points of each fiber in any order. An ordered tuple
of $j$ distinct pairs in such a cell has a unique description by
its distinguished pair and the ordered list of the other $j-1$
addresses in $[e]\times[\lfloor U/e\rfloor]$. Indeed the
distinguished pair specifies both fibers. Conversely, for fixed
$e$ and distinct addresses, each coordinate of a new pair is a
function of the distinguished input on its own side alone.
An unused address gives a dummy value and a rejection flag.
Include the size tests and validity flags in the separate weights.
Require the observation to equal $i$ at
all $j$ pairs by the product expansion above. The changed pairs are distinct
from one another by their addresses. Excluding the
distinguished pair from this list is exactly the event
$\mathcal J=1$ of Theorem~\ref{thm:seed}, since the sum
embedding for pairs is injective and in the sum problem
the second coordinate is fixed. The disclosed input carries
$w(T,i)$, and the competing outputs provide all seed tests
still in force. Thus replacing the distinguished seed by
a fresh uniform word costs at most $2\eta$ in this weighted
average. The order and the distinguished position can be
changed at every step since each description counts every
tuple once. Each of at most $U$ choices of $e$ gives at most
$U^{j-1}$ address lists.

Allowing $\eta$ for the exceptional rectangles and averaging
with the original label probabilities gives cost at most $3\eta$
per size and address list for one replacement. In particular we pay
nothing exponential in $g$. The ratio of the number of
distinguished pairs to the number of cells at fixed $s,i$ is
$D_0M$, also for sums with $y$ included in the cell.
The total cost of replacing $(Z)_j$ by $(N)_j/D_0^j$,
then by $(N/D_0)^j$ and finally by $\mu^j$ is at most
\[
    3j\eta D_0M U^j
     + j^2(2M)^{j-1}/D_0
     + 40j(2M)^{j-1}\lambda\delta \le\eps .
\]
The second term counts repetitions and the third uses
\eqref{eq:flat}. The inequality follows from $M\le2^B$,
$U\le 2^{2d}$, $j\le H\le n$ and $L=128 HB$. For $j=0$ the difference
vanishes.
\end{proof}

\subsection{The last bit from four moments}\label{sec:four}
For the upper bound in Theorem~\ref{thm:length} take
$H=4$ and $r=2b-2$. Cauchy--Schwarz with the Poisson variance
would reach the required error exactly, leaving no room to
pay for the comparisons. A quartic majorant exploits the positive
third central moment. The fractional gain can tend to zero.
We have $\E\mu=\lambda$. In~\eqref{eq:moments} take the weights
$(\mu/M)^i$ for $0\le i\le4-j$. For $y=Z-\mu$ this gives
\[
 \left|\E\ind_{\mathcal G}\big(y^j-P_j(\mu)\big)\right|
 \le\tau:=256M^4\eps,\qquad
 (P_1,P_2,P_3,P_4)=(0,\mu,\mu,3\mu^2+\mu).
\]
To see this, expand each power in falling factorials of $Z$
and replace $(Z)_l$ by $\mu^l$. The sums of the absolute
coefficients before restoring powers of $M$ are at most
$\sum_{i=0}^4\binom4i B_i=52$, where
$B_i=1,1,2,5,15$ count partitions of $i$ elements.

Put $\sigma=\sqrt\lambda$ and $\alpha=1/(64M)$. The polynomial
\[
 Q(y)=\sigma^2-(2\sigma-2\alpha\sigma^2)y+
       (1+2\alpha^2\sigma^2)y^2-2\alpha y^3+2\alpha^2 y^4
\]
satisfies $4\sigma(-y)_+\le Q(y)$. In fact, for $s=\pm\sigma$,
\[
 Q(y)+2(\sigma-s)y=
     \big(y-s-\alpha y(y+s)\big)^2+\alpha^2 y^2(y-s)^2 .
\]
Replacing powers by their Poisson moments gives
\[
 \sigma^2+\big(1-2\alpha+
       2\alpha^2(\sigma^2+3\mu+1)\big)\mu
       \le \sigma^2+(1-\alpha)\mu .
\]
Each nonconstant coefficient has magnitude at most $2\sigma$.
Using $(\mu-Z)_+\le M$ on discarded cells and extending
the nonnegative Poisson bound to all cells, we find
\[
 4\sigma\E(\mu-Z)_+
 \le 2\lambda-\alpha\lambda+
       8\sigma\tau+4\sigma M\eps
 \le 2\lambda .
\]
The last step follows from $2^{20}M^2\tau\le1$.
Thus~\eqref{eq:cell} is at most $1/(2\sigma)=2^{-b}$.
At equal thresholds the same sum map works for either disclosure.

\subsection{A permutation with a short discarded suffix}\label{sec:poles}

We give a second map for the same length. Its advantage
appears when the undisclosed input is almost uniform.
It does not use Theorem~\ref{thm:seed}. Write $A=A_H$, $M=M_H$
and take $h_0$ from Theorem~\ref{thm:error}. Suppose
\begin{equation}\label{eq:permcost}
                         k_*\ge C(\rho+1)^2 M .
\end{equation}
Number the $R$ preimages of each output by a suffix.
We want their membership tests in an observation class to
behave like independent trials up to order $H$. We shall
place most of the bits on a common random line. A quadratic
form on this line has just three coefficients. Thus one
field element, the constant term, will suffice to randomize
the prefixes at all the addresses.

\subsection*{Shifts with shared randomness}
By a shift of width $m$ from two seeds $x,y$ of
admissible degree $s$ we mean the constant coefficients of
$yx^j$, $0\le j<m$, in the power basis, with $x^0=1$.
For independent uniform seeds every nontrivial character
has bias at most $m2^{-s}$ by the root bound.

For powers of two $h=2,4,\ldots,h_0$ put
\[
          s_h=E(128A/h+40+\lceil\log(2M)\rceil).
\]
For the moment take $m\le 2^{32}M$. At each
scale give every suffix $i$ its own pair of seeds. We require
that at a given scale any $h$ or fewer such pairs be within
$2^{-200A}$ of independent uniform, with independence
between scales. Write $L_i$ for the sum of the shifts at
these scales. For a common independent uniform $m$-bit $u$
and $l\le\min(H,R)$ distinct indices we claim, for arbitrary
$[-1,1]$-valued functions $f_i$, that
\begin{equation}\label{eq:shift}
 \left|\E\prod_i f_i(u+L_i)-\prod_i\E f_i(u)\right|
              \le 2^{-50A}.
\end{equation}
Let $\delta'_h$ be the worst error for at most $h$ indices using
only scales through $h$. Then $\delta'_1=0$. First average at
scale $h$, replacing its seed pairs by independent uniform
ones at cost $2^{1-200A}$. This convolves each function
with the shift law. Write the result as its mean plus $r_i$.
By Parseval,
\[
 \E r_i=0,\qquad \|r_i\|_2\le\delta_h=2^{-128A/h},
                       \qquad |r_i|\le2 .
\]
Indeed $m2^{-s_h}\le\delta_h$. Expand. In a term with at
most $h/2$ remainders and at least one, apply the preceding
estimate to $r_i/2$. With more remainders keep $h/2$,
bound the rest by two and use the estimate on $|r_i|/2$,
whose means are at most $\delta_h$. Hence
\[
    \delta'_h\le 2^{1-200A}+4^h(\delta'_{h/2}+\delta_h^{h/2}).
\]
Since $\sum_h h<4H$ and $\delta_h^{h/2}=2^{-64A}$,
this proves~\eqref{eq:shift}.

\subsection*{Restricting to a line}
Use
\[
 \begin{gathered}
  v_0=E(256(A+\Lambda)),\qquad
  d=\log R+2v_0+\sum_h 2hs_h,\\
  e_h=E(128A+hs_h),\qquad L=E\bigg(d+2\sum_h e_h\bigg).
 \end{gathered}
\]
Both widths $d,L$ are at most $2^{32}M$.
Indeed $h_0\le2H$, so $h_0\log M\le4M$ by splitting
$\log M=\nobreak\log h_0+\log(M/h_0)$. Thus
$\sum_h hs_h<2^{12}M$. Also $s_h\ge\log R$ since
$\log R\le\log H+A/H$. We may suppose $100L<k_*$.
Work over $F=\F_{2^L}$.
Write the $D$-bit input as $(v,w)$ with $d$ bits in $v$,
all from the first input for pairs. View the tail as a vector
over $F$, padding its last field element if needed. Write
$\pi$ for deletion of the padding. In pairs order the blocks
to contain $\lfloor(n-d)/L\rfloor$ whole field elements from
each side before using any leftover bits.

An address $a$ of $d-\log R$ bits gives a direction $J'$ and
a family of scalars $\alpha_i\in F$. Use the $2v_0$ bits
as seeds for a shift filling the padded vector, giving $J'$
with bias at most $2^{-200A}$. At each scale use $2hs_h$ bits
as coefficients of two polynomials of degree below $h$ in
degree $s_h$. Evaluate at the $i$th field point in binary
order for the two seeds of suffix $i$. All $R$ points fit
and interpolation gives the required independence.
Take the shifts of width $L$ from these seeds as $\alpha_i$.
Set
\[
                         W_i(a)=\pi(\alpha_i J').
\]
For independent uniform $a,c$, with $c$ a tail, we have
\begin{equation}\label{eq:line}
  \left|\E\prod_i f_i(c+W_i(a))-\prod_i\E f_i(c)\right|
                            \le 2^{-49A}
\end{equation}
for the same numbers of tests as above. Indeed write
$c=c'+\pi(uJ')$ with $c',u$ fresh uniform. At fixed $J',c'$
apply~\eqref{eq:shift} to $x\mapsto f_i(c'+\pi(xJ'))$.
Each resulting line average differs from the global mean in
$L^2(c',J')$ by at most $(2^{-L}+2^{-200A})^{1/2}$.
By Parseval it suffices to bound the chance that a nonzero
character is trivial on the line. Its pullback is the trace
of a nonzero $F$-linear form, so this requires the form to
vanish at $J'$. Expanding the equality in characters gives
the bound. Replacing the averages one at a time proves
\eqref{eq:line}.

\subsection*{Randomizing many prefixes with one field element}
Define $P:F\to\bits^d$ as follows. Read a field element as
a $d$-bit word and one pair $(z_h,x_h)$ in degree $e_h$ per
scale, ignoring spare bits. Add to the word the shifts of
width $d$ using at scale $h$ the first $2s_h$ bits of
$x_h/z_h$ as its two seeds, taking division by zero to
give zero.

For $l\le\min(H,R)$ offsets $\beta_i\in F$ with distinct $z_h$
coordinates at each scale, the words $P(T+\beta_i)$ at
uniform $T$ pass the product comparison~\eqref{eq:shift}
with the same error. Indeed the common $d$ bits give the
uniform translate and the fixed individual translations enter
the tests. At scale $h$ consider a nontrivial character
on at most $h$ of the seed pairs. By trace duality its
coefficient on $x_h$ inside the trace is
\[
                       \sum_i \xi_i/(z_h+b_i)
\]
where $b_i$ are the distinct offsets in $z_h$ and some
$\xi_i\ne0$. This is nonzero by its poles. Except at at
most $2h$ poles or zeros the average over $x_h$ vanishes.
Since $E(t)\ge2t$, Fourier inversion costs at most
$2^{2hs_h}\le 2^{e_h-256A}$
characters, giving the required distance $2^{-200A}$.

\subsection*{Permuting the blocks}
For pairs use the matched whole blocks from the two sides.
For sums use as many disjoint pairs of whole tail blocks as
possible. In either case let $Q$ be the sum in $F$ of the
products of matched blocks, ignoring leftovers. Write $B_Q$
for its polar form. Take
\[
    (a,i)=v+P(Q(w)),\qquad c=w+W_i(a),\qquad
                (v,w)\mapsto((a,c),i)\mapsto(a,c).
\]
The suffix represents $i-1$ in $\log R$ bits. From $(a,c),i$
we recover $w$ and then $v$. Each output has exactly $R$
preimages. The computation evaluates only the shift at the selected
suffix, even if $R$ is exponential.

For a fixed disclosed value
$T$ let $E_j$ be the subset of inputs in class $j$
within the two supports. For sums these inputs are translates
by $T$ of the first support, classified at the corresponding
pairs. Write $p_j$ for the density of $E_j$ in the full
domain. For an independently uniform output $(a,c)$ let
$Z_j$ be its number of preimages in $E_j$.
With $j$ uniform in $[J]$ the variables $Z=Z_j,\mu=Rp_j$
give exactly~\eqref{eq:cell}. We have $\sum_j Rp_j=J\lambda$.
For every $j$, $0\le l\le H$ and $|\omega(T)|\le1$ we claim
\begin{equation}\label{eq:binmoments}
        \left|\E\,\omega(T)\left(\binom{Z_j}l-\binom Rl p_j^l\right)\right|
                     \le 2^{-35A}.
\end{equation}
This is immediate if $l=0$ or $l>R$.

\subsection*{Uniformizing the constant term}
Fix $l$ distinct indices. Their preimages have quadratic values
\[
 Q(c+W_i)=Q(c)+\beta_i,\qquad
     \beta_i=\alpha_i B_Q(c,\pi J')+\alpha_i^2 Q(\pi J') .
\]
Only complete blocks enter this identity. Write $c=U+V$.
For pairs take $U,V$ uniform on their respective coordinate
spaces. For sums let $V$ be the tail of $Y$ after its first
$d$ bits and $U$ independent uniform on the whole tail.
Keep $Y$ itself as the second variable. We sum over
its $d$-bit prefixes, including the prefix indicator as a
weight on $Y$.

Fix $a$. Prescribe $Q(c)$ and the one further value
$B_Q(c,\pi J')$. In the preimages this fixes all $v$.
For pairs the first inputs now depend only on $U$ and the
second only on $V$. For sums, at each prescribed prefix,
adding back $Y$ cancels $V$ in the tail and adds known bits
to $v$. Thus the first inputs depend only on $U$. In both
cases the support tests and $\omega$ give separate
weights. Writing each level indicator as half of one plus
its sign leaves a convex combination of products of at most
$H$ signs satisfying~\eqref{eq:levelrank}.

Expand both prescriptions in characters. To replace $Q(c)$
by one fresh uniform field element we need only terms with
nontrivial character on $Q$. The linear characters split
between the inputs. The quadratic character gives, up to
separate signs, a nondegenerate binary pairing on the active
blocks. For pairs it pairs the two matched strings, each
uniform. For sums its cross term pairs the uniform projection
of $U$ with the projection of $V$ omitting fewer than $2L$
bits. This last projection of $Y$ retains min-entropy at
least $k_2-d-2L$. In either case the sum of the label
min-entropies exceeds the pairing dimension by at least $k_*/2$.

Use~\eqref{eq:surplus} with $K=1000L$ on $U,V$ for pairs
and $U,Y$ for sums. Here $K\ge H(u+4)$ since $u\le\log R\le\log h_0+A/H$
and $L\ge256 A\log h_0$. Thus Section~\ref{sec:obsprod} gives
each product log rank $O(K(\rho+1))$ at error $2^{-K}$. Fix a draw attaining this error in the product
law before imposing either prescription. The separate
weights do not increase rank. By~\eqref{eq:permcost}
the correlation is at most $2^{-K/100}$. Each expansion
has absolute coefficient sum one. Summing over the two
prescribed values and, for sums, over prefixes costs at
most $2^{2L+d-K/100}\le 2^{-7L}$.

\subsection*{Averaging on the line}
The $\beta_i$ have distinct $z_h$ coordinates at every scale
except on mass at most $2^{-60A}$ over $a,c$. Indeed scale
two gives bias at most $2^{-64A}$ for each difference
$\alpha_i+\alpha_j$ by its two independent shifts. Thus
each pair coincides with probability at most $2^{-L}+2^{-64A}$.
A given matched block of $J'$ vanishes with probability at
most $2^{-L}+2^{-200A}$. Otherwise $B_Q(c,\pi J')$ is
uniform for uniform $c$, so each difference of offsets with
distinct scalars is uniform. Sum over all pairs and scales.

Now fix the disclosure and $a,c$. Away from these exceptions,
averaging over the fresh field element lets us replace the
preimage prefixes by independent uniform words at cost
$2^{-50A}$. Indeed the class tests at fixed tails are a
product of functions of the respective prefixes. With
$f(w)=2^{-d}\sum_v\ind_{E_j}(v,w)$ this leaves
$\E_{a,c}\prod_i f(c+W_i(a))$, within $2^{-49A}$ of
$p_j^l$ by~\eqref{eq:line}. The binomial moment counts each unordered choice of $l$
indices just once. For $R\le H$ there are at most $2^R$ choices.
Otherwise $x\log(\mathrm e R/x)$ increases on $(0,R]$, so
\[
       \log\binom Rl\le l\log(\mathrm e R/l)
          \le H\log(\mathrm e R/H)\le 3A .
\]
Summing the errors proves~\eqref{eq:binmoments}.
The same argument applies with the summands interchanged
at equal thresholds.

\section{The missing mass}\label{sec:deficit}

The two cell counts have different reference laws. We optimize
their deficits together and use the same polynomials to transfer
the estimates. Write $p_0(z)=\Pr(P_z=\lfloor z\rfloor)$.
For $0\le z\le R$ put $j=\lfloor z\rfloor$ and $p=z/R$.
Telescoping the signed shortfall through count $j$ gives
\begin{equation}\label{eq:poisson}
 \begin{aligned}
 D(z)&=z p_0(z),\\
 B_R(z)&=(R-j)p\Pr(\mathrm{Bin}(R,p)=j)
          =\frac{D(z)D(R-z)}{D(R)} .
 \end{aligned}
\end{equation}
Indeed conditioning two independent Poisson counts of means
$z,R-z$ on total $R$ gives this binomial law for the first.
For the second, $(R-j)\Pr(P_{R-z}=R-j)=D(R-z)$, also at an
integer mean. The first identity goes back to the study of mean
absolute deviations~\cite{ram,crow}. For both telescoping
formulas see Elezovi\'c~\cite[Theorem~3.1 and Section~8]{elezovic}.

\begin{proposition}\label{prop:levels}
Let $\lambda\ge1$ be integral and let $R\ge J\lambda$ be an
integer or infinity. For $J\ge2$ every maximizer in
$\Phi_{R,J}(\lambda)$ uses two means $x\in(\lambda-1,\lambda)$
and $y\in(\lambda,\lambda+1)$. If a fraction $\gamma$ of the
means are lower, then $x,y$ are determined by
\[
         \gamma x+(1-\gamma)y=\lambda,\qquad B_R'(x)=B_R'(y).
\]
For $J\ge1$ and $R\ge128\lambda$ the maximum is unchanged
if $B_R(z)$ is replaced by $\sqrt z/2$ above any cutoff at
least $16\lambda$. In all cases
\[
 \left(1-\frac{\lambda+1}{R}\right)\Psi_J(\lambda)
      \le\Phi_{R,J}(\lambda)\le\Psi_J(\lambda)
      \le\frac1{\sqrt{2\mathrm e\lambda}} .
\]
\end{proposition}

\begin{proof}
The continuous functions $p_0$ and $D$ are respectively
strictly decreasing and strictly increasing. Indeed at
$z=j+t$ with $0<t<1$ their derivatives are
$-tp_0(z)/z$ and $(1-t)p_0(z)$. In particular $D$ is strictly
concave on each unit interval and its derivative jumps up at
each positive integer. The product in~\eqref{eq:poisson} has
both properties in the interior of its domain. On each piece
the two factors are concave with derivatives of opposite signs.

Write $\Delta D(z)=D(z+1)-D(z)$. This positive function strictly
decreases, since $D'(z+\nobreak 1)<\nobreak D'(z)$ off the integers. For finite
$R$ put $w=R-z-1$. Then
\[
   D(R)\Delta B_R(z)=\Delta D(z)D(w)-D(z)\Delta D(w)
\]
also strictly decreases with $z$. Transferring one unit from
the largest to the smallest coordinate would therefore help if
they differed by more than one. Hence at an optimum with
$J\ge2$ all coordinates lie in $(\lambda-1,\lambda+1)$, by
the average constraint. None can equal $\lambda$, since the
derivative under a transfer to any other coordinate would
jump up there. The derivatives must now agree, so strict
concavity gives just one value on either side. The average
fixes $y$ as a decreasing function of $x$, which also gives
uniqueness.

Since $D$ increases and $p_0$ decreases, the product formula
gives $(1-z/R)D(z)\le B_R(z)\le D(z)$. Apply the lower bound
at the Poisson maximizer, where $z\le\lambda+1$.
For the upper bound, on $[j,j+1]$ the maximum of $D(z)/\sqrt z$
is at $v=j+1/2$, taking the ratio to be zero at zero. The
natural logarithm of the ratio of successive maxima is
\[
                  \int_v^{v+1}\ln t\,dt-\ln(v+1/2)<0
\]
by strict concavity. Consequently $D(z)\le\sqrt{z/(2\mathrm e)}$
by the first maximum, and Cauchy--Schwarz gives the claim.
For the cutoff assume $R\ge128\lambda$. We use
\begin{equation}\label{eq:step}
 \frac{D(l+1)}{\sqrt{l+1}}>\frac{D(l)}{\sqrt l}
             \ge\frac1{\mathrm e}\qquad(l\ge1\text{ integral}).
\end{equation}
Indeed $(l+1/2)\ln(1+1/l)>1$ by strict convexity of $1/t$
on $[l,l+1]$. Applying~\eqref{eq:poisson} again gives
\[
  \frac{B_R(\lambda+1)}{B_R(\lambda)}\ge
  \left(1-\frac1{R-\lambda}\right)\sqrt{1+1/\lambda}
                     > 1+\frac2{5\lambda}.
\]
Since $B_R(\lambda)\ge(127/128)\sqrt\lambda/\mathrm e$,
the unit increment there exceeds $1/(7\sqrt\lambda)$.
Maximize the larger of $B_R(z)$ and $(z-\lambda-1)/(7\sqrt\lambda)$
at each coordinate. The latter dominates $\sqrt z/2$ above the
cutoff. If it wins anywhere, transfer a unit from there to a
coordinate below $\lambda$. Decreasing unit increments show
that the gain exceeds the loss. Thus the optimum is unchanged
and the original maximizing means stay below the cutoff.
\end{proof}

For the Poisson problem with one observed bit and $\lambda=1$
the contact equation becomes
\[
                   (1-x)\mathrm e^{-x}=x(2-x)\mathrm e^{x-2}.
\]
It brackets $x$ between $0.6106169$ and $0.6106170$. For instance,
bound each exponential by its Taylor sums of orders $17$ and $16$
at zero. Substituting these bounds in $(D(x)+D(2-x))/2$ gives
the interval in Section~\ref{sec:results}. The smaller class
has probability $x/2$.

\subsection{Transferring the deficit}

To prove the upper bound of Theorem~\ref{thm:error}, use
Section~\ref{sec:poles} whenever~\eqref{eq:permcost} holds.
Otherwise use~\eqref{eq:cost}. In the latter case $q>H$,
after adjusting the absolute constants, since
$\mathcal R_n(k_*,\rho)\ge(\rho+1)^2$.
Thus replacing $\Phi_{R,J}$ by $\Psi_J$ in this case costs
at most $2^{-H}/\sqrt\lambda$ by Proposition~\ref{prop:levels}.

Let $R'$ be respectively $R$ or $\infty$, and let $Z'$ at
mean $\mu$ have the corresponding binomial or Poisson law.
In the first case take $\mathcal G$ to be the whole space.
Put $B_0=1+\lceil\log\max(1,R/H)\rceil$ in that case and
$B_0=B$ in the second.
In either case it suffices to majorize the deficit, for
$0\le\mu\le J\lambda$, by a degree-$H$ polynomial with
\[
 (\mu-i)_+\le Q_\mu(i)\quad (0\le i\le R'),\qquad
 \max_{0\le i\le\min(H,R')}|Q_\mu(i)|\le 2^{16B_0H} .
\]
Both ranges run over integers. Terms of order $j>R'$ vanish
on both supports. For $j\le\nobreak\min(H,R')$ the coefficient of
$\binom xj$ is $\nabla^j Q_\mu(0)$, with $\nabla f(x)=f(x+1)-f(x)$,
and has modulus at most $2^{j+16B_0H}$. It is a function of
just the disclosure and observation index. In the Poisson case divide this coefficient by $j!$ to use
falling factorials. Use each coefficient divided by its bound
as weight in~\eqref{eq:binmoments} or~\eqref{eq:moments}.
The conditional expectations of $\binom{Z'}j$ in the finite
case and $(Z')_j$ in the Poisson case are
$\binom Rj(\mu/R)^j$ and $\mu^j$, respectively. Thus summing over $0\le j\le H$ and
dropping $\ind_{\mathcal G}$ from a nonnegative expectation gives
\begin{equation}\label{eq:majorant}
 \E\ind_{\mathcal G}(\mu-Z)_+\le \E Q_\mu(Z')+2^{-H},
\end{equation}
since $(H+1)2^{H+16B_0H-35HB_0}\le 2^{-H}$.
Here we average also over the cell parameters.

\subsection*{Interpolating the deficit}
If $R'\le H$, interpolate the deficit exactly at all integers
from zero to $R'$. This meets the size bound, so the sole
error comes from~\eqref{eq:majorant}. This covers $R\le H$,
since in the Poisson branch $R\ge2^q>H$.

For $\mu\le H/8$ let $P$ interpolate $g(x)=(\mu-x)_+$
at $0,\ldots,H-1$ with degree below $H$. At integers $n\ge H$
the absolute value of the $i$th Lagrange basis function is
\[
              \binom nH \frac H{n-i}\binom{H-1}i
                         \le \binom nH\binom Hi .
\]
Thus $Q_\mu(x)=P(x)+\mu U\binom xH$ is an admissible majorant,
where $U=\sum_{0\le i\le H/8}\binom Hi\le 8^H7^{-7H/8}$
by the binomial theorem. Below $H$ the polynomial agrees
with $g$ at the nodes, and $Q_\mu(H)\le\nobreak 2\mu U\le\nobreak H2^H$.
Its conditional excess satisfies
\[
  \E Q_\mu(Z')-B_{R'}(\mu)
        \le 2\mu U\mu^H/H!\le 2\mu\,2^{-H},
\]
since $\E[(Z')_H\mid\mu]\le\mu^H$, $H^H/H!\le\exp H$
and $\mathrm e/7^{7/8}<1/2$.

\subsection*{Approximating at high precision}
Suppose $R'>H\ge128\lambda$. Above $H/8$ take
\[
     Q_\mu(x)=\frac{(x-\mu-\sqrt\mu)^2}{4\sqrt\mu}.
\]
Subtracting $\mu-x$ changes the minus sign before $\sqrt\mu$
to a plus. This majorant has mean at most $\sqrt\mu/2$.
At $0\le i\le H$ its value is bounded by $(H+2\mu)^2$,
and $\mu\le H2^{B_0}$ for either law.
At each $T$ the $J$ means average to $\lambda$. Apply the cutoff
in Proposition~\ref{prop:levels}, then~\eqref{eq:majorant}
and~\eqref{eq:cell}. The interpolation costs at most
$2^{1-H}$ after normalization. Transferring the moments,
restoring discarded cells and replacing the Poisson optimum
by the binomial one each cost at most $2^{-H}/\sqrt\lambda$,
since $\eps=2^{-128HB}$ for the discarded cells. This proves
the second upper bound.

\subsection*{Treating all means}
For general $H$ we will obtain conditional excess
$O(\sqrt\mu/H)$. By symmetry we can work with
$\mu\le R'/2$. Indeed if $R'$ is finite and $\mu>R'/2$ take
\[
        Q_\mu(x)=Q_{R'-\mu}(R'-x)+\mu-x.
\]
The majorization follows by reflection, and the linear term
has mean zero. At $\mu\le H/8$ the small-mean estimate suffices
since $\mu 2^{-H}=O(\sqrt\mu/H)$. For finite $R'$
the size bound holds throughout $[0,R']$ at integers.
Indeed for $j\le H$ both $\binom ij$ and $(R')^j/j!$ are
at most $2^{3HB_0}$ there, by $\exp(R')$ if $R'\le H$ and
$(\mathrm e R'/H)^H$ otherwise.

For larger means the error must be concentrated near the
corner of the deficit function. Here is a polynomial majorant
on the whole real line. Put $l=H/4$ and
$J_l(v)=T_l(1-2v)$, with $T_l$ the Chebyshev polynomial.
Define
\[
 P(x)=\frac1\pi\int_{\mathbb R}
      \frac{x^2+s^2 J_l(x^2)^2/J_l(-s^2)^2}{x^2+s^2}\,ds .
\]
For $s\ne0$ the integrand is a polynomial of degree at most
$H-2$ in $x$, since its numerator vanishes at $x^2=-s^2$.
The first term integrates to $|x|$ after normalization.
The second is nonnegative and at most
\[
    \frac{J_l(x^2)^2}{(1+l^2x^2)(1+l^2s^2)},
\]
because $J_l(-s^2)\ge1+l^2s^2$ by the Chebyshev recurrence
and $s^2(1+l^2x^2)\le(x^2+s^2)(1+l^2s^2)$.
This proves integrability and hence polynomiality by
interpolating at $H+1$ fixed points before integrating.
On $|x|\le1$ we have $|J_l(x^2)|\le1$. Outside, the same
recurrence gives $|J_l(x^2)|\le(9x^2)^l$. Thus
\[
      0\le P(x)-|x|\le
               \frac1{l(1+l^2x^2)}+(3|x|)^H .
\]

Take $L_0=192\sqrt{H\mu}$ and
$Q_\mu(j)=L_0(P(x)-x)/2$ at $x=(j-\mu)/L_0$.
This gives the stated size bound. Indeed
$L_0\ge H$ and $|x|\le R'/H\le 2^{B_0}$ in the finite case.
For the Poisson law we have $\mu\le J\lambda\le 2^{B_0}$
and only need $j\le H$, giving the same bound on $|x|$.

To bound the last term put $t=\sqrt{H/\mu}/4<1$.
For either law,
\[
 \E\exp(\pm t(Z'-\mu))\le
   \exp\{\mu(\exp(\pm t)-1\mp t)\}\le\exp(H/16).
\]
Here $\mathrm e^y-1-y\le y^2$ on $[-1,1]$. Since
$3/L_0=t/(16H)$, the expected $H$th power is at most
$2\exp(H/16)H!/(16H)^H\le2^{-H}$.

For the first term every atom has mass at most $1/\sqrt\mu$.
Indeed the signed partial sum of $(\mu-j)\Pr(Z'=j)$
through any count $i$ is bounded by $D(\mu)\le\sqrt\mu/2$.
For Poisson this sum equals $\mu\Pr(Z'=i)$. For the binomial
law the partial sums through $i$ and $i-1$ equal
$(R'-i)p\Pr(Z'=i)$ and $i(1-p)\Pr(Z'=i)$,
respectively, where $p=\mu/R'\le1/2$. The larger multiplier
is at least $\mu(1-p)$.

Finally put $\theta=l/L_0\le1$. For $F(x)=x/(1+|x|)$,
\[
 F(x+\theta)-F(x)\ge\frac{\theta}{(1+|x|)(1+|x+\theta|)}
                 \ge\frac{\theta}{4(1+x^2)} .
\]
Sum at $x=\theta(j-\mu)$ and telescope. The expected excess
of the majorant is therefore
$O(L_0/(l\theta\sqrt\mu)+L_0 2^{-H})=O(\sqrt\mu/H)$.
Average at each $T$ and use $\E\sqrt\mu\le\sqrt\lambda$.
After division by $\lambda$ this costs $O(1/(H\sqrt\lambda))$.
The other errors are $O(2^{-H}/\sqrt\lambda)$ as before.
This proves the first upper bound of Theorem~\ref{thm:error}.

The factor $1/H$ cannot be improved uniformly using only these
moments. Take $\lambda=H$ a power of two and
$Z'\sim\mathrm{Bin}(2H,1/2)$. Conditioning on odd parity
preserves every moment below order $2H$, by finite differences.
Yet the increase in the normalized deficit at mean $H$ is
\[
  \frac1{H 2^{2H}}\sum_{i<H}(-1)^{i+1}(H-i)\binom{2H}i
     =\frac1{H 2^{2H}}\binom{2H-2}{H-1}
     \asymp\frac1{H\sqrt\lambda}.
\]
The sum is minus the coefficient of $x^{H-1}$ in
$(1-x)^{2H}/(1-x)^2$. This concerns the moment comparison
alone, without asserting that the perturbed law is a cell law.

\section{When an extra bit fits}\label{sec:converse}

\subsection{Sampling without replacement}
We prove the lower bound in Theorem~\ref{thm:error}.
The sampling argument for entropy loss goes back to
Radhakrishnan and Ta-Shma~\cite{rt}, Theorem~1.9(b) and Section~2.2.
Here we need the size of the deficit even when both supports
are almost full. Mark $s$ of $N$ vertices uniformly, with $p=s/N$.
Let $a$ objects be attached to vertices, with repetitions
allowed. If $Z$ counts objects at marked vertices and
$Y'\sim\mathrm{Bin}(a,p)$, then for every $z\ge0$
\begin{equation}
      \E(z-Z)_+\ge\E(z-Y')_+-C(1+\sqrt z)a/N .       \label{eq:sampleobjects}
\end{equation}
Thus replacing a fixed-size mark set by independent marks
\emph{on the objects} has a small one-sided cost, even at a
vertex of high multiplicity.

For $a\le N/2$, move a repeated object to an unused vertex.
This can only lower the expected deficit. Condition on the
other marks and average over interchanging the two vertices,
using convexity. After all such moves the law is hypergeometric.
Interpolate by using $j$ draws without replacement, followed
by $a-j$ independent Bernoulli trials of parameter $p$.
If $X_j$ is the first count, replacing one more trial changes
its conditional success probability from $p$ to $(s-X_j)/(N-j)$.
The shortfall changes by at most one and does not change at
all if $X_j\ge z$. Thus the cost of the step is at most
\[
         \frac{\E\big[|X_j-jp|\ind_{\{X_j<z\}}\big]}{N-j}.
\]
Put $m=jp$. The variance is at most $m$ by negative pairwise
covariance. If $m\le2z+1$, Cauchy--Schwarz bounds the
numerator by $\sqrt{2z+1}$. Otherwise $|X_j-m|>m/2$
on the indicated event, so the numerator is at most
$2\operatorname{Var}(X_j)/m\le2$. Sum over $0\le j<a$.

For $a>N/2$ use Jensen on the left of~\eqref{eq:sampleobjects}.
With $m=ap$, the gap $\E(z-Y')_+-(z-m)_+$ is at most
$\E[|Y'-m|\ind_{\{Y'<z\}}]$. The same two estimates apply.

Fix the map and maximizing means $z_j$. By Proposition~\ref{prop:levels}
$z_j\le\lambda+1$. Put $N=2^n$, $K_i=2^{k_i}$, and
round the class sizes $K_1 z_j/(J\lambda)$ within one
to integers $s_j$ summing to $K_1$. Use uniform disjoint
sets of these sizes for the first support and report the
set index. Extend the index arbitrarily beyond that support. Its level signs have rank one. For pairs
take an independent uniform $K_2$-set for the other
support. For sums fix any second support and work at a
fixed disclosed input. Use uniform sources on these supports.

For a class $j$ and output take all preimages as objects.
Test membership of both arguments in the prescribed sets,
or just the first for sums. The target count is
$z'_j=J\lambda s_j/K_1\le3\lambda$. Apply~\eqref{eq:sampleobjects} at the first
vertices after testing the second set, then for pairs at
the second vertices after independently marking the objects
on the first side. The count now has independent trials of
probability $z'_j/R$. The numbers of objects to which we
applied~\eqref{eq:sampleobjects}, averaged over outputs and choices of the other
marks, are respectively
\[
         \frac{NJ\lambda}{K_1},\qquad
         \frac{N z'_j}{K_2}\quad\text{(pairs only)} .
\]
For the sum this even works for maps given both arguments
separately at the prescribed disclosure.

The expected binomial deficit at a fixed target and success
probability is convex in the integer number of trials. Indeed
adding a trial costs its success probability times the mean
first difference of a convex function at an increasing count.
Average over the outputs at mean fiber size $R$. This gives
at least $B_R(z'_j)$. Replacing $z'_j$ by $z_j$ costs at
most $2J\lambda/K_1$ by coupling the trials. Sum over
classes and divide by $J\lambda$ to obtain the asserted
lower bound, since the normalized sum of deficits is exactly
the distance. It uses only a one-sided observation.

\subsection{The last bit at error one half}
At $b=1$ the obstruction is simpler. It also gives the exact
boundary for sources close to uniform.

\begin{proposition}\label{prop:half}
Assume only $u<k_*$. At length $m>h-u$, a map has error at most
$1/2$ for all sources and observations if and only if
$m=h-u+1$ and the output determines the inputs, given the
disclosed summand in the sum problem. Necessity uses only
one-sided observations, even for maps given both arguments
separately. Sufficiency holds for arbitrary observations. Thus
an extra bit is possible precisely when $h-u+1\ge D$.
\end{proposition}

\begin{proof}
Put $K_0=2^h$ and $M=2^m$. Take uniform sources on sets of the
prescribed sizes. For sums condition on each value of $Y$ in its support.
Partition the support of one undisclosed source into $J$ equal
classes and report the class. Each resulting fiber has $K_0/J$
points. Its output image has probability one under the map and
at most $K_0/(JM)\le1/2$ under the uniform law. The bound is
strict if $m>h-u+1$ or two points in that fiber collide. Even
one such fiber forces average error above $1/2$.

If recovery fails, choose the supports to include two colliding
pairs. In the sum problem the pairs agree on the disclosed
argument. On the side being partitioned put their two entries
in one class, possible since $k_*>u$. Use this partition
regardless of the other argument.

Conversely, assume recovery and $M=2K_0/J$. Allow an arbitrary
observation. Again condition on the disclosed argument, if any.
Each remaining point has mass at most $1/K_0$ and distinct points
have distinct outputs. For any test of the joint law, write $T_i$
for its restriction to report $i$ and $r_i$ for the uniform mean
of $T_i$. Since $0\le T_i\le1$, we have $T_i-r_i\le T_i(1-r_i)$.
Report $i$ therefore contributes at most
\[
 \frac{1-r_i}{K_0}\sum_z T_i(z)
 =\frac2J r_i(1-r_i)\le\frac1{2J}
\]
to the advantage. Sum over $i$ and average over any disclosure.

Recovery requires $m\ge D$ by counting. Conversely one can
copy the pair or its sum and append zeros to reach $h-u+1$
whenever it is at least $D$.
\end{proof}

\subsection{Completing the comparison}
Section~\ref{sec:four} attained the usual length under~\eqref{eq:cost} with $H=4$.
We now cover both entropy bounds in Theorem~\ref{thm:length}
and compare neighboring lengths.
At length $h-u-2b+2$
the target is $1/(2\sqrt\lambda)$. This length is attained
by Theorem~\ref{thm:error} and Proposition~\ref{prop:levels}
with $H$ a sufficiently large absolute constant.
Proposition~\ref{prop:half} settles $b=1$. At $q=0$ the
full input is uniform, even conditionally on the disclosed
summand for sums, and more than $D$ bits cost at least $1/2$.
At $b>1$ the support argument above rules out all lengths above
$h-u$. Assume now $q\ge1$, $b>1$.

\subsection*{Two elementary comparisons}
At $R=a\lambda$ and integral mean $\lambda$, the normalized
value
\[
 \frac{B_R(\lambda)}{\sqrt\lambda}=
 (1-1/a)\sqrt\lambda\Pr(\mathrm{Bin}(a\lambda,1/a)=\lambda)
\]
increases with the integer $\lambda$ for fixed integer $a\ge2$.
Indeed put $F(m)=m!\mathrm e^m/m^{m+1/2}$. Up to a factor
depending only on $a$ this is $F(a\lambda)/
(F(\lambda)F((a-1)\lambda))$. The successive ratios satisfy
\[
      F(m+1)/F(m)=\mathrm e(m/(m+1))^{m+1/2}.
\]
They increase to one by the series for $\log_{\mathrm e}((1+x)/(1-x))$ at
$x=(2m+1)^{-1}$. Pair the $a$ numerator factors with the
$a$ denominator factors in order.

Write $d_R=D(R)/\sqrt R$ and
$P_j=D(j+1/2)/\sqrt{j+1/2}$. We saw in the proof of
Proposition~\ref{prop:levels} that $d_R$ increases and that
$P_j$ decreases and bounds $D(z)/\sqrt z$ for $z\ge j$.
If all maximizing means satisfy $z\ge j$ and $R-z\ge l$,
the product in~\eqref{eq:poisson} and Cauchy--Schwarz give
\[
  \sqrt\lambda\,\Phi
     \le \frac{P_j P_l}{d_R}\sqrt{1-\lambda/R}.
\]

At one extra bit, $\lambda=2^{2b-3}\ge1$ and the target
for $\sqrt\lambda\,\Phi$ is $1/\sqrt{8}$. Every strict
comparison below has an absolute margin, so we can take
$H$ a sufficiently large absolute constant in Theorem~\ref{thm:error}
and then increase $C$.

\subsection*{When one more bit fits}
For $q=1$ take $j=l=0$. We have $P_0<0.43$ and
$d_R\ge d_2>0.382$. For $q=2$ and $\lambda\ge4$ take
$j=3$ and $l=11$, since $|z-\lambda|\le1$ and $R=4\lambda$.
Here $P_3<0.4038$, $P_{11}<0.4005$ and $d_R\ge d_{16}>0.3968$.
Both bounds give $\sqrt\lambda\,\Phi\le0.3535<1/\sqrt8$.

For $J=1$ there is only the equal allocation. For $q=2$
and $\lambda=1,2$ the respective values are less than
$0.317,0.331$. For $q=3$, $\lambda=1$ the value is less
than $0.344$.

\subsection*{When the extra bit fails}
For $q\ge4$ the equal allocation gives at least
$B_{16}(1)>0.356$. For $q=3$ and $\lambda\ge2$ it gives
at least $B_{16}(2)/\sqrt2>0.357$. If $J\ge2$ use
half the classes at each of $\lambda\pm2/5$. For
$q=2$ and $\lambda=1,2$ this gives more than $0.358$
and $0.354$ respectively, by the displayed formula for $B$.
The same lower bounds hold for larger $q$ by doubling $R$.

At two extra bits $b=3/2$ is excluded by support, and otherwise
$\lambda=2^{2b-4}\ge1$ and the comparison is with $1/4$.
For $q\ge2$ the equal allocation gives at least
$B_4(1)>0.31$. At $q=1$ and $\lambda\ge2$ it gives at
least $B_4(2)/\sqrt2>0.26$. At $q=1$, $\lambda=1$
and $J\ge2$ use the two values $1\pm1/3$ equally, giving
$8/27$. In the sole remaining case $q=1$, $u=0$, $b=2$
we have $B_2(1)=1/4$. We are at length $h$ and the next bit
is already impossible.

\subsection{The boundary at error one quarter}
Take $n\ge3$ and write $N=2^n$, $M=N/2$. First suppose $k_1=n-1$, $k_2=n$.
Let $L$ shift an $(n-1)$-bit word one place to the left,
appending the sum of its first and last bits. Both $L$ and
$I+L$ are invertible. Indeed a fixed word must be constant
and its last bit must vanish. Partition the space into the pairs
\[
             \{(0,Lx),(1,x)\}\qquad(x\in\F_2^{n-1}).
\]
Return the pair index of $X+Y$. For two sources return $Y$ too,
interchanging the roles first if necessary.

At $Y=y$ let $a,b$ be the two input masses in a pair translated
by $y$. Since $a,b\le1/M$, its excess $(a+b-1/M)_+$ is at most
$Mab$. As $x,y$ vary, these translated pairs run once through all
ordered pairs of points with opposite first bits. Indeed the
difference of the tails determines $x$ and then either point
determines $y$. If the first bit of $X$ is one with probability
$p$, the average distance is therefore at most
$(M/N)2p(1-p)\le1/4$.

\subsection*{Why the uniform input matters}
Suppose $k_1=n-1$, $k_2\le n-1$ in the sum problem. Fix any map
to $M$ outputs. Make a perfect matching of the $N$ inputs by
first taking one edge within each fiber of size at least two.
Let $X$ be uniform on the union of a uniformly chosen half of the
edges, with this choice fixed before sampling $X$. Independently
take $Y$ of law $(1-1/N)U_n+\delta_0/N$, whose atoms are at most
$1/M$. Given $Y$, the distance is the fraction of missed fibers,
since each nonzero output mass is a multiple of $1/M$.

For a fiber of size $a$ the probability of a miss, averaged also
over the choice of edges, is at least $(3-a)/4$, strictly unless
$a=1$. This is immediate for $a=0,1$ or $a\ge4$. For $a=3$
the shift zero leaves the fiber on at most two edges, both of
which can be avoided. For $a=2$ the points remain on one edge
with probability greater than $1/M$, since both zero and their
difference preserve the pair. The miss probability is $1/2$
on one edge and $(M-2)/(4(M-1))$ on two. Mixing with weight
$1/M$ on the first case gives exactly $1/4$.

The mean fiber size is two. Hence some choice of the edges gives
distance greater than $1/4$. This proves Theorem~\ref{thm:length}.

\section{What changed evaluations can reveal}\label{sec:reports}

Throughout Sections~\ref{sec:reports}--\ref{sec:strict} denote
the observation and its width by $A_0,u_0$. As in
Theorem~\ref{thm:changes} let $k=k_0-u_0$ and
$m=\lfloor(k-2b+2)/(t+1)\rfloor$.
A map with $M$ outputs gives at most $(M+1)^t$ lists of $t$
answers, of which at most $M^t$ omit the marker. In the converse
we make the marker rare by fixing the changed second argument.
Even a small reduction in $M$ can then limit what a long list
reveals. Put
\[
 \eps=2^{-b},\qquad q=(t+1)(m+1)-(k-2b+3),\qquad
 t_0=\begin{cases}1& b=1,\\2^b& b\ge2.\end{cases}
\]
Indeed $k-2b+2=(t+1)m+r_0$ with $0\le r_0\le t$, so
$q=t-r_0$. Let
\[
  c=1-\eps,\qquad x_*=\frac{c}{t},\qquad
  \theta_*=c+x_*,\qquad R=\frac{\eps\,2^q\theta_*^{\,t+1}}{x_*}.
\]
Here $\theta_*$ minimizes $\theta^{t+1}/(\theta-c)$ on
$\theta>c$. It lies in the available range when $x_*\le\eps$.

\begin{theorem}\label{thm:round}
Under the hypotheses of Theorem~\ref{thm:changes} the optimum
is either $m$ or $m+1$. It is $m$ if
$q\ge(t-t_0)\log(1/(1-\eps))$. When $x_*\le\eps$ we also have
\[
  R\le4/9 \ \Longrightarrow\ \text{the optimum is }m+1,\qquad
  R\ge7/4 \ \Longrightarrow\ \text{the optimum is }m .
\]
The constructions are explicit. At length $m$ the sum map can be
made onto and the pair map onto along at least one row or column.
With this requirement the optimum is always $m$.
In both constructions every row and column of the map on
$(X,Y)$ has the same image, the full alphabet at $m$ and the
alphabet specified in Section~\ref{sec:construction} at $m+1$.
\end{theorem}

At fixed $b,t$ the ratio doubles with every unit increase in
$q$. The interval between the two tests has endpoint ratio
$63/16<4$, so at most two consecutive values of $q$ remain
undecided. If $x_*>\eps$ the first condition already applies.

For example, take error $1/4$, fifteen changes and $k=16j+1$
in the stated range. Then $m=j-1$ and $q=0$. We can extract
$j$ bits, but only by leaving gaps. The sum map must omit some
output string. In the pair problem every row and every column
must omit at least one string. Our construction uses the same
smaller alphabet on all rows and columns.

\subsection{Random labels}

Let $K=2^{k_0}$, $J_0=2^{u_0}$ and $L=2^l$. In the sum version take $M$ to be the
size of the image of $F$. In the pair version let $M$ be the
maximum image size over columns, holding the second argument
fixed. We can interchange rows and columns. Write
\[
         \theta=M/L,\qquad J=J_0M^t,\qquad \mu=K/(MJ).
\]
Any map meeting the error bound has $\theta\ge1-\eps$, by
retaining $Y$.
For $P_\mu$ of Poisson law with mean $\mu$ put
\[
         G(\theta,\mu)=\E(P_\mu/\mu-\theta)_+ .
\]
This function is decreasing in each argument in the weak sense.
For the second, obtain the smaller Poisson count by independent
thinning of the larger one and apply conditional Jensen to the
normalized counts.

\begin{lemma}\label{labels}
For every $F$ of length $l$, $k_0\le n$ and $t\ge1$, an
observation of $X$ alone and changes with one fixed second
argument give worst error at least
\[
            G(\theta,\mu)-J^{-1}-\tfrac12\sqrt{J/K}-t2^{1-n}.
\]
\end{lemma}
\begin{proof}
Let $X$ be uniform on any $K$ inputs and let $Y$ be uniform
on the whole space. Label the $K$ points independently and
uniformly with a joint label consisting of $u_0$ observation bits
and $t$ letters from an alphabet of size $M$. Use the first part
as $A_0(X)$, which has rank-one level signs.
In the sum version realize each letter by a fixed preimage
with second summand zero. In the pair version take a maximizing
column and realize each letter by a fixed preimage there.
Thus the changes use functions of $X$ on the first side and
a single constant on the second. For a given $X$, any equality
in the sum version can occur at up to $t$ values of $Y$.
In the pair version equality requires the maximizing column.
In either case the probability is at most $t2^{-n}$.
A test on the letters can simply reject every marked list.
It loses at most $t2^{-n}$ in advantage, since on each
exceptional pair its two acceptance probabilities differ by
at most one.
For fixed $y$, put $d_c=\#\{x:F(Z)=c\}$ on the chosen support
with $Y=y$, padding the alphabet in use to $M$ letters by zero
counts. Denote by $B_{jc}$ the number of these $d_c$ points
assigned label $j$ and let $S_j=\sum_c B_{jc}$. With the
letters alone, the conditional distance is
\[
            K^{-1}\sum_{j,c}(B_{jc}-S_j/L)_+ .
\]
Although at most $M$ letters occur, the uniform comparison uses
all $L$. Thus the target per cell has mean $K/(JL)=\theta\mu$.
Write the distance as half the absolute sum over all $L$ letters.
Replacing $S_j$ by $K/J$ costs at most
$\sum_j\E|S_j-K/J|/(2K)\le\tfrac12\sqrt{J/K}$
in expectation. The total masses still agree, so we may
return to positive parts.

Each $B_{jc}$ has binomial law with parameters $d_c,1/J$.
For $H(z)=\E(P_z-a)_+$ the first two derivatives are
expectations of the first two forward differences of the
positive part. In particular $0\le H''\le1$. Adding an
independent Bernoulli trial of mean $p=1/J$ to $P_z$ gives
expectation $H(z)+pH'(z)$, within $p^2/2$ of $H(z+p)$.
Replace the trials one at a time, conditioning on the other
Bernoulli trials and shifting $a$ accordingly. The total cost
over all cells is at most $1/(2J)$ after division by $K$.
By convexity replace the $M$ means $d_c/J$ by their average
$\mu$. With $a=\theta\mu$ the lower bound before the three
errors is $G(\theta,\mu)$. Averaging over $y$ and then
taking a labeling at least as bad as the average proves the
claim.
\end{proof}

\begin{lemma}\label{constant}
Write $\lambda_0=1/(8\eps^2)$. For $1-\eps\le\theta\le1$,
\[
   G(\theta,\mu)>1.01\eps
\]
if $0<\mu\le\lambda_0\theta^{-(t_0+1)}$, with $t_0$ as defined
before Theorem~\ref{thm:round}.
\end{lemma}
\begin{proof}
Since $G$ decreases in its second argument, it suffices to treat
$\mu=\lambda_0\theta^{-(t_0+1)}$.
For $\eps\le1/8$ put $z=(1-\theta)/\eps\in[0,1]$,
$j=\lfloor\mu\rfloor$ and $p_j=\Pr(P_\mu=j)$.
Poisson summation gives $\E(P_\mu/\mu-1)_+=p_j$.
For $0\le i<j$ the mass at $j+i$ dominates the mass at
$j-1-i$, since $\prod_{v=-i}^i(j+v)\le\mu^{2i+1}$.
Consequently $\Pr(P_\mu>\mu)\ge1/2-p_j$ and
\[
          G(\theta,\mu)\ge \theta p_j+(1-\theta)/2 .
\]
On each interval $[j,j+1]$ the minimum of $\sqrt{\mu}\,p_j$
is at an endpoint, and these endpoint values increase
by~\eqref{eq:step}. We may therefore use the value at eight
since $\lambda_0\ge8$. The exponential series gives
$8\mathrm e^{-8}8^8/8!\ge1.115$, whence
\[
 \frac{G(\theta,\mu)}{\eps}
       \ \ge\ 1.115(1-\eps z)^{(1/\eps+3)/2}+z/2
       \ \ge\ 1.115(1-z/8)^{11/2}+z/2>1.01 .
\]
Indeed, for $j_0=2^{b-3}$, Bernoulli's inequality gives
$(1-\eps z)^{j_0}\ge1-z/8$. Use this four times and bound
the remaining factor $(1-\eps z)^{3/2}$ directly.
For the last inequality the tangent at $z=3/4$ exceeds
$1.01$ at both endpoints.

When $\eps=1/2$ we use $t_0=1$, so
$\mu=1/(2\theta^2)$ and $\theta\mu=1/(2\theta)\le1$.
The expression $1-\theta+\theta e^{-\mu}$ for $G$ exceeds
$0.505$ at the endpoints. At an interior minimum
$e^\mu=1+2\mu$, so $\mu>1$ and the value is
$1-\sqrt{2\mu}/(1+2\mu)\ge1-\sqrt{2}/3$.

For $\eps=1/4$ the following finite rational inequalities
give $G>0.253$. Split $[3/4,1]$ into 16 equal parts. On
each part take $\theta$ at the right endpoint $v$ and $\mu$
at its largest value $a$ on the part. Integrating $1/x$ from
$64-a$ to $64+a$ gives $\ln((64+a)/(64-a))>a/32$ by strict
convexity. Hence $e^{-a}>((64-a)/(64+a))^{32}$. It remains to check
\[
\begin{aligned}
   &i=0,\ldots,15,\quad v=(49+i)/64,\quad a=2(64/(48+i))^5,\\
   &1-v+\left(\frac{64-a}{64+a}\right)^{32}
           \sum_{j=0}^{\lfloor va\rfloor}
                    (v-j/a)\frac{a^j}{j!} > \frac{253}{1000}.
\end{aligned}
\]
Here we added the expected negative part to the mean.
Each sum has at most seven terms.
\end{proof}

It suffices to exclude $l=m+1$ or $m+2$ as appropriate,
since truncation preserves the guarantee. At $m+1$,
$\mu=\lambda_0 2^{-q}\theta^{-(t+1)}$. Under the first condition of Theorem~\ref{thm:round} this is at most
$\lambda_0\theta^{-(t_0+1)}$. For $t\ge t_0$ use
$\theta\ge1-\eps$. For $t<t_0$ use $q\ge0$ and $\theta\le1$.
At $m+2$ there is an extra factor $2^{-(t+1)}$, so $\mu\le\lambda_0$. In both cases Lemma~\ref{constant}
gives $G(\theta,\mu)>1.01\eps$. Since $M\ge L/2$ and
$m\ge100(b+t+\log(2n)+20)$, the three terms subtracted in
Lemma~\ref{labels} sum to less than $0.01\eps$. Thus the worst
error exceeds $\eps$. Taking $\theta=1$ also excludes a full
column (or row).

\subsection*{Reserving one list}
The preceding test spreads the labels evenly. To detect a small
improvement over $1-\theta$ we can do better by using one label
for most of the points. The following bound works for every
$n\ge1$, $0\le k_0\le n$, $u_0\ge0$ and $b,t\ge1$, at any length
$l$ with $M\ge2$ and $\mu\ge\lambda_0$. Put $x=\lambda_0/\mu$.
Choose one report list and reserve it for every value of the
observation. With $J'=J-J_0$, assign $\lambda_0 M J'$ points
independent joint labels uniform on the $J'$ unreserved labels.
Give all remaining points a single reserved joint label. The count is integral even at $b=1$, since
$M(M^t-1)$ is even. The selected fraction is $p=x(1-M^{-t})$.

For the reserved list accept any output in the column image.
This gives advantage at least $1-\theta$. On the other lists
repeat the count in Lemma~\ref{labels}, now with mean
$\lambda_0$ and with the marker error charged once at the end.
With an observation of $X$ alone and changes sharing a fixed
second argument, the worst error is therefore at least
\[
 1-\theta+p\left(G(\theta,\lambda_0)-(1-\theta)
          -\frac1{2J'}-\frac1{2\sqrt{\lambda_0 M}}\right)
          -t2^{-n}.
\]
Now take $l=m+1$, so that $x=2^q\theta^{t+1}$. The preceding
test already excludes $x\ge1$. For $x<1$ a feasible map must
make the last display at most $\eps$.
The gain $G(\theta,\lambda_0)-(1-\theta)$ is
$\E(\theta-P_{\lambda_0}/\lambda_0)_+$ and is at least
$3\eps/5$. For $b=1,2$ keep only the terms with
$P_{\lambda_0}=0$ and $P_{\lambda_0}\le1$, respectively.
They give at least $\tfrac12\mathrm e^{-1/2}$ and
$\tfrac54\mathrm e^{-2}$. For $b\ge3$ the integer
$\lambda_0$ is at least eight. The gain at $\theta=1$ is the
central mass, at least $1.115\eps$ as above. Lowering $\theta$
by at most $\eps$ loses at most $\eps/2$, since the same pairing
of masses gives $\Pr(P_{\lambda_0}<\lambda_0)\le1/2$.

Since $p2^n\ge\lambda_0 MJ'$ and $J\ge M\ge2^m$,
the three errors together are less than $0.01\eps p$.
Consequently $\theta-c\ge0.58\eps x>0$. By minimality of
$\theta_*$,
\[
    \eps x\ge R(\theta-c).
\]
This rules out $R\ge7/4$ and proves the remaining converse.

\subsection{Two constructions}\label{sec:construction}

For pairs embed the two supports in complementary coordinate
spaces in dimension $2n$ and use their sum. Equality of sums
then means equality of both arguments, as required for the
markers. Write $n$ hereafter for the ambient dimension after
any embedding. By convexity it suffices to work on two
$K$-point supports with their uniform laws.
Write $N=t+1$, $B=\Lambda+b+u_0$ and
$J_m=1+\lceil\log(2+m/B)\rceil$, computing $\Lambda$
at the working dimension. Let $C_1$ be sufficiently large and put
\[
\begin{gathered}
 u=100 B,\qquad d=C_1 B J_m,\qquad e=2d,\qquad
 a_0=16Ne,\\
 \delta=2^{-u},\qquad \eta=2^{-a_0},\qquad
 D=2^d,\quad E=2^e,\qquad
 h=\lfloor m/4\rfloor,\quad \kappa=m-3u .
\end{gathered}
\]
The raw seed has length $e$. We will use $d$ bits to name
the linear read. The remaining bits allow us to adjust the
distribution of the name.

Use $R_0,L_0$ from Theorem~\ref{thm:changes}, allowing for
the factor two in the working dimension. We have $N\le n$,
$m\ge k_0/(3N)$ and
\[
 h\ge C' N^4a_NR_0 a_0,
                    \qquad m\ge1000a_0
\]
for any required absolute $C'$ by increasing the constant in
Theorem~\ref{thm:changes}. Indeed $a_0=O(NBJ_m)$. With
$R_0$ fixed at its actual value and $x=k_0/B$, we have
$x\ge C N^6a_NR_0 L_0$. At this lower bound
$J_m\le O(L_0+\log C)$, and $x/(2+\log(2+x))$ increases for $x>0$. Also $h\ge k_0/(15N)$, so
$\mathcal R_n(h,\rho)=O(R_0)$.
Use Theorem~\ref{thm:seed} at entropy $h$, output $e$,
error $\eta$, up to $2N-1$ changes and rank parameter $\rho$.

Write $G_0$ for that seed map. We recall the precise comparison.
Given independent inputs $V,Y$ of min-entropy at least $h$,
one may replace $G_0(V+Y)$ by fresh uniform bits keeping $Y$
and the $G_0$ values on the list of changed sums, on the
unnormalized event that none of these sums equals $V+Y$.
Even multiplying the measure by an arbitrary signed weight
of $V$ bounded by one, the change against a test bounded
by one is at most $2\eta$. Either side can be kept. An
extra equality of two separate sums costs a factor one,
since it is an average of products of a sign on each side
by character orthogonality. An extra inequality costs at
most two by subtraction.

We will also keep the event that up to two observations
$A_0(\sigma_i(V),Y)$ take prescribed values. The $\sigma_i$
are separate substitutions. Expand each indicator as half
of one plus its sign. The resulting products fit the seed
theorem directly since $u_0+4\le P$ there. Intersecting
with the support indices after embedding is just restriction
of rows and columns.

Use a linear strong seeded extractor $H_s$ with $d$ seed bits
at entropy $\kappa$, output length $l-d$ and error $\delta$,
where $l=m$ or $m+1$. Apply the second part of
Lemma~\ref{lem:shortreads} at precision $u+3$. The seed length
is $O(u J_m)$ and $8(u+3)\le d-3u-1$, giving room to decrease
the error by a factor of eight.
We can require every $H_s$ to have full rank, also on each
of the two coordinate subspaces in the pair application.
Indeed, on uniform input from either subspace (or from the
whole space in the sum case) a deficient seed costs at least
$1/2$ in conditional distance. Replace all such seeds by a
coordinate projection, or the sum of two projections in
the pair application. The union bound gives the stated
errors. Rank tests and replacements are explicit.

The final output consists of a seed $S(z)$ determined by
$G_0(z)$, followed by $H_{S(z)}(z)$. There are two rules
for producing $S$.
\begin{itemize}
\item For $l=m$ use all $D$ names and all $L=2^l$ strings.
  Thus $M=L$ and $\theta=1$. Put $\tau=2^{-10B}$ if $r_0=0$
  and $\tau=0$ otherwise. On fresh uniform input to the
  naming rule give name $s$ probability
  \[
                 p_s=(1+\tau b_s)/D,\qquad b_s=(-1)^{s_1}.
  \]
  To do this take the first $d$ bits and reset the first bit
  to zero on a fraction $\tau$ of the remaining $d$-bit words.
\item For $l=m+1$ set
  \[
      \theta D=\min\{D,\lfloor\theta_*D\rfloor+1\}.
  \]
  When $x_*\le\eps$ we have $\theta_*\le\theta\le\theta_*+1/D$.
  The count is
  computed by integer division. Interpret
  $G_0(z)$ as an integer and reduce modulo $\theta D$,
  written in $d$ bits. Here $\Omega$ consists of these
  $\theta D$ seeds. Allow precisely the $M=\theta L$ strings
  beginning with such seeds. Put $\tau=0$.
\end{itemize}
Write $\Omega$ for the allowed names, $p_s$ for a name's
probability under fresh uniform raw bits and $C_s=L/D$ for
its number of allowed hash values. We have $\max p_s\le2/D$.
For any source at entropy $\kappa$, using a fresh name gives
distance $O(\delta)$ from the law with density $1+\tau b_s$
relative to uniform on the $M$ allowed strings. Indeed each
seed weight is at most twice its full uniform weight. In
the second case $|p_s-C_s/M|\le1/E$ and $D/E\le\delta$.

In each construction, throughout its asserted range, every
allowed string occurs. For a fixed $(s,c)$
write a uniform point of the fiber $H_s(z)=c$ as a sum of
independent uniform points on that fiber and on the kernel.
Both have entropy at least $h$. In the pair application,
even on any fixed row or column we can use the corresponding
affine fiber and the kernel within the free coordinate
subspace. Its dimension is at least $n/2-l\ge h$ if $n$
is the doubled dimension. The short seed comparison with
empty list gives positive probability of $S(z)=s$, because
$p_s>2\eta$.

\section{Centering the first answer}\label{sec:centering}

A reported hash can depend on the first seed. Following
Li~\cite[Lemma~4.7]{li26}, we subtract the prediction from
a fresh seed, keeping the reports fixed. We first remove seed
collisions to keep a factor of $t$ out of the main term.
We keep the sign of the small bias in the name. It will
make equality in the second moment bound impossible.

Retain $Y$. By linearity translate the honest hash to
$H_S(X)$, where $S=S(X+Y)$, and each changed hash to
$H_{s_i}(f_i(X))$, where $s_i=S(Z_i)$. These translations
are bijective at fixed $Y$ and fixed seeds. Use $\ell$ for
the resulting label consisting of $A_0$ and $t$ markers or pairs
$(s_i,c_i)$, one entry per change. Put
\[
   A=J_0(M+1)^t,\quad Z_*=J_0(1+|\Omega|)^t,\quad
   N_*=\frac KA,\qquad \lambda=\frac{N_*}M .
\]
Here $A$ counts all formal labels including the observation and $Z_*$ counts the
possibilities after erasing hash values. If all $K$ points
were divided equally among the labels, each would receive
$N_*$ points. Dividing again among the $M$ allowed answers
would leave $\lambda$ points per cell. The actual counts can be
very uneven. Two identical changes, for example, never give different
reports. We shall discard labels with too few points and keep the
actual counts on all remaining labels. For the first construction
$1/2\le\lambda\le2^{2b+t}$ by the definition of $m$.
For the second construction assume its stated sufficient condition.
The upper bound follows from $M\ge2^m$ and the lower bound
from the calculation in Section~\ref{sec:gain} below, which
uses only the formula for $\lambda$. Hence in either case
$\delta^2N_*\ge 2^{m-1-2u}\ge 2^\kappa$.
Also $\log Z_*\le u_0+t(d+1)\le Ne$ and
$|\Omega|/C_s\le D^2/L=E/L$.

For fixed $\ell$, write $I$ for its set of changed positions.
Let $A_\ell$ consist of the $x$ in the first support satisfying
$H_{s_i}(f_i(x))=c_i$ for $i\in I$. Let $R_\ell(x,y)$ indicate
that the observed value, all equality decisions and the seeds on $I$ agree
with $\ell$. The label occurs exactly for $x\in A_\ell$ and
$R_\ell(x,y)=1$. Write
\[
\begin{aligned}
 N_\ell(y)&=\sum_{x\in A_\ell}R_\ell(x,y),&
 \bar N_\ell&=\E_Y N_\ell(Y),\\
 w_\ell(x)&=\ind_{A_\ell}(x)\E_Y R_\ell(x,Y),&
 P_\ell(x)&=w_\ell(x)/\bar N_\ell
\end{aligned}
\]
when the denominator is positive. Thus $P_\ell$ is the
conditional law of $X$ given the label. We have
$\sum_\ell |A_\ell|=KZ_*$ and $\sum_\ell N_\ell(y)=K$.

\subsection{Trimming}

Compare the actual law on $(Y,\ell,S,H_S(X))$ to a reference
law keeping $(X,Y,\ell)$ but using a fresh seed with probabilities
$p_s$. Keep $\ell$ with $\bar N_\ell\ge\delta N_*$ and $y$
with $N_\ell(y)\ge\delta\bar N_\ell$. These cuts cost at most
$2\delta$ in either law. On these rows the conditional law of
$X$ is uniform on at least $\delta^2N_*$ points. Consequently
the untrimmed reference law differs by $O(\delta)$ from the
original $(Y,\ell)$ law times the law with density
$1+\tau b_s$ relative to uniform on the $M$ strings.

Discard a cell if the honest seed $s$ equals any of the
$s_i$ on $I$. This costs at most $2t/D$ under the reference
law. Also apply the following test $\varphi_{\ell,s}$ to
$x\in A_\ell$. Keep $x$ just when
\begin{equation}\label{trim}
 w_\ell(x)\ge\delta/Z_*,\qquad
 P_\ell\{v:H_s(v)=H_s(x)\}\le 2/C_s .
\end{equation}
The first cut costs at most $\delta$ by summing $|A_\ell|$.
The second costs $O(\delta)$ since $P_\ell$ on kept labels
has min-entropy at least $\kappa$. Under a distribution
within distance $a$ of uniform, atoms exceeding twice the
uniform mass have total mass at most $2a$. Apply this to
the full uniform seed and hash, then use $p_s\le2/D$.

All deletions depending on $(X,\ell,s)$ transfer to the
actual law with error at most $J_0 2^{t+1}\eta$. To see this,
keep $X$ and the changed seed words on $I$ in the short seed
comparison. Sum over the $J_0$ possible observations,
retaining the corresponding level indicator in each term. Require the equalities off $I$ by product signs,
and use the change event on $I$. This tests the whole
deletion event for a fixed pattern, including its dependence
on $\ell$. Summing over the patterns and adding the separate
estimate for the cut on $N_\ell(y)$ bounds the mass lost from
either law by $O(\delta)$.

For each kept $\ell$ and $s$, every surviving fiber before
testing $R_\ell$ has size at most
\begin{equation}\label{degree}
             B_{\ell,s}=\frac{4 Z_*\bar N_\ell}{\delta C_s}.
\end{equation}
This follows by multiplying the first bound in~\eqref{trim}
by the number of surviving points in one fiber and using
the second.

\subsection{A second moment on any set of rows}

Use the following uniform experiment for all remaining
expectations unless otherwise specified. Choose $y$ from
the second support, $\ell$ from all $A$ labels and $(s,c)$
from all $M$ allowed output cells, independently. Put
\[
       v=N_\ell(y)/N_*,\qquad a=N_\ell(y)/M=\lambda v .
\]
Thus $\E v=1$. In a kept cell let $W$ count $x\in A_\ell$
with $\varphi_{\ell,s}(x)=R_\ell(x,y)=1$ and $H_s(x)=c$.
Let $Z'$ count those among the $W$ with $S(x+y)=s$. Set
\[
                  U=\frac{Z'-p_s W}{\sqrt a}
\]
and put $W=Z'=U=0$ on excluded rows or seed coincidences. The
difference of the trimmed laws divided by the uniform
experiment's mass is $\sqrt{v/\lambda}\,U$, since the
difference of the two cell masses is $(Z'-p_sW)/K^2$.

\begin{lemma}\label{second}
For $0\le Q(y,\ell,s)\le 2$ we have
\[
 \left|\E Q\sqrt a\,U\right|\le2^{-10u},\qquad
 \E Q U^2\le\E Q |\Omega| p_s+O(\delta).
\]
\end{lemma}
\begin{proof}
Write $h_s(x,y)=\ind_{\{S(x+y)=s\}}-p_s$. For the first
bound sum out $c$. At each kept label and name sum
$\varphi_{\ell,s}(x)R_\ell(x,y)Q(y,\ell,s)h_s(x,y)$
over $x\in A_\ell$, including the row and coincidence
cuts in $Q$. Take $V$ uniform on $A_\ell$, since
$|A_\ell|\ge\delta N_*\ge2^h$. The seed comparison keeping $Y$,
the changed names, the observation level and the marker
equalities makes the fresh mean zero. The sum of bounds,
divided by $AM$, is at most $4\eta D Z_*\lambda\le2^{-10u}$.

On a retained row $(y,\ell)$ the average of $U^2$ over the cells
is the sum of products $h_s(x,y)h_s(x',y)$ for eligible
pairs in the same hash fiber, divided by $N_\ell(y)$.
For the diagonal write $h_s^2=\nobreak (1-\nobreak 2p_s)h_s+\nobreak p_s(1-\nobreak p_s)$.
The first term costs $O(\delta)$ by the first bound with
weight $Q(1-2p_s)/a$, rescaled since $a\ge\delta^2\lambda$
on retained rows and $\lambda\ge1/2$. For the second term drop the cuts and bound
$p_s(1-p_s)$ by $p_s$. At each name there are $N_\ell(y)$
points. This gives $\E Q|\Omega|p_s$.

Call an off-diagonal pair a crossing if
\[
        x+y=f_i(x')+g_i(y)\quad\text{for some }i\in I .
\]
For each $x'$ with the label there are at most $t$ choices
of $x$. On these pairs $h_s(x,y)=-p_s$ for every retained
$s$, since $S(x+y)$ is one of the reported seeds. Thus the
sum of absolute products over such $s$ is at most $4/D$,
using $\sum_s|h_s(x',y)|\le2$. All crossings cost at most
$8t/D$ at this row including the weight.

For each kept $\ell,s$ form the graph of ordered distinct
pairs in $A_\ell$ passing $\varphi_{\ell,s}$ and in the same
hash fiber, before testing $y$. Let $J'$ be its size. The
degrees are at most $B_{\ell,s}$. For $J'<2^h B_{\ell,s}$,
bound the terms absolutely by $2/(\delta\bar N_\ell)$ per
edge. After summing over $s$ and averaging over labels
the bound is
\[
           O\left(\frac{2^h Z_* E}{\delta^2 L}\right).
\]

Otherwise the first endpoint $V$ of a uniform edge has
min-entropy at least $h$. For either sign of the sum,
keeping this law and choosing at each $V$ a neighbor
$\sigma(V)$ maximizing the signed average over $Y$ gives
an upper bound. Keep $Y$ in the short seed comparison
and the two observation tests at $V$ and $\sigma(V)$, and use the list
\[
      \sigma(V)+Y,\quad f_i(V)+g_i(Y),\quad
                     f_i(\sigma(V))+g_i(Y)\quad(i\in I).
\]
The change event excludes exactly the crossings in question
and requires changes at $V$ on $I$, since endpoints are
distinct. Enforce the additional changes at $\sigma(V)$ and
equalities off $I$ by product signs at cost at most $2^t$.
The seed tests, $h_s(\sigma(V),Y)$ and the truncated weight
$Q/(2N_\ell(Y))$ use only retained data. A fresh seed centers
$h_s(V,Y)$ exactly. Hence the absolute average per edge is
at most $2^{t+2}\eta/(\delta\bar N_\ell)$.
Multiply by $J'\le |A_\ell|B_{\ell,s}$ and sum as before.
Since $\sum_\ell |A_\ell|=K Z_*$ the bound becomes
\[
          O\left(\frac{2^t\eta Z_*^2 E\lambda}{\delta^2}\right).
\]
The two log bounds are at most
\[
 \begin{split}
  &h+Ne+e+2u-m+O(1),\\
  &-a_0+2Ne+e+2u+2b+2t+O(1).
 \end{split}
\]
Both are below $-2u$. This proves the lemma.
\end{proof}

\subsection{When one extra bit is possible}\label{sec:gain}

Write $\gamma=1-\theta$. The ideal law with $l$ fresh bits
has mass $\gamma$ on unused strings. On the allowed strings
its density in the uniform experiment is $\theta v$.
The reference law after trimming has density $p_sW/\lambda$.
Consequently
\begin{equation}\label{eq:tiltref}
            \E |p_sW-(1+\tau b_s)a|\le O(\lambda\delta).
\end{equation}
Put $R'=U+\tau b_s\sqrt a$. The error in
Theorem~\ref{thm:changes} is at most
\begin{equation}\label{distance}
       O(\delta)+\frac{\gamma}{2}+
       \frac12\E\sqrt v\,\big|R'/\sqrt\lambda+\gamma\sqrt v\big| .
\end{equation}
Consider first the second construction, so $\tau=0$.
We have $\E\sqrt{v/\lambda}\,U=O(\delta)$ by the difference
in total trimmed masses. Use Cauchy--Schwarz and
Lemma~\ref{second}. The resulting bound is
\[
       O(\delta)+\tfrac12\left(\gamma+
              \sqrt{\gamma^2+(1+O(\delta))/\lambda+O(\delta)}\right).
\]
For the second construction assume $x_*\le\eps$ and $R\le4/9$.
We have $0\le\gamma\le\eps-x_*$ and
\[
 \lambda^{-1}=8\eps^2\,2^q\theta^{t+1}(1+1/M)^t .
\]
For rounding the alphabet and allowing a marker we use, respectively,
\[
 (\theta_*/\theta)^{t+1}\ge1-2(t+1)/D\ge0.99,\qquad
 (M/(M+1))^t\ge1-t/M\ge1-\delta .
\]
Thus
\[
  \eps\,2^q\theta^{t+1}\le0.45x_*,
  \qquad \lambda^{-1}\le3.7\eps x_*.
\]
The allowance for the variance in the square root is
\[
       (2\eps-\gamma)^2-\gamma^2
          =4\eps(\eps-\gamma)\ge4\eps x_* .
\]
The remaining errors fit in this gap since
$x_*\ge1/(2t)$ and $\delta=o(\eps/t)$. Hence the distance is
less than $\eps$. Interchanging the sources gives the same
bound with $X$ disclosed. This proves attainability of the
additional bit in Theorem~\ref{thm:round}.

\section{The last bit}\label{sec:strict}

If the cell counts were real, the second moment bound could
meet the target exactly. But counts are integers. Moving a
small amount of probability from half the names to the other
half changes the second moment with a sign at first order, while
its average changes only at second order. These changes are
incompatible with equality in Cauchy--Schwarz.

\subsection{A rounding inequality}\label{sec:rounding}
For $a\ge0$ and $\sigma>0$ put
\[
 n_\pm=\lfloor a\pm\sigma+1/4\rfloor,\quad
 c_\pm=a\pm\sigma-n_\pm,\quad
                   P(z)=(z-n_+)(z-n_-).
\]
Then $1+c_++c_-\ge1/2$ and for every real $z$,
\begin{equation}\label{eq:roundpoly}
 |P(z)|\le 64(1+2\sigma)
   \left((|z-a|-\sigma)^2+\operatorname{dist}(z,\mathbb Z)\right).
\end{equation}
Indeed put $r=||z-a|-\sigma|$. For $r\ge1/8$ bound the
factors by $r+3/4$ and $r+2\sigma+3/4$. For $r<1/8$,
$z$ is within $7/8$ of one of $n_\pm$. Either this root is
a nearest integer or the distance to the integers is at
least $1/8$. The other factor is at most $1+2\sigma$.

\subsection{A signed second moment}
Take the first construction, so $M=L$, $\gamma=0$ and
\[
       \lambda=2^{2b-2+r_0}(1+1/L)^{-t}.
\]
If $r_0\ge1$, then $\tau=0$ and~\eqref{distance} gives
the claim immediately by Cauchy--Schwarz and Lemma~\ref{second}.
Henceforth $r_0=0$, $\tau=2^{-10B}$ and $\lambda\le 2^{2b}$.

By Lemma~\ref{second}, for $0\le Q(y,\ell,s)\le2$,
\begin{equation}\label{eq:tiltvar}
        \E Q(R')^2\le\E Q(1+\tau b_s)+2\tau^2\lambda+O(\delta).
\end{equation}
Indeed $R'=U+\tau b_s\sqrt a$ and we may use the first
bound of the lemma also for signed weights by subtraction.

Call a row light if $v<1/2$ and typical if $1/2\le v\le2$.
Write $\mathcal A,\mathcal B$ for these two events. On
typical rows use~\eqref{eq:roundpoly} with
$\sigma=\sqrt\lambda\,v$ and $z=a+\sqrt a\,R'$.
The count $Z'=p_sW+\sqrt a\,U$ is integral, even on the
excluded cells where all three variables are zero. Thus
\[
 \E\operatorname{dist}(z,\mathbb Z)
 \le\E|p_s W-(1+\tau b_s)a|=O(\lambda\delta)
\]
by~\eqref{eq:tiltref}. Put $\xi=1/(64(1+4\sqrt\lambda))$.
As $(|z-a|-\sigma)^2=a(|R'|-\sqrt v)^2$, we have
\[
 2\sqrt v\,|R'|\le v+(R')^2-\xi b_s P(z)/a
                         +\operatorname{dist}(z,\mathbb Z)/a .
\]
On light rows use $(4/3)v+(3/4)(R')^2$, and elsewhere
$v+(R')^2$, as upper bounds.

After expansion the coefficient of $(R')^2$ is
$Q=1-\ind_{\mathcal A}/4-\xi\ind_{\mathcal B}b_s$.
Apply~\eqref{eq:tiltvar}. In $P(z)$ the constant term
in powers of $z-a$ averages to zero against $b_s$.
The linear term contributes
\[
 -\xi\,\E\ind_{\mathcal B} b_s(c_++c_-)
               (U/\sqrt a+\tau b_s)
  =-\xi\tau\,\E\ind_{\mathcal B}(c_++c_-)+O(\delta)
\]
by the first estimate of Lemma~\ref{second} and $a\ge\lambda/2\ge1/4$
on these rows. Thus
\[
 2\E\sqrt v\,|R'|
    \le 2+2\tau^2\lambda+O(\delta)
         -\Pr(\mathcal A)/12-\xi\tau\Pr(\mathcal B)/2 .
\]
Indeed $v/3-1/4\le-1/12$ on light rows and
$1+c_++c_-\ge1/2$ on typical rows. Their combined mass is
at least $1/2$ since $\E v=1$. By the parameter choices
$(\tau^2\lambda+\delta\sqrt\lambda+t/L)/(\xi\tau)
\le 2^{-7B+O(1)}$.
This pays for all errors in~\eqref{distance}, including
the factor $(1+1/L)^{t/2}=1+O(t/L)$ in $1/\sqrt\lambda$.
Interchanging the inputs gives the other disclosure bound.
This proves Theorems~\ref{thm:changes} and~\ref{thm:round}.

\section{One dense input}\label{sec:dense}

Suppose the disclosed summand has entropy rate above one half
by a fixed amount. Averaging over it gives the last bit even at
logarithmic hidden entropy. A projection of the field inverse
supplies the seed. For changed evaluations we sum shifted
inverses before projecting.

Suppose each level indicator of the observation is a linear
combination of real products $a(X)b(Y)$ with $|a|,|b|\le1$.
The sum of absolute coefficients must be at most $2^w$. Ordinary real rank at
most $2^w$ suffices. Indeed choose a basis of columns on which
a maximal absolute minor of full rank is attained. Every
other column has coefficients of magnitude at most one by
Cramer's rule. Even when its rank is large, the equality test for two separate
functions admits $w=1$. Its
indicator is an average of products of characters, and for
its complement we add the constant one and negate that average.

\begin{theorem}\label{thm:dense}
Fix $0<\gamma<1/2$. Suppose
\[
        k_1\le n/2,\qquad k_2\ge(1/2+\gamma)n .
\]
In the sum problem the following hold with $Y$ disclosed.
The observation bound may hold separately on each part of
any partition of the second input space into at most
$2^{\gamma n/4}$ parts.
\begin{enumerate}
\item For $2b\ge2$ integral and
$k_1\ge C_\gamma(\Lambda+b+u+w)$, the optimal length is
$k_1-u-2b+2$. Even a map given the inputs separately cannot
do better.
\item The error bounds of Theorem~\ref{thm:error}, including the
$5\cdot 2^{-H}$ alternative, hold if
\[
 k_1\ge C_\gamma\left(H^2(\Lambda+r+u)+Hw\right).
\]
\item With $t\ge1$ changes put $N=t+1$. The length,
optimality and rounding conclusions of
Theorems~\ref{thm:changes} and~\ref{thm:round} hold for
$k_0=k_1$ if
\[
 k_1\ge C_{\gamma,D}\left(N^2\lceil\log(2N)\rceil
              (\Lambda+b+u)+Nw\right).
\]
Here the first maps $f_i$ are arbitrary. On each part of
the same partition, the maps $g_i$ must be rational of degree at
most $D$, for any fixed $D\ge1$.
\end{enumerate}
All constructions are explicit.
\end{theorem}

Rationality is in the field representation below and requires
no pole on the part. This includes translations, constants
and choices between them depending on the part. The extractor
does not know the partition. In particular $Y$ can select
any of $2^{\lfloor\gamma n/4\rfloor}$ arbitrary $u$-bit observations
of $X$ at $w=0$. For fixed $t,D$ and $w=0$ we
need only $O_{\gamma,t,D}(\log(2n)+b+u)$ bits in the hidden
source even in the third assertion.

The asymmetric entropy range has precedents in the Paley
extractor over odd fields and the two-source extractor of
Raz~\cite[Theorem~1]{raz}. See~\cite[Introduction]{cl} for the connection
to Karatsuba's character sum estimate. We use the high moment
argument over a binary field. The point we need for the cell
comparison is that a pole survives even in the presence of
several other evaluations. For a more general character sum estimate
see Fu and Wan~\cite[Theorem~4.6]{fu-wan}.

\begin{proof}

\proofstep{Bounding a character sum}
Here is the special case of the Weil bound we need, with
a proof by Stepanov's method. Write $Q=2^{\nu}$ and let
$f\in\F_Q(X)$ have degree $j\ge1$ and a simple pole in $\F_Q$. Then
\begin{equation}\label{eq:densesum}
 \left|\sum_{z\in\F_Q}(-1)^{\operatorname{Tr} f(z)}\right|
                  \le 86j\,2^{\lfloor\nu/2\rfloor}.
\end{equation}
At the poles allow arbitrary complex values of modulus at most one.
Translate a simple pole to zero and write $f=P/W$ in lowest terms. Put
$m=2^{\lfloor\nu/2\rfloor}$, so $m^2\le Q\le 2m^2$.
We may suppose $m\ge8$ and $4j\le m$, since otherwise
$Q\le16jm$.

Fix a trace value $c\in\F_2$ and put $H=Q/2$. In this proof
$a$ runs over powers of two starting with one.
The polynomial
\[
 V=W^H\left(c+\sum_{a\le H}(P/W)^a\right)
\]
vanishes at the nonpoles of trace $c$, but $V(0)=P(0)^H\ne0$.
With $D=WW^Q$ and $E=\nobreak PW^Q-\nobreak P^QW$, Frobenius gives
\[
                 W^{QH}V-W^H V^Q=\sum_{a\le H} E^aD^{H-a}.
\]
In particular $X^Q-X$ divides $E$.

Write $\mathcal P(A,B)$ for the span of $X^{i+Ql}$,
$0\le i<A$, $0\le l<B$. Take $A=Q/4$, $B=m/2+20j$.
Choose $U_0,U_1\in\mathcal P(A,B)$, not both zero, so that
\[
          D^m U_0+\sum_{a<m} E^a D^{m-a} U_1
                            =(X^Q-X)^m U_2 .
\]
Indeed put $A'=A+mj\le Q/2$ and $B'=B+mj$.
Allow $U_2\in\mathcal P(A'-m,B'-m)$. Since $(X^Q-X)^m=X^{Qm}-X^m$,
each monomial on the right shifts either $l$ or $i$ by $m$.
Both sides lie in $\mathcal P(A',B')$. The excess of unknowns over equations is
\[
  2AB+(A'-m)(B'-m)-A'B'
       =10Qj+m^2/2-20mj-2m^2j>0 .
\]
A solution supported on $U_2$ alone would be zero.

Now $W^H U_0+V U_1$ is nonzero. The orders at zero of
its nonzero terms lie modulo $Q$ in the disjoint intervals
$[H,H+A)$ and $[0,A)$, since $W$ has a simple zero there.
At every nonpole of trace $c$ it vanishes to order at least
$m$. Indeed multiply the auxiliary identity by $D^{H-m}$
and restore the terms $a\ge m$, all divisible by $(X^Q-X)^m$.
The resulting left side is
\[
                W^{QH}(W^H U_0+V U_1)-W^H V^Q U_1 .
\]
At the point in question $W$ is a unit and $V^Q$ has order
at least $Q$. The number of nonpoles of either trace is
therefore at most $(A+QB+Hj)/m\le Q/2+42mj$.
If there are $s\le j$ poles, the two counts sum to $Q-s$,
so their difference has magnitude at most $84mj+s$.
The poles contribute at most another $s$, giving
$84mj+2s\le86mj$. Equality in the triangle bound is attained
by assigning every pole the sign of the nonpole sum, with
either sign allowed if that sum vanishes.

\proofstep{Using one seed on several translates}
Use $\nu$ least of the form $2^a3^b\ge n$ with
$1\le a\le A_\gamma$ and $b\ge0$. For large $n$ this gives
$\nu\le(1+\gamma/4)n$ by choosing $A_\gamma$ large enough.
Indeed a finite initial segment of the multiples of
$\log_3 2$ meets every interval of length $\log_3(1+\gamma/4)$
modulo one. Begin with the admissible field of degree $2\cdot3^b$,
writing $\alpha$ for the defining root. The element
$c=\alpha^{3^b}$ has order three and absolute trace one since
$3^b$ is odd. Adjoin a root $T$ of $T^2+T+c$ and use $cT$
as the next constant. It too has absolute trace one, since its
relative trace is $c$. Each step is therefore irreducible.
Only a bounded number of quadratic extensions are needed.
At each step put the constant block before the coefficient
of $T$. Embed the input by padding with high zeros.
All trace characters below
use the absolute trace from this field. The pairing by trace of
a product is nondegenerate, since multiplication by a nonzero
element is bijective and the trace polynomial has degree $Q/2$.

For a projection to $d'$ bits put
\[
             G(z)=\pr_{d'}\sum_{a\in\mathcal P}\frac1{z+a},
                    \qquad 1/0:=0 .
\]
Take $\mathcal P=\{0\}$ in the first two assertions. In the
third take $2N C_D+1$ distinct poles, chosen so every
nonconstant rational function of degree at most $D$ other
than the identity takes at most $C_D$ of these points into
$\mathcal P$.

Put $d=2D+2$, $C_D=(D+2)d^2+D+1$, $m=2N C_D+1$, and
take the least prime $p>m+2D$. By Bertrand's postulate
$p=O_D(m)$. Use
\[
   \mathcal P=\{\alpha^{e_i}:0\le i<m\},\qquad
   e_i=dp\,i+(i^2\bmod p).
\]
The exponents increase strictly. We shall use determinants in
a variable $Z$ of degree at most $d(D+1)e_{m-1}=O_D(N^2)$.
This is below the degree of $\alpha$, which is
$\Omega_\gamma(n)$, by the entropy hypothesis with a sufficiently
large constant. Thus distinctness and nonvanishing persist at
$Z=\alpha$.

For each allowed $a$, successive multiplication by three
finds the first eligible degree. With $\gamma$ fixed, the tower
has bounded height. We multiply by convolution and reduction
in the base field and by the quadratic relations at each
higher level. Repeated squaring evaluates the inverse power
$2^\nu-2$, with value zero at zero. Since $m,p=O_D(n)$,
trial division finds $p$ in polynomial time. For each $i$,
compute $e_i$ by integer arithmetic, form $\alpha^{e_i}$ by
repeated squaring and add the corresponding inverse to a
running sum. The running sum occupies a single field register.
This gives polynomial time for the entire pole sum and the
subsequent binary linear maps.

For a nonidentity map omit its at most $D+1$ fixed points.
Each remaining arrow $i\to u$ gives a row
\[
    (1,x,\ldots,x^D,y,yx,\ldots,yx^D),
    \qquad x=Z^{e_i},\quad y=Z^{e_u}.
\]
For any two columns the difference of the exponents takes
each value on at most $D+2$ rows. Within a block this uses
distinct initial points. Across blocks the difference up
to sign is $e_u-t e_i$, $|t|\le D$. For $t=0$ use the
indegree bound $D$. Otherwise the difference determines
$u-ti$ over the integers, since the remainder terms range
over an interval shorter than $dp$. It also determines
$u^2-ti^2$ modulo $p$. Substitution gives a quadratic in
$i$ with leading coefficient $t(t-1)$, or a nonconstant
linear equation for $t=1$ since $u\ne i$.

With more than $(D+2)d^2$ rows we can now choose a nonzero
minor on the first $k$ columns successively for $k=1,\ldots,d$.
Expand along a new row. At least one cofactor is nonzero,
and each pair of nonzero terms ties in leading degree on at
most $D+2$ rows. Avoid those rows and the ones already chosen.
The highest term then survives. At $k=d$ this contradicts
the rational relation after specialization.

Let $V$ have min-entropy $h\ge C_{\gamma,D}\Lambda$,
independently of $Y$. First work on one part, with $Y$
supported there and of min-entropy $k_2\ge(1/2+\gamma)n$.
Consider $j$ competitors
$F_i(V)+g_i(Y)$, the $F_i$ arbitrary, and let $\mathcal J$
indicate that all differ from $V+Y$. In the third assertion
take $j<2N$. In the first two we allow $j\le H$ and only
$g_i(y)=y$. For masks $\xi_0\ne0,\xi_1,\ldots,\xi_j$
and weights bounded by one we claim
\begin{equation}\label{eq:poltests}
\left|\E a(V)b(Y)\mathcal J
 (-1)^{\xi_0\cdot G(V+Y)+
       \sum_{i=1}^j\xi_i\cdot G(F_i(V)+g_i(Y))}\right|
 \le 2^{-c\gamma h}
\end{equation}
for an absolute $c>0$.

Discard $v$ for which any competitor is identically $v+y$
as a rational function, since the change event then fails
on the part. Each remaining equation has at most $D+1$ solutions on
the part. Dropping the inequality tests costs at most
$j(D+1)2^{-k_2}$.

At every remaining $v$ the exponent is the trace of a
rational function in $y$, apart from $O_D((j+1)|\mathcal P|)$
arguments. For a constant competitor use its assigned
value, even at a pole. At least one simple pole $v+a$ of
the first term survives. Indeed each residue there is the
same nonzero field element by trace duality. A nonconstant
competitor could have a pole there only if
\[
                 F_i(v)+g_i(v+a)\in\mathcal P .
\]
In the first two assertions this is impossible. In the
third the map on $a$ is not the identity and excludes at
most $C_D$ choices. A pole of $g_i$ itself gives a zero
of the reciprocal.

Put $p=2\lceil16n/h\rceil$. By Jensen the $p$th power of
the remaining average in absolute value is bounded by
$2^{\nu-k_2}$ times the $p$th absolute moment of the inner
average over $V$ at a uniform field element $y$. Here we
drop the weight on $Y$ and use the formulas for our part
on the whole field, giving arbitrary values at exceptional
points. Expand on $p$ independent copies of $V$, conjugating
half the weights. If any selected simple pole is absent
from the other $p-1$ lists, the complete sum has absolute
mean $n^{O(1)}2^{-\nu/2}$ by~\eqref{eq:densesum},
including the cost of exceptional arguments.

Otherwise each selected pole belongs to at least one other
list. Here we include all candidate poles before cancellation.
In at least one of the two orders, natural and reverse,
at least $p/2$ selected poles occur in an earlier list. Fix this
order and $p/2$ such positions. Reveal the inputs in order.
At each specified position the input lies in an earlier pole
list translated by an element of $\mathcal P$. There are at
most $p(jD+1)|\mathcal P|^2$ choices. Independence bounds
the total exceptional probability by
\[
  2^{p+1}\big(p(jD+1)|\mathcal P|^2\,2^{-h}\big)^{p/2}
                         \le n^{O(p)}2^{-hp/2}\le2^{-2n}.
\]
Since $\nu\le(1+\gamma/4)n$, after
multiplication by $2^{\nu-k_2}$ the two bounds sum to at
most $2^{-\gamma n/2}$. Taking the root proves~\eqref{eq:poltests}.

Consequently we can replace $G(V+Y)$ by a fresh word on the
unnormalized change event, keeping either input and the
competitors' words. For a test bounded by one, expand in the
$j+1$ output words at each fixed value of the retained input.
Terms with $\xi_0=0$ cancel. The other coefficients are bounded
by one and can go into a separate weight. Intersect also with $l$
observation levels after separate substitutions that leave
$Y$ unchanged. Expanding the products costs at most $2^{lw}$.

For a general $Y$ of the stated entropy discard parts of mass
below $2^{-\gamma n/2}$, of total mass at most $2^{-\gamma n/4}$.
On each remaining part the entropy is at least
$(1/2+\gamma/2)n$. For the same field,
$\nu/2-(1/2+\gamma/2)n\le-3\gamma n/8$, so
the moment bound still gives $2^{-\gamma n/4}$ before
taking the root.
Average the bounds with the original part probabilities. Thus
after decreasing $c$, the total error is at most
\begin{equation}\label{eq:poldense}
                 2^{(j+1)d'+lw-c\gamma h}.
\end{equation}

\proofstep{Recovering the full output}
The width still depends only on the public parameters, even
when choosing the extra bit in the list problem.
For the first assertion use $H=4$, $r=2b-2$. For this and
the second run the sum construction of Section~\ref{sec:cells}
with $G$ above at $d'=d=C_d L$ and $L=128H(\Lambda+u+r)$.
Take $k_1$ in place of $n$ in $R_L$. This suffices because
only the first long word is needed. The seed lengths of the
reads depend on the entropy, once the precision is at least
$\Lambda$. We may assume
\[
 k_1\gg_\gamma Hd+Hw,\qquad
 k_1\gg_\gamma L(1+\log(2+k_1/L))^4 .
\]
The second inequality follows since $k_1/L$ is sufficiently
large. Thus the labels fit and $g$ is an arbitrarily small
fraction of $\gamma k_1$.

In Lemma~\ref{lem:compare} refine each label rectangle by
this partition of $Y$. Discard the rectangles on which
the conditional entropy of $X$ is below $k_1/4$ or that of
$Y$ is below $(1/2+\gamma/2)n$. Their mass is at most
$2^{2g}(2^{-3k_1/4}+2^{-\gamma n/4})\le\eta$. On each
remaining rectangle every other address prescribes a function
of $X$ with unchanged second input. Apply~\eqref{eq:poldense}
at $h=\lfloor k_1/4\rfloor$, with one part, $\gamma/2$, $j<H$ and
$l\le H$. The bound is at most $\eta=2^{-10Hd}$. The
four-moment proof and Section~\ref{sec:deficit} therefore apply
with $q\ge n/2$. The converses in Section~\ref{sec:converse}
use only the first input for the observation.

For the third assertion take $B,J_m,h,e,a_0$ from
Section~\ref{sec:construction}, with $u_0=u$ and $d'=e$.
Now $h\ge k_1/(15N)$ and
$a_0=O(NBJ_m)$. At the stated threshold $a_0+w$
is as small a fraction of $h$ as required. Indeed at the
lower bound for $k_1/B$ coming from the first term alone,
$J_m=O(\log(2N)+\log C_{\gamma,D})$, and
$x/(2+\log(2+x))$ is eventually increasing.
Thus~\eqref{eq:poldense} with $j<2N$, $l\le2$ gives
the required error $2^{-a_0}$. Every substitution in
Sections~\ref{sec:centering} and~\ref{sec:strict} changes
the first input alone before applying a competitor. The
second maps remain the identity or the original $g_i$.
All averages in $Y$ use its original law. For unequal support
sizes only the denominator $K^2$ in the cell mass in
Section~\ref{sec:centering} becomes $K2^{k_2}$, with the same
change in the uniform experiment. For surjectivity both the
affine fiber and the kernel at the end of
Section~\ref{sec:construction} have dimension at least
$3n/4-1$. The same empty-list estimate applies since
$\nu/2-(3n/4-1)\le-3n/16+1$. The converse changes of
Section~\ref{sec:reports} have constant second input.
\end{proof}

\subsection{Hashing the dense input}\label{sec:shifts}

Now keep the input with less entropy and extract the
remaining entropy of the other. In a second moment comparison
the two dense inputs may differ. Linearity puts their difference
in a small set, and we can pay once to specify it.

\begin{theorem}\label{thm:shifts}
Fix $0<\gamma<1/4$. Suppose $k_1\le n/2$,
$k_2\ge(3/4+\gamma)n$, $2b\ge2$ integral and, with
$B=\Lambda+b+u$,
\[
            k_1\ge C_\gamma\big(B(1+\log(2+n/B))+w\big).
\]
The observation bound may hold on the parts of a partition
as in Theorem~\ref{thm:dense}.
Then the following lengths at error $2^{-b}$ are explicit and optimal.
\begin{itemize}
\item For pairs, $k_1+k_2-u-2b+2$.
\item For sums with $X$ disclosed and $n-k_2+u\ge4$,
      $k_2-u-2b+2$.
\end{itemize}
The conclusions also hold if we replace the rate condition
on $Y$ by the following restriction on the source class.
For a fixed integer $\Delta\ge4$ allow all $Y$ whose support $\mathcal Y$ satisfies
\[
     |\mathcal Y+\mathcal Y+\mathcal Y|\le 2^{k_2+\Delta},
  \qquad k_2\ge(1/2+\gamma)n+\Delta.
\]
\end{theorem}

\begin{proof}
For the unrestricted case use $\Delta=\max(4,n-k_2)$,
which gives $k_2\ge(1/2+\gamma)n+\Delta$. The entropy condition
forces $n$ sufficiently large. Work on
flat supports, shrinking $\mathcal Y$ to the actual support.
Use $H=4$, $r=2b-2$, $\lambda=2^r$ and $M=2^{u+r}$
as in Section~\ref{sec:cells}. Here the parameters are
\begin{align*}
 L&=512(\Lambda+u+r),\quad \eps=2^{-L},\quad \delta=2^{-20L},\\
 d&=C_dL(1+\lceil\log(2+n/L)\rceil),\quad
 D_0=2^d,\quad\eta=2^{-40d}
\end{align*}
for a sufficiently large absolute integer $C_d$. We can assume
$d+w$ is as small a fraction of $\gamma k_1$ as needed.
Split $d+u+r$ as evenly as possible into losses $l_1,l_2$
for pairs. For sums put $l_2=d+u+r$.
Use the seed $s$ of length $d$ directly for each linear read
$H^i_s$ of length $k_i-l_i$, at entropy $k_i-u-20L$ and
error $\delta$. These parameters fit Lemma~\ref{lem:shortreads}
since every loss exceeds $u+180L$. Return
\[
      (s,H^1_s X,H^2_s Y)\quad\text{or}\quad(s,H^2_s(X+Y)).
\]
With a fresh uniform name, translate the sum output by $H^2_s X$.
Each read is within $2\delta$ of uniform given the seed,
the other input and the observation. Indeed except on mass
$\delta$ the observation costs at most $u+20L$ bits.
For pairs replace first one read and then the other.
Thus the estimates through~\eqref{eq:flat} and those for the
two good fibers hold without any initial labels. Here and below
we reverse the roles of $X,Y$ in the sum notation of that section.

We may also discard names for which
$|H^2_s\mathcal Y|<2^{k_2-l_2-1}$. Their fraction is at most
$2\delta$ by the read estimate. With these cuts the discarded
cell probability is still at most $80\delta/\eps$ by Markov's
inequality. For each remaining name,
\[
  |(\mathcal Y+\mathcal Y)\cap\ker H^2_s|\le2^{\Delta+l_2+1}.
\]
Indeed translate the set on the left by one representative
per image of $\mathcal Y$. The translates are disjoint and
contained in the triple sum.

As in Section~\ref{sec:strict} use a tilted name. Put
$\tau=2^{-10B}$ and $b_s=(-1)^{s_1}$. On $2d$ fresh
uniform bits, resetting the first bit as before gives the
name $s$ probability $p_s=(1+\tau b_s)2^{-d}$. Use the
following raw bits for the reset rule. For sums take the
$2d$-bit reciprocal seed on $X+Y$. For pairs use the field
above with degree chosen for $n+1$ in place of $n$. Take $c$ to be
the unit vector in the first padding coordinate and use
\[
              \pr_{2d}\sum_{a\in\mathcal P}\frac1{Y+a(X+c)} .
\]
Take $C_1+1$ nonzero points of the pole construction for
degree one, where $C_1$ is its incidence bound.

We claim that for $j=1,2$, for any $|\omega(T,i,s)|\le1$,
\begin{equation}\label{eq:weightedtwo}
 \big|\E\ind_{\mathcal G} \omega(T,i,s)
       \big((Z)_j-((1+\tau b_s)\mu)^j\big)\big|\le 4\eps .
\end{equation}
Use the address argument of Lemma~\ref{lem:compare}.
At the second moment the other pair is $(f(X),Y')$,
where $Y'$ is determined by $Y$ alone at fixed address and
name, and $f$ is the identity for sums. On each side use
the original coordinate if its address is invalid and keep
the rejection flag. Partition $Y$ by $Y'+Y=\Delta'$ and
the observation parts of $Y,Y'$. There are at most
$2^{\Delta+l_2+1+\gamma n/2}$ classes. Those leaving less than
$(1/2+\gamma/4)n$ bits have total mass at most
$2^{l_2+1-\gamma n/4}$. The first input is unchanged in law.

On a retained part exclude the identical pair by a test
of $X$ alone. In the sum calculation the two reciprocal poles
are then distinct. For pairs a pole of the first term at $x$
can occur in the other only if
\[
              a\longmapsto\frac{a(x+c)+\Delta'}{f(x)+c}
\]
sends its index back into $\mathcal P$. This affine map
is not the identity, so at least one simple pole survives.
A given pole determines $x$ up to $|\mathcal P|$ choices,
since $a\ne0$. Use the two orders of revelation
in~\eqref{eq:poltests}, also for the first moment with no other
point. The retained entropy suffices since
$\nu/2-(1/2+\gamma/4)n\le-\gamma n/8+O(1)$. Expanding the observation indicators after the
separate substitutions costs at most $2^{2w}$. Fourier
expansion in the two raw seeds gives comparison cost at most
$2^{4d+2w-c'\gamma k_1}$ for some absolute $c'>0$. This
and twice the discarded mass fit $\eta$. The proof of
Lemma~\ref{lem:compare} now gives~\eqref{eq:weightedtwo},
since replacing $1/D_0$ by $p_s$ costs a factor at most
four in the repetition and mean estimates.

Put $y=Z-\mu$ and $\sigma=\sqrt\lambda$. In expectations
over good cells we may therefore replace
\[
 y\ \text{ by }\ \tau b_s\mu,\qquad
 y^2\ \text{ by }\ (1+\tau b_s)\mu+\tau^2\mu^2
\]
against any such weight, with error $O(M\eps)$.
For the polynomial of~\eqref{eq:roundpoly} at $a=\mu$,
use balanced signs over all names after making the replacement.
Omitting the cuts on the replacement side costs
$O(M^2\delta/\eps)$. Thus
\[
 \E\ind_{\mathcal G} b_s P(Z)
       =\tau\,\E(1+c_++c_-)\mu+O(M\eps)
       \ge \tau\lambda/3 .
\]
Since $Z$ is integral,
$\E\ind_{\mathcal G}(|y|-\sigma)^2\gg \tau\lambda/(1+\sigma)$.
For the upper bound on the expected shortfall, use the identity
\[
    4\sigma(-y)_+=\sigma^2-2\sigma y+y^2-(|y|-\sigma)^2 .
\]
The saving dominates $\tau^2 M^2+O(M\eps)$ as well as
$O(\sigma M\delta/\eps)$ from discarded cells, since
$M\le 2^{2B}$ and $L\ge256 B$. This proves the required
bound $1/(2\sigma)$ in~\eqref{eq:cell}.

For optimality let $Y$ range over flat sources inside a fixed
subspace of dimension $\min(n,k_2+4)$. They meet the triple
sum bound. Apply Section~\ref{sec:converse} in these ambient
dimensions, observing $X$ alone for pairs and $Y$ alone for
sums. In the sampling argument only the population size on
the dense side changes, and $q$ is still at least four.
\end{proof}

\section{The limiting error with changed evaluations}\label{sec:curve}

The loss from leaving holes in the alphabet is immediate.
The gain depends on how many distinct lists the observer can
produce. We now optimize these two effects at fixed list length.
The additional entropy hypothesis is used only for the explicit
upper bound. Even the converse allows the map to choose its image.

For $t\ge1$ changes and output length $l$, use $K=2^{k_0}$, $J_0=2^{u_0}$,
$L=2^l$ as in Section~\ref{sec:reports}. For $0<\theta\le1$ put
\[
 D_\theta(z)=\E(\theta z-P_z)_+,\qquad
 B_\theta(a)=\sup\{\E D_\theta(Z):Z\ge0,\ \E Z\le a\},
\]
where $P_z$ is Poisson of mean $z$ and $Z$ has finite range.
Thus $B_\theta$ is the least nondecreasing concave majorant of
$D_\theta$. Two values of $Z$ suffice, by linear optimization
on each finite support with just two constraints, including
normalization. We have $D_\theta(z)\le\min\{\theta z,\sqrt z/2\}$
by comparison with $D_1$. In particular $B_\theta$ is continuous
at every positive argument. Also
$|B_\theta(a)-B_{\theta'}(a)|\le a|\theta-\theta'|$.

\begin{theorem}\label{thm:curve}
In either problem of Theorem~\ref{thm:changes}, put
$P=20+\lceil\log(4n)\rceil+u_0+\rho$ and $Q=\rho+\Lambda^2$.
Let $n$ tend to infinity with $t$ and the integer
$k_0-u_0-(t+1)l=\log\lambda$ fixed, where $\lambda=K/(J_0 L^{t+1})$.
If $k_0\le n$ and
\[
                   \frac{k_0}{P^5 Q^4(\log P)^5}\longrightarrow\infty ,
\]
the minimum worst error at length $l$ is
\[
  \inf_{0<\theta\le1} V(\theta)+o(1),\qquad
  V(\theta)=1-\theta+\frac{B_\theta(\mu)}{\mu},
                \qquad \mu=\lambda\theta^{-(t+1)} .
\]
One explicit algorithm attains this bound.
\end{theorem}

For $l=m+1$ in Theorem~\ref{thm:round} use
$\lambda=2^{2b-3-q}$. At fixed $b,t,q$ a strict comparison of
the infimum with $2^{-b}$ therefore decides the last bit for
all sufficiently large parameters in this range. A limit equal
to the target would not decide it.

\subsection*{Why a concave majorant appears}
Use the proof of Lemma~\ref{labels} with image fraction
$\theta=M/L$ and $J=J_0M^t$. Pass to a subsequence on which
$\theta$ converges. A zero limit gives error tending to one.
Otherwise $\mu=K/(JM)$ tends to a positive constant and
$J,M\to\infty$. This part needs only $l\to\infty$.
Assign the labels independently to the $K$ points with
probabilities $\alpha_j$. The missing letters contribute
$1-\theta$. On the remaining $M$ letters count deficits.
Replacing the random label sizes by $K\alpha_j$ costs at most
$\sqrt{J/K}$ in expected distance. Reserve one label and omit
its nonnegative deficits. Exactly as in Lemma~\ref{labels},
the Bernoulli to Poisson comparison followed by convexity in the
mean gives the additional lower bound
\[
 \frac1{J\mu}\sum_{j\ \mathrm{unreserved}} D_\theta(J\mu\alpha_j)
            -\tfrac12\sum_{j\ \mathrm{unreserved}}\alpha_j^2 .
\]
For any fixed two-point law of mean strictly below the limiting
$\mu$, give the unreserved labels the two values of
$J\mu\alpha_j$ in the prescribed proportions, rounding the
multiplicities down and setting unused values to zero.
Assign all leftover probability to the reserved label.
The squares sum to $o(1)$ and the cost of markers is at most
$t2^{-n}$. Taking the supremum proves the lower bound by continuity.

\subsection{A second color}
We use the algorithm on the domain $1\le k_0,l\le n$ and
$t,P\le n$. These bounds hold eventually, since $t$ is fixed,
$P=o(k_0)$ and $(t+1)l=k_0-u_0-\log\lambda\sim k_0$.

As in Section~\ref{sec:construction}, embed pairs as sums,
work on two $K$-point supports, and retain $Y$. We keep $P$ at
its original value. Put
\[
 d=C_1P(1+\lceil\log k_0\rceil),\qquad \delta=2^{-P},
\]
with $C_1$ a sufficiently large integer. Choose the largest
integer $e\ge1$ for which, writing $E=2^e$ and $w=E^{4(t+1)}$,
\[
          w\le P,\qquad w^{17}d^5Q^4\le k_0 .
\]
Then $w\to\infty$. Indeed $\Lambda\le P$ gives $Q\le 2P^2$.
The function $x/(2+\log x)^5$ is eventually increasing. Evaluated
at $x=A P^5Q^4(\log P)^5$ it is at least $cA P^5Q^4$ for each
fixed $A>0$ and sufficiently large $P$, with $c$ absolute.
Use $1+\lceil\log k_0\rceil\le 2+\log k_0$ and let $A$ grow. For now fix
$\theta=i/E$, $1\le i\le E$. Write
\[
 D=\theta 2^d,\qquad C=2^{l-d-e},\qquad M_0=DC,\qquad M=E M_0 .
\]
All lengths fit since $l\asymp_t k_0$.
On a sum $z$ return
\begin{equation}\label{eq:color}
                 (S(z),H_{S(z)}(z),T(z)).
\end{equation}
The name $S$ is a $2d$-bit short seed reduced modulo $D$.
With a fresh seed its probabilities $p_s$ are at most $2/D$
and within $2^{-d}$ of uniform in variation distance.
Use the linear read $H_s$ of Lemma~\ref{lem:shortreads}
with $d$ seed bits at entropy $l-2e-P$, at most
$\log(\delta M_0)$. Use precision $P$ and output length $l-d-e$.
The seed length $O(P(1+\log k_0))$ fits, and $d-e-P\ge8P$.
Restriction to the $D$ names costs a factor $1/\theta$ in error.
The last $e$ bits $T$ give a second color. Its purpose is to
distribute the points in each first-answer cell as independent
balls in a bounded group of bins. The group size will grow with $P$.

Use the logarithmic construction of Theorem~\ref{thm:seed}
twice, with parameters as follows. Write $B_1=wdQ^2$.
\begin{center}
\HouseTableSize
\begin{tabular}{@{}lcccc@{}}
\toprule
Seed & Entropy & Error & Changes & Rank parameter\\
\midrule
$S$ & $h_1=wB_1$ & $\eta_1=2^{-wd}$ & $2t+1$ & $Q\lceil\log(2w)\rceil$\\
$T$ & $h_2=w^{16}d^5 Q^4$ & $\eta_2=2^{-w^2d}$ & $(w+2)(t+1)$ & $wdB_1\lceil\log(2w)\rceil$\\
\bottomrule
\end{tabular}
\end{center}
For $S$ the logarithmic bound of Theorem~\ref{thm:seed} costs
$O_t(B_1\log^2(2w))$. For $T$ the precision costs $O(w^2d)$,
the changes $O_t(w^4\log(2w))$ and the rank factor
$O(w^4d^4Q^4\log^2(2w))$. Their product is
$O_t(w^{10}d^5Q^4\log^3(2w))$.
Both fit as $w\to\infty$, and $h_2\le k_0/w=o(k_0)$.
For fixed $t,\lambda$ the length and entropy conditions thus
hold eventually. For the last entry in the $T$ row amplify
from error $1/3$ to $1/16$ at constant cost, absorbed by
$\lceil\log(2w)\rceil$. We specify the precision for $S$ below.
If no such $e$ exists or a construction parameter is out of
range, return the $l$-bit word $0^l$.

\subsection*{Tests retained by the second seed}
We need the conjunction of $2^{O_t(d)}$ tests, each a Boolean
combination of $O_t(1)$ atomic tests. The atoms are separate
conditions, observation levels, equalities of separate sums
and prescribed $S$ values. Arbitrary separate substitutions
are allowed. We claim that the sign of the conjunction fits
the last entry of the table.

Recall two rules for pointwise predictions.
An OR of $N$ exact bits of log rank $v$ has a predictor of
log rank $O(a(v+a))$ at error $1/10$, $a=\lceil\log(2N)\rceil$.
At each rate $2^{-j}$, $0\le j\le a$, take a sufficiently large constant number of
independent samples of the indices at that rate. Form the
product of one minus the sum of the sampled bits over all trials,
then subtract the product from one. With $r>0$ true bits,
at rate $2^{-\lceil\log r\rceil}$ the chance of selecting exactly
one is at least $1/8$ per trial. The rank estimate follows by addition
and entrywise multiplication. Complements give the AND rule.
If the inputs are themselves predictions, use fresh sampling
coins and add the probability that any input is wrong. The rank
bound holds for every realization, even on an error.
To improve constant error below $1/2$ to $2^{-q}$, use $O(q)$
independent trials and multilinear majority. Its log rank is
$O(q(v+1))$ for trial log rank $v$. Once a majority equals the
correct bit, the polynomial equals that bit regardless of all
other complex values, by multilinear interpolation with those
coordinates fixed.

For a row in Section~\ref{sec:selector} first exchange the two
bundles of length $O(\Lambda^2)$. On each resulting rectangle
the shifts are fixed and every hit has log rank $O(\Lambda)$,
by exchanging the column labels. The OR rule now tests emptiness
at constant error with log rank $O(\Lambda^2)$, even after
summing over rectangles, since each entry uses just one.
Predict all row bits together by amplifying each at
log rank $O(\Lambda^3)$ so the probability of any error is
below $1/10$. A prescribed increasing list consists of the first
requested empty rows exactly when they are empty and every skipped
row through the last is nonempty. The AND rule gives log rank
$O(\Lambda^4)$ for this event at error $1/5$, allowing
$1/10$ for the row predictions and $1/10$ for the AND. This is a pointwise
calculation, with no distributional hypothesis.

For a fixed index in~\eqref{eq:precise-map}, a level indicator
of the resulting $S$ has ordinary log rank $O_t(h_1)$.
Indeed the two parties can exchange the two projections and then
the two checksum values at the resulting common point. Each
possible transcript specifies a rectangle. Start with the
indicator for the fallback index. For each possible list add
the difference from this indicator at its own index, multiplied
by the list event. A list encoded by the fallback index would
contribute zero. Each row index uses $a$ bits and the list
has $s/a$ indices. The index length in Section~\ref{sec:cover} is linear in
the sum of the logarithmic input length, the precision
and the output length. Thus $s=O_t(wd)$ and there are at
most $2^{O_t(wd)}$ lists.
Amplify each list event to error $2^{-C_twd}$ and sum. Thus
a prescribed $S$ value at error $2^{-C'_t d}$ costs
\[
                O_t(h_1+wd\Lambda^4)=O_t(w B_1)
\]
in log rank for any fixed $C'_t$, by increasing $C_t$.
Observation levels cost $O_t(d(\rho+1))$ by
Section~\ref{sec:obsprod} since $d\ge u_0+4$,
and equality costs $O_t(d)$ by a random linear hash.
Take $C'_t$ large enough for joint agreement on all atoms.
The outer AND rule gives log rank $O_t(dwB_1)$, as claimed.
We can use an indicator as a weight by averaging its sign with
the constant one.

\subsection*{Replacing the first seed in the presence of the second}
Take independent $V,Y$ of min-entropy at least $h=\lfloor l/4\rfloor$.
On the event that all other first arguments differ from $V+Y$,
one may replace $S(V+Y)$ by an independent name of law $p$,
retaining $Y$, up to $2t+1$ other $S$ values and up to $2t$
other $T$ values at separate changes. Allow a separate weight of
$V$ and a test of the retained data and the name, both
of magnitude at most one. Also allow $O_t(1)$ equality decisions
and observation levels as above. The unnormalized expectation
changes by at most
\[
                \eta_* = O_t(E^{2t}\eta_1+D^{2t+2}\eta_2).
\]

To see this, on either side separately peel the fibers of the
maps used for the $T$ arguments until on each piece every such
map is constant or has min-entropy at least $h_2$. At each node
first discard the remainder if its mass is below $\eta_1$
times the original node mass. Otherwise peel an atom of
relative mass above $2^{-h_2}$ in the remainder, if one exists
for an unfixed map. Recurse on the peeled part with that map
fixed and repeat the mass check before peeling again.
The depth is at most $2t$, the discarded mass is $O_t(\eta_1)$,
and every retained piece has mass at least
$\eta_1(\eta_1 2^{-h_2})^{2t}$. Thus $h_1$ bits of entropy remain.

On each product of pieces split by the equality pattern of the
$T$ arguments and take one representative per class, choosing a
representative with a constant endpoint whenever possible.
Its answer then depends on one side alone. Replace all other
representatives successively by fresh uniform words, one per
class. For an argument $f(V)+g(Y)$ apply the second seed theorem
to $f(V),g(Y)$, lifting each back to the original input by a
random function sampled from the conditional laws on its fibers.
For fixed lifts, retain every other unreplaced representative,
including the one-sided ones. Each is a separate change, and
the pattern ensures that its argument differs from the one
being replaced. The disclosed side recovers $Y$. Fix the fresh
words already drawn. Prescribe all remaining $S$ values, at
most $D^{2t+2}$ choices. Their level tests, the exclusion
of equal first arguments, the pattern, the additional equality
decisions and the observations form the conjunction just bounded. The remaining
test uses only the retained data and the word being replaced.

Now prescribe the values of the remaining one-sided answers on
the first side, at cost at most $E^{2t}$, and apply the first
seed theorem. Expand the remaining $O_t(1)$ observation and equality
indicators as averages of one and their signs. Four-bit linear
hashing covers the equality tests. Either sign of a hashed
equality has at most $16$ distinct rows, and unequal labels
collide with probability $1/16$. Combine each product of $p$
signs into one by Section~\ref{sec:obsprod} at precision
$z=\max(1,p)(u_0+4)$. Its log rank is $O_t((\rho+1)z)$.
For fixed $t$ we eventually have $z\le d$ and the rank
parameter fits the first seed, since $w\to\infty$.
Undo the replacements in reverse order with the first name fresh,
retaining the other representatives as before.
This proves the comparison without assuming independence of
the two maps.

\subsection{One partition for both comparisons}
Translate the hashes as in Section~\ref{sec:centering}, keeping
$Y$. Call $(S,H_S(X))$ the first answer. Write $j$ for the
observation and the list of markers or changed first answers,
and $\beta$ for the reported colors at unmarked positions.
The hash constraints alone specify a set $A_j$ of first inputs,
independently of $y$. Thus, with $Z_*=J_0(1+D)^t$,
\[
                        \sum_j |A_j|=K Z_* .
\]
Indeed, for each $x$, choose an observation and at every position
either a marker or a name. The translated hashes are then forced.

For each $j,s,c$ list the candidates $x\in A_j$ with $H_s(x)=c$.
If there are $a$ candidates use $1+\lfloor a/R\rfloor$ blocks
of $R=2^{(2t+6)d}$ slots, allowing empty slots. This one partition
will suffice to center the first answer and to distribute the
last color. The total number $A$ of blocks satisfies
\[
 J_0M_0^{t+1}\le A\le J_0(1+M_0)^tM_0+K Z_*D/R
                   =(1+o(1))J_0M_0^{t+1},
\]
since $K=\mu J_0M^{t+1}$, $\mu\le\lambda E^{t+1}$ and $u_0\le d$.
For fixed $j,s$ there are between $C$ and $C+K/R\le K$ blocks.
At any one slot the map from blocks to candidates is injective
where defined. Extend it to an injection on all these blocks,
keeping a separate validity bit. A uniform block therefore gives
a first input of min-entropy at least $\log C\ge\lfloor l/4\rfloor$,
and every other slot is a function of that input.

\subsection*{Centering the counts}
Compare the first answer to one with a fresh name of law $p$
and the corresponding hash at the same input, keeping $Y,j,\beta$.
At fixed $y,j,\beta$, use the linear read on the subset specified
by these data. Sets smaller than $\delta M_0$ have total mass
at most $\delta M_0 E^tJ_0(1+M_0)^t/K=o(1)$. Thus the answer
with a fresh name is within $o(1)$ of uniform on its $M_0$
possibilities, in average distance.

To compare names, keep the block as well. The difference of
counts in a block at $j,s,c,\beta$ is
\[
  U=\sum_{x\ \mathrm{in\ the\ block}}
      \ind_{\{j,\beta\ \mathrm{at}\ x,y\}}
         (\ind_{\{S(x+y)=s\}}-p_s).
\]
Sum $U^2$ over blocks and reported colors and average over $Y$.
For each second point, at most $t+1$ first points have honest
argument equal to the second honest argument or one of its
unmarked changed arguments. Charge each such product the absolute
value of the second summand. Their sum is at most $2(t+1)K$,
since each point has just one label at fixed $y$ and summing the
absolute centered indicators over $s$ costs at most two.

For every other ordered pair of slots use the uniform block at
fixed $j,s$, with the first slot as input. Reject empty slots
and the crossings just counted. The first argument differs from
all retained arguments, including its own unmarked changes.
Retain the second name, the reported names and colors at both
slots, and the label and equality tests. The preceding comparison
replaces the first name at cost at most $2\eta_*$, by expanding
the second centered factor. Its fresh contribution is zero. Thus
\[
             \E_Y\sum U^2\le 2(t+1)K+2R^2 E^t A\eta_*=O_t(K).
\]
Cauchy--Schwarz gives distance $O_t(\sqrt{E^t A/K})=o(1)$,
since $E^t A/K\sim1/(E\mu)$ and $\mu\ge\lambda$. Forget the block.

\subsection{Distributing the color}
At fixed $y,j,\beta$ let $n_*$ count the points with
these data. Each of the $L$ target letters has threshold $n_*/L$.
The $L-M$ unused letters cost $1-\theta$ after normalization.
Among the others, charge all letters with name equal to an
unmarked reported name their full threshold, at cost at most
$t/D$. For every remaining first answer $s,c$ with count $n_{sc}$,
replace each color threshold by $\theta n_{sc}/E$. The total
change is $o(1)$ by the first-answer comparison. Split both
counts and thresholds over the blocks. Subadditivity of the
positive part gives an upper bound.

\subsection*{Sampling a group}
In a block call a candidate active if its label is $j$ and its
name is $s$, with no color test. If there are $a$ active points,
order the slots uniformly at random and take the first
$\min(a,w)$ active points with weight
\[
                     1+\frac{a-\min(a,w)}w .
\]
By symmetry every active point has expected weight one.
Convexity therefore bounds the block deficit by the expected
weighted group deficit. At fixed $y$ the total weight is at most
$A+K/w$, since a point is active in just one block.

Fix the order. Split the weight into one and $1/w$ for each
active outsider. A group and optional outsider give a test of
prescribed or forbidden activations. Require the listed members,
forbid other activations before the last selected member (everywhere
if the group is short). Only a full group can have an outsider.
If one is specified, it follows the last member and must be active.
There are at most $(R+1)^{w+1}$ specifications, using padded
addresses. Each test is a conjunction of at most $R$ Boolean
combinations of the atoms counted above.

\subsection*{Adding a Poisson increment}
Fix $\beta$ and an honest color $i$. For group members with
reported colors $\beta$, write $N$ for their number and $N_i$
for the number of honest colors equal to $i$. We must bound
$(\theta N/E-N_i)_+$. No honest argument in the group occurs
among any of its unmarked reports, since their names differ.
The honest arguments are distinct.

Replace the honest hits successively by independent Poisson
increments of mean $1/E$, doing so only at a member with reports
$\beta$. To see the cost put $\phi(a,z)=\E(a-P_z)_+$. Its derivative
in $z$ is $\phi(a-1,z)-\phi(a,z)\in[-1,0]$, and differentiating
again shows convexity. With $z$ the accumulated Poisson mean and
$a$ the threshold less the other unreplaced hits, the excess of
the old shortfall over the new one is therefore at most
\[
 \left(\ind_{\{T=i\}}-1/E\right)
                  \big(\phi(a-1,z)-\phi(a,z)\big).
\]
Multiply this by the report test at the current member.
The bounded coefficient uses only the retained data. Use the
uniform block again, with that member's slot as input. The
second seed theorem retains all reports and the other honest
colors, and pays for the activation test. A fresh color gives
zero. Including all steps, specifications, blocks and colors,
the normalized error is at most
\[
           2w(R+1)^{w+1}E^{t+1} A\eta_2/K=o(1).
\]
Here $w\log(R+1)=O_t(wd)$ whereas $-\log\eta_2=w^2d$.

The resulting sum over $i$ is $E D_\theta(N/E)$. For any
majorant $D_\theta(z)\le a+cz$ with $a,c\ge0$, the normalized
error including the missing letters is at most
\[
           1-\theta+c+E^{t+1}(A/K+1/w)a+o(1).
\]
Indeed the weighted sum of $N$ over groups and reported colors
is at most $K$ in expectation. The coefficient of $a$ is
$(1+o(1))/\mu$, uniformly on the grid, since
$\mu E^{t+1}/w=o(1)$. The same proof works for the other disclosure.

\subsection*{Choosing the alphabet}
For each $\theta=i/E$ try slopes $j/E$, $0\le j\le E$.
Take the least integer $m\in[0,E^3]$ for which
\[
 \E\big[(\theta z-P_z)_+\mid P_z\le E^6\big]
                    \le m/E+(j/E)z
 \quad (z=r/E,\ 0\le r\le E^3,\ r\text{ integral}).
\]
These tests use integer weights $(E^6)!\,r^k E^{E^6-k}/k!$
for $0\le k\le E^6$. On the discarded tail the deficit is zero,
since $z\le E^2$. Thus conditioning increases the mean deficit
by at most $z\,\Pr(P_z>E^6)\le z^2/E^6\le 1/E$.
The line with intercept $a=(m+1)/E$ and slope $c=(j+1)/E$
majorizes $D_\theta$ everywhere. Up to $E^2$ round $z$ down,
using $D_\theta(z+h)\le D_\theta(z)+h$ by Poisson addition.
Above $E^2$ use $\sqrt z/2\le z/E$.

Minimize $1-\theta+c+a/\mu$, breaking ties by grid order.
To compare with any $\theta_*\ge 1/E$, put
$\mu_*=\lambda\theta_*^{-(t+1)}$ and take a supporting line
for $B_{\theta_*}$ at $\mu_*$. It has nonnegative intercept
and slope in $[0,1]$, since $B_{\theta_*}$ is nondecreasing,
vanishes at zero and lies below the identity. Round $\theta_*$
down, the slope up, and the intercept up after adding $1/E$.
This passes the tests, using the trivial intercept $E^2$
if smaller. Since $\mu\ge\mu_*$, the minimum is at most
$V(\theta_*)+3/E+3/(E\lambda)$. For $\theta_*<1/E$ take
$i=j=1$. The tests pass with $m=0$ since the deficit is at
most $z/E$ pointwise. The resulting cost is
$1+1/E+1/(E\mu)$, while $V(\theta_*)\ge 1-\theta_*$.
This gives the same bound and shows that the minimizing
$a/\mu$ stays bounded. Thus the uniform $o(1)$ above suffices.

To compare costs exactly, multiply each by $K E^{t+2}$ to obtain the integer
\[
             (E-i+j+1)K E^{t+1}+(m+1)J_0(iL)^{t+1}.
\]
All loops and bit lengths are polynomial in $n$, since
$E^{4(t+1)}\le\nobreak P\le\nobreak d\le\nobreak n$ and the parameters fit.
This proves Theorem~\ref{thm:curve}.

\subsection{An exact last-bit rule at error one half}

\begin{corollary}\label{cor:half}
Fix $t\ge1$ and let $k=k_0-u_0=(t+1)m+r$ with $0\le r\le t$.
Under the growth condition of Theorem~\ref{thm:curve}, for all
sufficiently large $n$ the longest output at error $1/2$ is
\[
                        m+\ind_{\{2^r\ge t+2\}}
\]
bits, for both pairs and sums.
\end{corollary}

\begin{proof}
Pass to a fixed residue $r$. Theorem~\ref{thm:round} leaves
only $l=m+1$ to test. Put $\beta=2^r$ and $y=2\theta$, so
$\mu=\beta/y^{t+1}$. It suffices to decide on which side of
$1/2$ the minimum of $V$ lies. This minimum is attained since
$V$ is continuous for $\theta>0$ and tends to one at zero.

Suppose $V(\theta)\le1/2$. If $\mu\ge1$, use $Z=1$ in the
majorant to get $B_\theta(\mu)\ge\theta/\mathrm e$. Hence
$y>1$ and
\[
 \beta\ge\frac{y^{t+2}}{\mathrm e(y-1)}
   \ge\frac{t+1}{\mathrm e}
      \left(1+\frac1{t+1}\right)^{t+2}>t+1 .
\]
If $\mu<1$, use $Z=\mu$ to get $\theta(1-e^{-\mu})\ge1/2$,
so $\theta>3/4$. Since $2(1-e^{-x})^2<x$ for $x>0$ by
differentiation, $\beta>2y^{t-1}\ge t+1$. In either case
$\beta\ge t+2$.

Conversely, suppose $\beta\ge t+2$. We use the bounds
\begin{equation}\label{eq:poisson-small}
 \sup_{z\ge0}\frac{D_\theta(z)}{\theta}
 \ \le\
 \begin{cases}
  1/\mathrm e&0<\theta\le4/7,\\
  2/5&\theta=5/8 .
 \end{cases}
\end{equation}
They pass to $B_\theta$. For $t\ge3$ put $s=\max(t,6)$.
Since $\beta$ is a power of two, $\beta\ge s+2$. Choose
$y=1+1/(s+1)$, so $\theta\le4/7$. Then
\[
    \frac{y^{t+2}}{\mathrm e(y-1)}
          \le(s+2)y^{s+1}/\mathrm e <s+2\le\beta ,
\]
giving $V(\theta)<1/2$. For $t=2$ use $\beta=4$ and
$\theta=5/8$, since $(5/8)(2/5)(5/4)^3/4<1/8$.
The case $t=1$ cannot arise.

For~\eqref{eq:poisson-small} we bound
$D_\theta(z)/\theta\le\E(z-aP_z)_+$ with $a\le1/\theta$.
Take $a=7/4$ for the first bound and $a=8/5$ for the second.
Up to $z=a$ the expectation is $ze^{-z}\le1/\mathrm e$.
From $z=24/5$ on we use $a=8/5$ for both bounds.
For $z\ge64/5$, applying $x_+\le(16/7)\exp(7x/16-1)$ gives
\[
 \E(z-\tfrac85 P_z)_+
 \le \frac{16}{7\mathrm e}
    \exp\bigl[z(7/16+e^{-7/10}-1)\bigr]\le 1/\mathrm e ,
\]
since $e^{-7/10}<.497$ and $e^{.83}>16/7$.

On $aj\le z\le a(j+1)$ put $x=z-aj$ and $d=\max(3,j+1)$.
Write $H_{7/4}=5.75$ and $H_{8/5}=4.95$. The Taylor sum
through degree nine gives $H_a<e^a$. To bound the expectation
by $c$, it suffices to prove
\[
 c H_a^j\sum_{i=0}^d\frac{x^i}{i!}
      -\sum_{i=0}^j(z-ai)\frac{z^i}{i!}\ge0,
\]
since the second sum is $e^z\E(z-aP_z)_+$.
For $j=1,2$ use $c=4/11$ at $a=7/4$ and $c=2/5$ at $a=8/5$.
For $3\le j\le7$ use $(a,c)=(8/5,4/11)$.
Here $4/11<1/\mathrm e<2/5$.

These nine polynomials have a short rational check.
For $j=1$ first subtract the leading coefficient times
$x(x-3/4)^2$. For $j\le3$ subtract the current coefficient
of $x^2$ times $(x-r)^2$, taking $r=.76,.84$ for $j=1$ in
the order above, $r=1$ for $j=2$ and $r=1/2$ for $j=3$.
All multipliers and remaining coefficients are nonnegative
by expansion (\texttt{shortfall} in the supplement).
\end{proof}

\section{Coding with two communicating states}\label{sec:code}

An extractor controls the average over its outputs. We now want
the same error bound on \emph{every} message fiber. For each fixed seed the message
constraint selects the same fraction of all input pairs. Thus the
cost of replacing the seed depends only on its length.

Encode $m$ bits as two $n$-bit states $X,Y$. A deterministic
protocol with transcript $L$ may send up to $\ell$ bits in each
direction. On each leaf change the states separately to
$f_L(X),g_L(Y)$. Report $\same$ if neither state changed, and the
decoding of the changed pair otherwise. Write $W$ for $L$ and
this report, and $\mathcal P$ for the law of two independent
uniform states.

\begin{theorem}\label{thm:code}
Let $m,b\ge1$, $\ell\ge0$, $g=n-m-\ell>0$ and $v=b+\Lambda$. If
\[
                g\ge C v \mathcal R_n(g,0)
\]
for a sufficiently large absolute $C$, there is an explicit
split-state non-malleable code with perfect correctness such that
for every strategy and every message $z$,
\begin{equation}\label{eq:code}
          \TV(\law_{\mathrm{Enc}(z)}(W),\law_{\mathcal P}(W))
            \le 2^{-b}.
\end{equation}
The decoder may reject. The encoder takes a fixed number of fair
bits and samples the message fiber exactly uniformly.
Conversely, suppose only that $m,b\ge1$ and $1\le\ell\le n$.
For any perfectly correct
code, suppose each such protocol has a transcript law independent
of the message within $2^{-b}$ of its law on every message.
Then $m+\ell+2b\le n+7$.
\end{theorem}

Thus the simulator just samples two uniform states. Replacing
$\same$ by $z$ gives the usual simulation of a changed decoding.
Independent coins can be fixed and then averaged.
The usual split-state model has capacity $1/2$
\cite[Theorems~3.1 and~5.3]{capacity}.
In Corollaries~1--2 and Sections~3.1--3.2 of~\cite{third},
Aggarwal et al. give explicit right-augmented codes of
asymptotic rate $1/3$ with unequal state lengths.
Chattopadhyay and Li~\cite[Theorem~4]{chattli} allow each party to
send a small constant fraction of $n$ bits and achieve rate
$\Omega(\log\log n/\log n)$. For a positive constant rate, use
Li's invertible extractor (Theorem~6.2, Lemma~6.5 and Theorem~6.6
of~\cite{li23}) in the reduction from the proof of Theorem~5.1
of~\cite{chattli}. Indeed, fixing the transcript and
the two indicators of an unchanged state leaves product cells.
For a sufficiently small communication fraction, all but
exponentially little mass lies in cells of the required
min-entropies. On a changed cell one map extends to a
fixed-point-free map. On an unchanged cell only the marginal
extractor bound is needed. Keeping a sufficiently short linear
prefix of the output absorbs the loss $2^m$ from conditioning
on a message. The issue here is how close $m+\ell$ can come to
$n$ when the transcript itself is retained.
Here are two consequences for sufficiently large $n$.
\begin{itemize}
\item At $b=\lceil\log^2(2n)\rceil$, one can take
$m+\ell=n-O(\log^6(2n))$. In particular the rate $m/(2n)$
can approach one half.
\item For each fixed $\epsilon>0$ and $m+\ell\le(1-\epsilon)n$
the error can be $2^{-c_\epsilon n}$. Indeed
$\mathcal R_n(g,0)\le\epsilon^{-A_0}$.
\end{itemize}

\begin{proof}
Put $d=C_1 v$, $a=8d$, $\eta=2^{-a}$,
$h=\lfloor g/100\rfloor$ and $q=\ell+24h$.
Choose $C_1$ sufficiently large, then $C$ so that $h\ge1000a$
and the short seeds below fit. We encode
$m'=m+4h$ bits. Fill the extra positions with independent
uniform bits and drop them on decoding. All the larger fibers
will be of equal size, so this preserves uniform sampling.
It suffices by averaging to prove~\eqref{eq:code} for each
extended message, even retaining the full changed decoding.

\subsection{A seed that can be prescribed}
Write
\[
         X=(x,U,A),\quad Y=(y,V,B),\qquad
         X_0=(x,U),\quad Y_0=(y,V).
\]
The blocks $U,V$ have $q$ bits and the pads $A,B$ have $e$
bits for the least admissible $e\ge2a$.
Theorem~\ref{thm:seed} on disjoint coordinates gives a pair
map $G$ of $3e$ bits at entropy $h$, with one change, either
input retained and error $\eta^{16}$. Use zero padding to
$n$ bits per side. Each branch of $\mathcal R_{2n}(h,0)$
is at most a constant times its counterpart at $(n,g)$.
The cost is thus $O(d\mathcal R_n(g,0))\le h$.

Read $G(U,V)=(c,r,f)$ in the field of degree $e$. Write
$z^*=z$ for $z\ne0$ and $0^*=1$. For the concatenation
$\omega=x\Vert y$ put
\[
 P(Z)=A+BZ+\sum_{i=1}^{|\omega|}\omega_i Z^{i+1},\qquad
 S=\pr_d\big(r+f^*P(c^*)\big).
\]
The two nonzero multipliers let us solve for either pad.
Let $S'$ be the changed seed, using $\same$ for unchanged states.
For any product law and fixed separate changes we claim
\begin{equation}\label{eq:codekey}
 \min\{H_\infty(U),H_\infty(V)\}\ge3h
 \quad\Longrightarrow\quad
 \TV((Y,S',S),(Y,S',\U_d))\le16\eta ,
\end{equation}
and symmetrically retaining $X$.

On a protocol leaf a product law remains a product. If one side
sends at most $l$ bits, the min-entropy of any function of that
side drops by at most $l+t$ except on leaves of total mass $2^{-t}$.
Indeed fixing the other input leaves at most $2^l$ transcripts.
Discard those whose rectangle side has mass below $2^{-l-t}$
and average.

Replace the honest key by independent uniform bits, keeping
the changed key when $(U,V)$ changes and using the same fresh key
otherwise. This costs at most $\eta$ in the law of $(Y,S',S)$.
To see this, guess the honest and changed coordinates $c,c'$.
For these fixed guesses send the two contributions of each
side to the two polynomial evaluations, and the three flags
on each side for block equality. Each side sends at most
$2e+3$ bits. With $t=16a$ both $U,V$ retain entropy $h$
except on mass $2\eta^{16}$.

On a good leaf sample a representative $X$ at each $U$ and $Y$
at each $V$ from the conditional laws. For fixed tables the changed
blocks are separate functions of $U,V$, and $V$ determines $Y$.
If either block changes apply the one-change estimate for $G$,
and if neither changes use the estimate with no changes.
The disclosed values allow the test of $(Y,S',S)$ restricted to
correct guesses on both sides of the comparison. Average over
tables and leaves and sum over guesses. The cost is at most
$3\cdot2^{2e}\eta^{16}\le\eta$ since $e<6a$. In particular we
have not conditioned the fresh key on either guess.

If $(U,V)$ changes the fresh $r$ makes $S$ uniform even given
the changed seed. For unchanged states the same holds with
the marker. If the states change but $(U,V)$ stays fixed, the
same key is used with two different polynomials.
Removing the stars costs at most $2^{1-e}$. Except
at most $2n+1$ roots of their difference, the two values
before truncation are independent uniform by the rank of
the two forms in $(r,f)$. Since $(2n+3)2^{-e}\le\eta$,
restoring the changed marginal by projection proves~\eqref{eq:codekey}.

\subsection{Exchanging the longer indices}
The key $S$ can be prescribed but is too short for the final
reads. Each state uses it to supply a longer index to the other.
These two indices are free choices in the encoding. They are
never part of the message.

Put $M=m'+a$ and $J=1+\lceil\log(2+n/v)\rceil$. For the longer
indices take $d_*=\lceil C_2 vJ\rceil$ bits each, with $C_2$
large enough for the reads below. We may assume $d_*\le h/16$
since $h/v\gg J$ with any required constant. On the logarithmic
branch this follows directly. On the rate branch $n/g\le g/v$,
so $J=O(1+\log(g/v))$. For a numerical $d$-bit index $s$ form
\[
 i=T_s U,\qquad j=T_s V,\qquad
 P=H_jX_0,\qquad Q=H_iY_0.
\]
The linear maps $T_s,H_j$ have output lengths $d_*,M$.
We require $T_s$ to be onto, and $H_j$ to be onto in $x$
alone. For fresh uniform $s$ and independent cores with
$H_\infty(U),H_\infty(V)\ge 3h$ and at least $5h$ bits
of entropy per core, require
\begin{equation}\label{eq:crossread}
   \E_{s,i,j}\TV\big(\law(\pr_{3h} P\mid s,i,j),\U_{3h}\big)
                             \le 2^{-v}
\end{equation}
and likewise for $Q$. For entropy at least $M+2h$ require the
same bounds on the full answers with $\U_M$.

Use the first read in Lemma~\ref{lem:shortreads} at
precision $2v$ to obtain $T$ at entropy $3h$, choosing
$C_1$ before the final entropy constant.
Testing uniform $U$ bounds the fraction of deficient maps by
$2^{1-2v}$. On these seeds project onto $d_*$ bits of $U$.

For $H$ first use two independent seeds from the $d_*$ bits
of the opposite index. Use the second read of
Lemma~\ref{lem:shortreads} twice at precision $2v$.
Read $3h$ bits at entropy $4h$, then $M-3h$ bits at entropy
$M+h-3h-2v$. The strong error at entropy $M+h$ is at most
$3\cdot2^{-2v}$ by reverse replacement, discarding prefixes
of probability below $2^{-3h-2v}$ at each first seed.
Test uniform $x$ at $U=0$. Since $n-q-e\ge M+h$,
at most a fraction $6\cdot2^{-2v}$ of indices fail the
rank requirement. For those indices project onto $M$ bits of $x$.

To verify~\eqref{eq:crossread}, first replace the distribution
of $j$ given $s$ by uniform. The average cost is at most
$3\cdot2^{-2v}$. The law of $X_0$ at $s,i$ is independent
of $j$ and loses at most $d_*+2v$ bits of entropy except on
mass $2^{-2v}$. The read estimate including the rank correction
now proves the bound for both lengths.

\proofstep{Checking the two states}
For $P=(p,p')$ and $Q=(z_1,z_2)$ split after $m'$ bits, return
$p+z_1$ if
\[
                     p'+z_2=\Phi(p,z_1)
\]
and reject otherwise. Here $\Phi$ is the first $a$ bits of $G$
on padded inputs. Apply the rule at $s=S$.

For a fixed $z$ the rule returns $z$ exactly when
$Q=\pi_z(P)=(p+z,p'+\Phi(p,p+z))$, a permutation constraint.
Choose $X,V,s$ uniformly and independently. Compute $i,j,P$
and choose $y$ uniformly on $H_iY_0=\pi_z(P)$, using the nonpivot
columns in reduced row echelon form for the free bits.
Set the remaining $e-d$ bits after $s$ in the seed formula
uniformly and solve for $B$. The multiplier of $B$ never
vanishes. The seed and the free coordinates are recoverable,
so these choices give a bijection between the message fiber
and tapes of
\[
              n+q+d+(n-q-e-M)+(e-d)=2n-M
\]
bits. Both elimination and the rank test use evaluations on
basis vectors. In particular the message has probability
$2^{-M}$ under $\mathcal P$.

The check accepts two independent subprobabilities on $P,Q$
with atoms at most $2^{-3h/2}$ with mass at most $4\eta$.
Indeed discard suffixes of mass below $2^{-2a}$ on either
side, losing at most $2\eta$. At each surviving pair of
suffixes the prefixes have entropy at least $3h/2-2a\ge h$,
so the prescribed answer has probability at most $2\eta$.

\proofstep{Replacing the seed on a message fiber}
Let $E_s$ be the event $Q=\pi_z(P)$ using the numerical
index $s$. Let $\mathcal R$ choose $s$ uniformly and sample
$\mathcal P$ given $E_s$. All reports still use the actual
changed seed. For any event $F$ of the
view, the encoding law and $\mathcal R$ give respectively
\[
     \sum_s\Pr_{\mathcal P}(F,S=s\mid E_s),\qquad
     \sum_s 2^{-d}\Pr_{\mathcal P}(F\mid E_s),
\]
since for fixed $s$ the same elimination with $B$ left free
gives $\Pr_{\mathcal P}(E_s)=2^{-M}$.

Fix $s,i,j$ and $P$ in the conditional law. By surjectivity
in $x,y$ alone the sides are independent, and $U,V$ are
uniform on their indicated fibers of entropy $q-d_*$. Run $L$. For each
guess of $S'$ other than $\same$, exchange the two indices
at that guess on the changed cores. The changed local
answers are now separate functions.
Before testing the guess, call each answer heavy on its own
side if its probability on this leaf exceeds $2^{-2h}$.
Exchange the flags. If both are light, report rejection. This
modification costs at most $4\eta$ in either test by the check,
dropping the guess and seed conditions in the error event.
Otherwise have one heavy side send the index of its answer in
$2h$ bits and retain the opposite state. This recovers the
report. Break ties by sending from the left. For $\same$ there is
nothing to send.

Each side has sent at most $\ell+d_*+2h+1$ bits. Outside mass
$2\eta$ both $U,V$ have min-entropy at least
$q-\ell-2d_*-2h-1-a\ge3h$ by the rectangle bound.
Thus \eqref{eq:codekey} applies in either direction. It tests
the guess itself and replaces the event $S=s$ by weight $2^{-d}$.
Averaging over $i,j,P$ and summing over seeds and guesses bounds
the distance by $28\eta\,2^d(1+2^d)\le2^{-v}$.

\subsection{Forgetting the message}
Adjoin an independent uniform $s$ to $\mathcal P$. For any protocol
independent of this index, costing at most $\ell+20h$ bits on each side,
the laws under $\mathcal R$ and $\mathcal P$ of the index, transcript
and either state chosen by the transcript differ by at most
$\delta=2\cdot2^{-v}+2\eta$. Indeed both cores retain entropy
$n-e-\ell-20h-a\ge M+2h$ and both $U,V$ retain
$q-\ell-20h-a\ge3h$ except on mass $2\eta$ under $\mathcal P$.
The same rectangle mass bound pays for both estimates on each side.
For the proof keep $i,j$ as well. On a leaf retaining $Y$ the
density relative to $\mathcal P$ at $s,i,j,Y$ is
\[
                         2^M p_{sij}(\pi_z^{-1}(Q)),
\]
where $p_{sij}$ is the law of $P$ there given just $s,i,j$.
This follows from independence of the two cores on fixing
the leaf and the indices, and $\Pr_{\mathcal P}(E_s)=2^{-M}$.
Its expected deficit below one is at most the sum of the
distances of the two answer laws to uniform. Replacing $Q$
by uniform in the bounded deficit costs one distance and
the permutation gives the other. Average over the indices
by~\eqref{eq:crossread} and over leaves, using equality of
total masses. The same argument works on leaves retaining $X$.

\proofstep{Two tests for rejection}
It may be too expensive to communicate the changed blocks
$U',V'$ to compute $S'$. Instead we shall report rejection
if \emph{both} blocks take unlikely values. To justify this
rule, first consider any independent states with
$H_\infty(U),H_\infty(V)\ge 6h$. We claim that the decoder
accepts with probability at most $32\cdot2^{-v}$.

At each numerical $s$, condition on $i,j$. Mark values of
$P$ with conditional probability above $2^{-2h}$. Their
prefixes occupy at most $2^{2h}$ of the $2^{3h}$ possible
values. At a fresh uniform $s$ the chance of a mark is
therefore at most $2^{-v}+2^{-h}$ by~\eqref{eq:crossread}.
To return to $S$, fix $s$ and disclose $j$ alone. The right
block retains entropy $3h$ except on mass $2^{d_*-3h}$.
Apply~\eqref{eq:codekey} retaining $X$ with no changes, testing
the mark and the event $S=s$. Summing over $s$ costs at most
$2^d(16\eta+2^{d_*-3h})$. The same holds on the right.
For two unmarked answers drop $S=s$, apply the check on
independent subprobabilities at each $s,i,j$ and average
over $i,j$ for each $s$. This costs at most $4\eta\,2^d$
and proves the claim.

Run $L$ and exchange the two flags for unchanged states,
settling the marker case. On other leaves use these rules,
with all probabilities computed under $\mathcal P$ given
the transcript so far.
\begin{enumerate}
\item Exchange flags for $U',V'$ of mass above $2^{-9h}$.
If neither is flagged, report rejection. Otherwise one flagged
side sends the index of its value in $9h$ bits. The other side
computes the changed key and sends it back. Exchange the two
contributions to the changed polynomial value, obtaining $S'$.
\item Exchange the two indices on the changed cores at $S'$.
Exchange flags for changed local answers of mass above
$2^{-2h}$. If neither is flagged, report rejection. Otherwise
one flagged side sends its answer index in $2h$ bits.
Retain the opposite state to recover the report.
\end{enumerate}
Break ties to the left. This costs at most $\ell+13h$ bits per
side. Thus the modified views differ by at most $\delta$.

\proofstep{Why the two tests work on the message fiber}
For either test fix the preceding transcript $\tau$. Write
$z_0=9h$ or $2h$ for the respective threshold exponent.
The unflagged parts have atoms of mass at most $2^{-z_0}$
in the tested values. We allow an extra $h/2$ bits in the exponent under $\mathcal R$.

Group the unflagged values on the left greedily into buckets
of mass between $2^{-z_0}$ and $2^{1-z_0}$ under $\mathcal P$ given
$\tau$, allowing one smaller last bucket. Use one more symbol
for all flagged values. Disclosing this index $I$ in $z_0+2$
bits and retaining $Y$ still fits the comparison budget.
Consequently
\[
 \E_{\mathcal R}\TV\big(\law_{\mathcal R}(I\mid s,\tau,Y),
                      \law_{\mathcal P}(I\mid\tau)\big)\le2\delta .
\]
The expectation includes all leaves, with a dummy value away
from this test. Indeed under $\mathcal P$ the sides are
independent given $\tau$, and $s$ is independent of both.
Compare the joint law and then the marginal on $(s,\tau,Y)$.

Condition further on $i$. Except on $\mathcal R$-mass
$2^{d_*-h/4}$ its conditional probability given $s,\tau,Y$ is
at least $2^{-h/4}$. Thus the average excess of the unflagged
bucket masses above $2^{1-z_0+h/4}$ is at most
$2\delta+2^{d_*-h/4}$. To see this, fix $s,\tau,Y$ and one
unflagged bucket. Take the retained indices on which this
bucket exceeds the new cap. If nonempty they have total
conditional probability at least $2^{-h/4}$, so the new cap
weighted by those probabilities contributes at least
$2^{1-z_0}$. Their total weighted excess is therefore at most
the positive excess of the original bucket above its
$\mathcal P$-mass. Sum over buckets and average.

Now the conditional left law depends on $Y$ only through
$j$ and $w=\pi_z^{-1}(Q)$. Given $s,i,j,\tau,w$ we have the
product
\[
  \mathcal P(X\mid\tau,T_sU=i,H_jX_0=w)\otimes
  \mathcal P(Y\mid\tau,T_sV=j,H_iY_0=\pi_z(w)).
\]
Apply the symmetric estimate on the right, revealing $j$
after $X$. Scale down any overweight unflagged bucket on
each side to the new cap, losing at most $5\delta$ on
average over the two sides together. These restrictions
preserve the product form. Each remaining unflagged atom
has mass at most $2^{-z_0+h/2}$.

Under either law the first test now costs at most
$2^{-h}+32\cdot2^{-v}$ besides trimming. If either unflagged
part has mass below $2^{-h}$ use that bound. Otherwise the
normalized parts give independent changed states on which
$U',V'$ have entropy at least $7h$, so the rejection estimate
applies. The second test costs at most $4\eta$ by the check
on the local answers. Only $\mathcal R$ needs trimming.
Including the seed replacement, the error is at most
\[
       2^{-v}+11\delta+2(2^{-h}+32\cdot2^{-v}+4\eta)
                         \le 2^{-b}.
\]

\subsection{The cost of communication}
Let $N=2^n$, $B=2^m$, $D=2^\ell$, $\epsilon=2^{-b}$ and
$\beta=N/(BD)$. The simulator for the transcript may be any law depending
only on the protocol. We will prove
$256\epsilon^2\beta>1$. The exponent in
$2^{m+\ell+2b-n}<256$ is an integer, giving the claimed bound.

\proofstep{Testing the support}
The laws at any two messages give expectations within $2\epsilon$
for any bit of the transcript, by comparison with the same
simulator. Have the right party send a label of $Y$ in $[D]$.
The left can send any one-bit test of $X$ and that label.
If the label consists of the first $\ell$ bits of $Y$, then at
most $N/D$ messages are possible at each $X$ and label.
Test whether a given message $z$ is possible. This always succeeds
at $z$, hence succeeds with probability at least $1-2\epsilon$
at the reference message $0$. Average over uniform $z$ to get
$\beta\ge1-2\epsilon$. This suffices for $b=2,3$.

\proofstep{A signed test}
For each $z$, including $0$, compare $z$ with its bitwise
complement. Their state laws $w_{xy},w'_{xy}$ have disjoint
supports since $m\ge1$ and decoding is exact.
Independently for each $y$ choose a uniform sign $\sigma_y$ and
a uniform label $g(y)\in[D/2]$. The right party sends both.
For every fixed choice we have
\[
   \sum_{x,j}\left|\sum_{g(y)=j}\sigma_y(w_{xy}-w'_{xy})\right|
                  \le4\epsilon .
\]
Indeed the left multiplies the received sign by the sign of
the inner sum at its row and label, taking the sign of zero to
be one. The display is the difference in expectations of the
resulting bit, valued in $\{-1,1\}$.

Fix $x,j$. Let $W$ be the sum of the $w_{xy}$ in this bin and
$t$ the number of positive terms. For $c\ge0$ the mean over
the signs of the absolute inner sum is at least
\[
                \tfrac32 c W(1-c^2t).
\]
To see this, write $Q$ for the sum of the squared coefficients
of the signs. The second and fourth moments are $Q$ and at
most $3Q^2$, so H\"older gives a lower bound $\sqrt{Q/3}$.
Now $W^2\le tQ$ and $3u-u^3\le2$ for $u=c\sqrt{3t}$.

Let $w_x=\sum_y w_{xy}$ and $t_x=|\{y:w_{xy}>0\}|$.
Sum over bins and average over labels. The expected sum of
$Wt$ is at most $w_x(1+2t_x/D)$, by counting collisions
with each positive entry. Thus each row contributes at least
\[
        \tfrac32 c\,w_x\big(1-c^2(1+2t_x/D)\big).
\]
For averaging use a single reference law $u_x=\Pr[X=x\mid z=0]$
and put $\tau_x=\min(w_x,u_x)$. The bound remains valid with
$\tau_x$ in place of $w_x$. If the factor in parentheses is
negative, the row's expected absolute sum is still nonnegative.
Testing $X$ alone gives $\sum_x\tau_x\ge1-2\epsilon$.
For uniform $z$, $\E_z\sum_x\tau_x t_x\le N/B$ since
$\tau_x\le u_x$ and $\sum_z t_x\le N$ at each $x$.
Take $c=4\epsilon$ and average to obtain
\[
 4\epsilon\ge6\epsilon
       \big(1-2\epsilon-16\epsilon^2(1+2\beta)\big).
\]
If $b\ge4$ and $256\epsilon^2\beta\le1$, the parenthesis is
at least $11/16>2/3$, a contradiction.

\proofstep{The bound at error one half}
Choose four independent uniform messages, allowing repetitions.
Encode the one at a uniform two-bit index. For any fixed list,
a transcript can identify the index with probability at most
$1/4+\epsilon$, by comparison with the simulator.
If $\ell\ge2$, send the prefix as above. The left party can
report the index whenever no rival is possible, with mean
failure at most $3\beta$. If $\ell=1$, each side guesses the
index from its state and sends one of the two bits. Each state
permits at most $N$ messages, so the mean failure is at most
$6N/B=12\beta$. In either case $\epsilon=1/2$ implies
$\beta\ge1/48$, as required.
\end{proof}

\subsection{Several reports and the price of feedback}\label{sec:feedback}

Keep the original pair of states throughout. After the $\ell$-bit
protocol let the observer request $t$ reports, each with its own
pair of separate maps. As before an unchanged pair gives $\same$,
and a changed one gives its decoding, possibly rejection. In a
\emph{batch} the maps are all fixed at the end of the protocol.
With \emph{feedback} they may also depend on the earlier reports.
The view in~\eqref{eq:code} now contains the transcript and
the entire ordered list of reports. In particular feedback uses
the marker itself, without substituting the message for it.
A batch fixes the maps as in the one-many model of
Chattopadhyay, Goyal and Li~\cite[Definition~1.7]{cgl}.
In the continuous model of Faust et al.~\cite[Section~1]{faust}
an invalid decoding stops the queries. Here rejection is
itself a possible input to the choice of the next maps.

\begin{theorem}\label{thm:feedback}
For $m,b,t\ge1$ and $\ell\ge0$ use $v$ as above and put
\[
       r=\begin{cases}
            \lfloor t/2\rfloor&\text{for a batch},\\
            t-1&\text{with feedback}.
          \end{cases}
\]
Choosing the parameters of Theorem~\ref{thm:code} as a function of $t$ gives
\eqref{eq:code} in the indicated model, with the same sampling
and correctness guarantees, whenever
\[
       g=n-\ell-(r+1)m\ge C t v
                    \min\{\Lambda^4,(tn/g)^{A_0}\}
\]
and $g>0$, for an absolute $C$. Conversely, for $b\ge2$
every perfectly correct code satisfying~\eqref{eq:code} has
$m\le n$, even with just one report and no communication.
For $m,t\ge2$ it also obeys
\[
 \begin{array}{ll}
        (t+1)(m-1)+2\ell+2b\le 2n+8 &\text{for a batch},\\
        tm+\ell+2b\le n+t+7 &\text{with feedback}.
 \end{array}
\]
\end{theorem}

\begin{proof}
There are two ways to use the one-report construction.
The first is to compare transcripts, keeping one state.
The second is to make a report a local function of one of
the states. The state needed can be different for different
reports.

Take $b'=b+\Lambda$, $\epsilon=2^{-b'}$,
$g'=\lfloor g/(2t)\rfloor$ and $p=n-m-g'$.
Use the one-report code at precision $b'$ with communication
budget $p$. Its internal parameter is
$h=\lfloor g'/100\rfloor=\lfloor g/(200t)\rfloor$.
We have $g'\ge g/(4t)$, $t\le n$ and $v'=b'+\Lambda\le2v$.
Thus $g'$ pays the one-report cost, since
\[
        \mathcal R_n(g',0)\le
             4^{A_0}\min\{\Lambda^4,(tn/g)^{A_0}\}.
\]
In particular
\[
              \ell+r(m+1)+13th+1\le p .
\]
All comparisons below are between encoding any fixed message
and two uniform independent states.

For any protocol costing at most $p-1$ bits each way, retaining
its transcript and either state, chosen on the transcript,
costs at most $\epsilon$ in distance. Append one bit testing
any event of these data and invoke the one-report guarantee,
ignoring the report.

Given a protocol and one request, exchange the two unchanged
flags and run the two rejection tests above. This extends the protocol by at most $13h$ bits each
way. On every leaf the modified report is determined by the
transcript and one state chosen on that transcript. Moreover
it differs from the true report only on a leaf forcing
rejection when the true report does not reject.
Under two uniform states, condition on each leaf of the
starting protocol. The states are independent there.
The rejection bounds above give total probability of disagreement
at most $2^{-h}+32\cdot2^{-v'}+4\eta\le\epsilon$.
Here $\eta$ is for precision $b'$.
Provided the extended protocol fits in $p$, the same event
has probability at most $2\epsilon$ on a message fiber.
Indeed the extended transcript records whether rejection was
forced. Request the original maps after that transcript and
test the resulting single report. This argument uses no
independence on the message fiber.

For a batch, run the $t$ extensions from the same original leaf.
Each uses only that leaf and its own exchanges. Group the
modified reports by the state needed to read them, and send
the smaller group using at most $r(m+1)$ bits. Retaining the
other state recovers all reports. With feedback, send each
modified report except the last to both parties by having its
holder announce it. Use the resulting history in the next
request. Again the transcript and one state suffice. In this
case compare the two runs on the same pair of states up to
their first disagreement. Under either law a discrepancy
requires a wrong report somewhere along the modified run,
whose exchanges through that extension cost at most $p$ bits
in each direction.
Thus the two replacements and the transcript comparison
cost at most $(3t+1)\epsilon\le 2^{-b}$.

\proofstep{The information in a report}
Write $N=2^n$, $B=2^m$ and $\xi=2^{-b}$. Each state is within
$\xi$ of uniform on every message. Indeed the pair can be left
unchanged exactly on any prescribed event of one state, and the
marker detects this event. At least $(1-\xi)N$ left states occur
for each message. Fix a left state from which varying the right
one can reach at least $(1-\xi)B$ messages. Since there are
only $N$ choices for the right state, $B/2<(1-\xi)B\le N$.
Thus $m\le n$. This argument uses only the first marker.

Now let $m,t\ge2$. Fix a right state with the analogous
property. The two sets of messages have at least $B/2$
elements in common.

Reserve $B/2$ of these common values as symbols, keeping the other
$B/2$ messages as targets. A report can now give any $m-1$ bits
of either state. Fix the opposite state and choose a partner
decoding to the desired symbol. The pair must have changed, by
correctness and the disjoint alphabets. In interpreting a simulated
view, including in subsequent requests, assign any unrecognized
symbol a fixed default value.

With feedback, the right party can disclose
$\ell'=\min(n,\ell+(t-1)(m-1))$ bits of its choice through
the protocol and the first $t-1$ reports. The last report can
give any one-bit test of these bits and the left state.
If $\ell'=n$, this distinguishes any two targets perfectly,
contradicting $2\xi<1$. The support and signed tests in the
preceding proof use just these disclosures. They give
$(m-1)+\ell'+2b\le n+7$ on the target alphabet, as required.

\proofstep{A test on both sides}
In a batch we can obtain arbitrary labels of the two states of
lengths $d_1=\ell+r(m-1)$ and $d_2=\ell+(t-r)(m-1)$.
Take prefixes first, padding as needed. Each view permits at most
$2^{(n-d_1)_++(n-d_2)_+}$ targets. Each target's possible views
have mass at least $1-\xi$ under the common simulator. Hence
\[
 2^{(n-d_1)_++(n-d_2)_+}\ge (1-\xi)B/2.
\]
The exponent is at least $m-1$. Since $0\le d_2-d_1\le m-1$,
this implies $d_2\le n$, hence $(t+1)(m-1)+2\ell\le 2n$.
This suffices for $b\le4$.

For $b\ge5$ reserve one bit of each label for a sign.
Partition each state space by its first $d_i-1$ bits into
$D_i=2^{d_i-1}$ equal bins. Fix any target law $w_0$ as a
reference. For a bin pair let $T_z$ count the positions in it
used by target $z$. The target supports are disjoint. Thus for a uniform target $z$,
\[
      \E_z\E_{w_0} T_z\le\beta,\qquad
      \beta=\frac{N^2}{(B/2)D_1D_2}.
\]
The pair of states drawn from $w_0$ selects the bin pair. Choose
two distinct targets $z,z'$ with $\E_{w_0}(T_z+\nobreak T_{z'})\le\nobreak 2\beta$, and write
$T=T_z+T_{z'}$. Denote their laws by $w,w'$.

Assign independent uniform signs $\sigma_x,\tau_y$ to the states
on the two sides. For every assignment the labels under $w,w'$
have distance at most $2\xi$. Hence
\[
  4\xi\ge\sum_{I,J}
       \left|\sum_{x\in I,y\in J}\sigma_x\tau_y(w_{xy}-w'_{xy})\right|.
\]
If $Q$ is the sum of squared coefficients in a bin pair, the
inner sum has second moment $Q$ and fourth moment at most
$9Q^2$. Apply the fourth moment bound for independent signs
on one side, then Cauchy--Schwarz and the same bound on the other.
The mean absolute value is at least $\sqrt Q/3$. By disjointness
this is at least $(w+w')(I\times J)/(3\sqrt T)$ if $T>0$.

Set $c=8\xi$ and $\phi=(1-c^2T/3)_+$. For $T>0$ we have
$1/(3\sqrt T)\ge c\phi/2$, by
$(c\sqrt T-\nobreak 1)^2(c\sqrt T+\nobreak 2)\ge\nobreak 0$. Bins with $T=0$ carry no
mass under either target. Since $\phi$ is a test of the bin
labels with values in $[0,1]$, each expectation below differs
from the reference expectation by at most $2\xi$. We get
\[
 4\xi\ \ge\ \frac c2(\E_w\phi+\E_{w'}\phi)
        \ \ge\ c(1-2\xi-2c^2\beta/3).
\]
If $128\xi^2\beta\le1$, the last parenthesis exceeds $1/2$.
Substitution of $\beta$ and integrality give the claimed bound.
\end{proof}

\subsection*{One-to-many codes}
Keep $B=2^m$ and $\xi=2^{-b}$. At $\ell=0$ replace every marker by the message and use a fixed
message for rejection. This gives the usual one-to-many
guarantee of Chattopadhyay, Goyal and Li~\cite{cgl}.
Conversely, for $m,t\ge2$, $b\ge4$, every perfectly correct
code in that model with error at most $2^{-b}$ satisfies
$(t+1)(m-1)+2b\le2n+8$. Here the decoder is total and the
simulator may return any joint law of symbols and copy instructions,
with each copy filled by the original message.

To see this, suppose a row of the decoder takes two values.
For each message $z$ choose one of them, $a\ne z$. By fixing
that row and changing the right state, output $a$ exactly
when the original column contains $z$, and the other value
otherwise. On $z$ the output is surely $a$. The simulator must
therefore give the literal symbol $a$ in this report with
probability at least $1-\xi$. On every reference message the
column then contains $z$ with probability at least $1-2\xi$.
Some column contains at least $(1-2\xi)B$ messages. This gives
a nonconstant column, so the reverse argument supplies such a
row as well. We can start on at least one side by correctness, since the decoder is nonconstant.

The two sets have at least $B/2$ common symbols. In the label
tests above a copy would give a target, outside the symbol set.
Thus the simulator restricted to literal symbol lists is a common
subprobability law with overlap at least $1-\xi$ with each
target view. This proves the prefix bound, which suffices for
$b=4$. For $b\ge5$ it also gives the pairwise distance $2\xi$
used in the signed test.

\subsection*{Capacity with communication}
Return to general $\ell$. For batch codes we can meet the
converse bound in the limit by labeling pairs of states at random.
We will require all messages to have the same number of encodings,
so we compare the probability that some test fails with the
probability that all label classes have equal size.

\begin{proposition}\label{prop:batch}
For $n,m,t,b\ge1$ and $\ell\ge0$ put
\[
  K=2t+1,\qquad A=2^t+4t+7,\qquad
  C_t=\lceil\log(8K^2A+1)\rceil .
\]
There are perfectly correct batch codes satisfying~\eqref{eq:code}
with exact uniform sampling from $2n-m$ fair bits, without a
time bound, if
\[
     (t+1)m+2\ell+2b+C_t\le 2n,\qquad
     m+\ell+2b+\log(2n)+C_t\le n .
\]
\end{proposition}

\begin{proof}
Write $N=2^n$, $B=2^m$, $D=2^\ell$ and $\xi=2^{-b}$.
Label the $N^2$ pairs independently and uniformly in $[B]$.
Fix a protocol, its batch of maps, a set of views and a
message $z$. For a pair $i$ write $U_i$ for its label and
$T_i$ for the indicator that its view belongs to the set.
By the marker convention $T_i$ uses at most $t$ labels,
all at other positions fixed before the random labeling.
Draw edges from $i$ to these positions. Every induced
subgraph has average degree at most $2t$ after forgetting
directions. Deleting vertices of minimum degree and coloring
in reverse order uses at most $K$ colors.

In each color class condition on all labels outside it.
The terms $Z_i=(\ind_{\{U_i=z\}}-1/B)T_i$ in the class are
independent and centered, with $|Z_i|\le1$ and variance
at most $1/B$. For $\theta=\xi/(2K)$ the inequality
$e^x\le1+x+x^2$ on $[-1,1]$ gives
$\E e^{\theta Z_i}\le e^{\theta^2/B}$. Applying Markov's
inequality to each class at threshold $\xi N^2/(KB)$ gives
\[
 \Pr\left[\sum_i Z_i>\xi N^2/B\right]
       \le K\exp\left(-\frac{\xi^2 N^2}{4K^2B}\right).
\]
One side suffices since the complementary event is also a test.

For every local state and every string of $\ell$ received bits,
record the $\ell$ sent bits and the $t$ changed states, padding
both bit strings as needed. These two tables determine the
transcript. Indeed the two sent strings must be consistent with
one another as received strings. There is a solution by running
the protocol, and any solution agrees at every step by induction
down the protocol tree. For a fixed protocol the two strings
also identify the leaf. Thus the tables and $D^2(B+2)^t$ bits
for a test determine the event.

All label classes have equal size with probability at least
$(N^2+1)^{-B}$, since equal counts maximize the multinomial
probability. Including the cost of this conditioning and the
factor $K$, the logarithm in the union bound is at most
\[
  2(\ell+tn)ND+D^2(B+2)^t+m+K+(2n+1)B
          \le A(nND+D^2 B^t).
\]
The two hypotheses give
$(nND+D^2B^t)B\xi^{-2}2^{C_t}\le2N^2$.
Since $2^{C_t}>8K^2A$, the exceptional probability is smaller
than the probability of balance. On a good balanced labeling
the displayed deviation bound, multiplied by $B/N^2$, gives
the required comparison. Every label class has size $2^{2n-m}$.
\end{proof}

The communication cost persists even when the transcript is
empty. The reason is that the first marker alone can test a
rectangle.

\begin{corollary}\label{cor:capacity}
Fix $t\ge1$. If $\ell/n\to\alpha<1$, the supremal limiting
rate $m/(2n)$ at vanishing error in~\eqref{eq:code} is
\[
   \frac{1-\alpha}{t+1}\quad\text{in a batch},\qquad
   \frac{1-\alpha}{2t}\quad\text{with feedback}.
\]
Every smaller positive rate permits exponentially small error.
The explicit codes attain every such rate with feedback,
and also in a batch for odd $t$. For even $t$ they attain
every positive batch rate below $(1-\alpha)/(t+2)$.

More precisely, for $1\le m$, $b\ge2$ and $0\le\ell\le n$,
perfect correctness and~\eqref{eq:code} imply
\[
 \begin{aligned}
   m+\ell+2b &\le n+8 &&\text{in either model},\\
   (t+1)m+2\ell+2b &\le 2n+t+11 &&\text{in a batch},\\
   tm+\ell+2b &\le n+t+7 &&\text{with feedback}.
 \end{aligned}
\]
Conversely, for each integer $q\ge1$ and all sufficiently large
$n$, the explicit codes work at precision $1\le b\le c_{t,q}n$
when $am+\ell\le n-n/q$, where $a=t$ with feedback and
$a=\lfloor t/2\rfloor+1$ in a batch. Without a time bound
the batch condition can be relaxed to
$(t+1)m+2\ell\le 2n-n/q$.
\end{corollary}

\begin{proof}
For positive $\ell$ forget all the reports and apply the converse
in Theorem~\ref{thm:code}. For $\ell=0$ we have $n\ge m\ge1$ by
Theorem~\ref{thm:feedback}. Take any rectangle
$U\times V$. In the first request flip a fixed bit on the left
outside $U$ and on the right outside $V$. The marker now indicates
membership in the rectangle, so its probabilities under a message
and under uniform states differ by at most $2^{-b}$. Each of
the four possible transcripts of a protocol sending one bit each
way is a rectangle. Summing the four discrepancies and dividing
by two gives transcript distance at most $2^{-(b-1)}$. Applying
the transcript converse with budget one and precision $b-1$ gives
$m+2b\le n+8$. For $m,t\ge2$ the remaining bounds follow from
Theorem~\ref{thm:feedback}. For $m=1$ or $t=1$ they follow from
the first bound and $b\ge2$.

Write $v=b+\Lambda$. For the explicit codes the gap
$g=n-\ell-am$ is at least $n/q$. Thus
$Ct v(tn/g)^{A_0}\le Ct(tq)^{A_0}v$. In the unrestricted batch
construction the two gaps in Proposition~\ref{prop:batch}
are at least $n/q$ and $n/(2q)$, respectively, before charging
for precision. In both cases we can take
\[
   c_{t,q}=\frac{1}{4q(Ct(tq)^{A_0}+C_t+6)}
\]
and increase the lower bound on $n$ until $\Lambda\le c_{t,q}n$.
This pays both costs, including the ceiling in $C_t$.
For the converse at vanishing error take $b=2$ eventually
and divide by $2n$. In the other direction set
$m=\lfloor2Rn\rfloor$. The normalized gaps for the explicit
codes and for unrestricted batches tend respectively to
\[
    1-\alpha-2aR,\qquad 2(1-\alpha-(t+1)R).
\]
If the relevant limit is positive, choose $1/q$ strictly below
it. Then $b=\lfloor c_{t,q}n\rfloor$ works for all sufficiently
large $n$, and $m/(2n)\to R$.
\end{proof}

\section*{Formal verification}
On 2026-12-22, the deposited package built and replayed with Lean
4.37.1, the independent checker nanoda accepted its roots, and the
proofs used only Classical.choice, Quot.sound and propext.
The 64 Lean statements cover all 29 numbered results and 27 further
claims. Of these 56 claims, 50 use one statement, four use two and
two use three. Lean replayed all 486 proof modules. From the 64
conformance theorems, nanoda checked 101,013 declarations, including
23,175 from this project. The seven files for theorem comparison
are separate from the proofs.

The project proves the repetition and Walsh estimates. The proof
index pairs each statement with its proof. For instance,
\texttt{quarter} compares the two disclosure thresholds at error
$1/4$. The programs compute output words and their lengths even
when leading bits vanish. Section~\ref{sec:dense} fixes $\gamma$
and, where relevant, $D$ before choosing the program.

The written and Lean proofs of Lemma~\ref{lem:shortreads} use
different walks for the same seed bound. Lean proves the quartic
estimate of Section~\ref{sec:four} separately. For the last bit in
Theorems~\ref{thm:length} and~\ref{thm:dense}(1), Lean uses the
error bounds of Theorems~\ref{thm:error} and~\ref{thm:dense}(2),
respectively, at $H=2^{38}$. The proof notes in the supplement
explain both differences.

\section*{Availability}
\phantomsection\label{sec:availability}
Version \ReleaseVersion{} (\PaperDate,
\href{https://doi.org/\PaperDOI}{doi:\PaperDOI}) includes
this article and \texttt{polylogarithmic-extractors-supplement.zip}.
The archive contains the article sources, Lean proofs, a map
from claims to proofs, the proof receipt and a file inventory
with SHA-256 digests. See \texttt{README.md} for instructions
on rebuilding the article, replaying the proofs and checking
the finite examples.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text.
The author is responsible for all content.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}